\documentclass[10pt,reqno]{amsart}
\usepackage[a4paper,hmargin=28mm,vmargin=26mm,headheight=14pt,headsep=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage{tikz,mathtools,booktabs,array}
\usetikzlibrary{arrows.meta}
\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,allcolors=black,pdfauthor={Mingchang Liu},
 pdftitle={Vertex indices and coverings of the sphere by few caps}]{hyperref}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\B}{B_2^d}
\newcommand{\vein}{\operatorname{vein}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\inter}{\operatorname{int}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem*{question}{Question}

\newtheorem{remark}[theorem]{Remark}
\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf{1}}
\newcommand{\ind}[1]{\mathbf{1}_{#1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\op}{\mathrm{op}}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\supp}{supp}

\DeclareMathOperator{\im}{im}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title[Vertex indices and coverings of the sphere]{Vertex indices and coverings of the sphere by few caps}
\author{Mingchang Liu}
\date{}
\begin{document}
\begin{abstract}
We determine the vertex index of the unit ball of $\ell_p^d$ for
$1\le p\le2$. It equals $2d^{2-1/p}$. For each polytope enclosing the polar of
an unconditional quadratically convex body, we construct an enclosing
coordinate cross-polytope whose total vertex length is no greater
after any nonnegative diagonal rescaling of both vertex lists.
For $d+3$ equal caps covering $S^{d-1}$, $d\ge3$, we prove the sharp
bound $1/\sqrt{\lceil d^2/3\rceil}$ on the cosine of the covering angle
and classify equality. For $3\nmid d$ below dimension $29$, the proof
uses exact rational computations. For $d+k$ caps, $1\le k\le d$, we prove
quadratic stability near the continuous bound and establish the
B\"or\"oczky--Wintsche conjecture when $d>Ct(k-t)$, where
$t=d\bmod k$ and $C$ is absolute.
\end{abstract}
\maketitle

\section{Introduction}

How cheaply can a polytope enclose the unit ball of $\ell_p^d$ if
each vertex costs its $\ell_p$ norm? For $1\le p\le2$, the $2d$ points
$\pm d^{1-1/p}e_j$ suffice, since $\|x\|_1\le d^{1-1/p}\|x\|_p$.
We show that no other choice of the number, lengths or directions of
the vertices lowers their total cost. The proof replaces the enclosing
polytope by a coordinate cross-polytope. The same distribution on
facets leads to a sharp covering theorem for $d+3$ spherical caps.

Write $B_p^d$ for the unit ball of $\ell_p^d$ and $|\cdot|$ for
Euclidean length. Throughout, $d\ge2$.
We begin with the Euclidean case, where equality allows arbitrary
rotations of the coordinate construction.

\begin{theorem}\label{th:ball}
Let $b_1,\ldots,b_m\in\R^d$ satisfy
$\B\subseteq\conv\{b_1,\ldots,b_m\}$. Then
\[
                       \sum_{i=1}^m |b_i|\ge 2d^{3/2}.
\]
Equality holds precisely when the nonzero terms of the list are
$\pm\sqrt d\,u_1,\ldots,\pm\sqrt d\,u_d$, each once, for an
orthonormal basis $u_1,\ldots,u_d$.
\end{theorem}

For an origin-symmetric convex
body $K$ with Minkowski functional $\|\cdot\|_K$, Bezdek and Litvak~\cite{BL}
defined its \emph{vertex index} by
\[
 \vein(K)=\inf\left\{\sum_{i=1}^m\norm{b_i}_K:
    K\subseteq\conv\{b_1,\ldots,b_m\},\ m\in\mathbb N\right\}.
\]
Theorem~\ref{th:ball} proves their Conjecture~B. They determined the
value in dimensions two and three and proved bounds of order $d^{3/2}$
in general. Gluskin and Litvak~\cite[Theorem~1.2]{GL} improved the
lower bound to $d^{3/2}/\sqrt3$.

Schejter~\cite[Theorem~1]{Sch} also proves Theorem~\ref{th:ball}
for the vertices of a polytope, including the equality case.
The two preprints appeared on the same day. Both arguments sample a
boundary simplex by cone volume and use its vertex indicators in a
trace estimate. We give the details in Section~\ref{sec:moment}
because the individual coordinates of the second moment matrix yield
the replacement theorem in Section~\ref{sec:replace}.

For $m=2d$, Theorem~\ref{th:ball} gives $\max_i|b_i|\ge\sqrt d$,
recovering by polarity Ivanov's solution \cite[Theorem~1.1]{Iva}
of Zong's problem \cite[Problem~4]{DLMZ}. Ivanov asked whether
$\sum_i |b_i|^2\ge2d^2$ even for unequal lengths
\cite[Conjecture~4.1]{Iva}. As he observed, this follows by
Cauchy--Schwarz from the vertex-index conjecture. We prove a
stronger bound for distances from the mean.

\begin{theorem}\label{th:scatter}
Under the hypotheses of Theorem~\ref{th:ball}, write $m=d+k$ with $k\ge1$ and put
$\bar b=m^{-1}\sum_i b_i$. Then
\begin{equation}\label{eq:scatter}
              \sum_{i=1}^m |b_i-\bar b|^2\ge\frac{md^2}{k}.
\end{equation}
Equality holds if and only if $k\mid d$ and the list consists of
the vertices of $k$ regular simplices of dimension $d/k$ and
circumradius $d/\sqrt k$, centered at the origin in mutually
orthogonal subspaces.
\end{theorem}

Schejter~\cite[Theorem~2]{Sch} proves the bound $md^2/k$ for
$\sum_i|b_i|^2$ with the same equality cases. Since $\sum_i|b_i|^2=\sum_i|b_i-\bar b|^2+m|\bar b|^2$,
our centered inequality adds $m|\bar b|^2$ to that lower bound.
The refinement uses the fact that each sampled simplex has exactly
$d$ vertices.

\subsection*{How the two problems meet}
Suppose the points in Theorem~\ref{th:scatter} have the same length.
How short can that length be? After rescaling the points to the unit
sphere we are asking how large a ball about zero their hull can contain.
Equivalently, how small can we make a spherical cap if copies centered
at those points must cover the sphere?

For a list $U=(u_1,\ldots,u_m)$ of unit vectors in $\R^d$, write
\[
 \mu(U)=\min_{|x|=1}\max_i\ip{x}{u_i},\qquad
 \mathcal P(U)=\{v:U^Tv\le\one\},\qquad
 R=R(U)=\sup_{v\in\mathcal P(U)} |v|.
\]
We also use $U$ for the matrix of columns $u_i$. The least covering
angle is $\arccos\mu(U)$. If $\mu(U)>0$, then $\mu(U)$ is the
inradius of $\conv U$ about zero and $R=1/\mu(U)$. Otherwise $R=\infty$.

Take $m=d+k$ with $1\le k\le d$. Theorem~\ref{th:scatter} gives
$R^2\ge d^2/k$. To see what this misses, consider seven directions
in $\R^4$. Put an equilateral triangle on a great circle and take two
orthogonal antipodal pairs in its orthogonal complement. The polar is
the product of a triangle of circumradius two and two intervals
$[-1,1]$, so
$R^2=2^2+1^2+1^2=6$. The lower bound gives only $16/3$.
The discrepancy is just the cost of dividing four dimensions into
three \emph{integer} parts.

In general, divide $\R^d$ into mutually orthogonal subspaces of positive
dimensions $r_1,\ldots,r_k$. In each subspace place a centered
regular simplex of circumradius one. We call its vertices, taken over all blocks, a
\emph{simplex arrangement}. Its polar is the product of the simplex
polars, which have circumradii $r_j$. Thus $R^2=\sum_j r_j^2$.
The arrangement is \emph{balanced} if the dimensions differ by at most one.
Writing $d=qk+t$, $0\le t<k$, put
\[
 \Delta=\frac{t(k-t)}k,\qquad
 B=B(d,k)=(k-t)q^2+t(q+1)^2=\frac{d^2}k+\Delta .
\]
B\"or\"oczky and Wintsche~\cite[Conjecture~1.3]{BW} conjectured that
only the balanced arrangements minimize the covering angle.
They write $S^D$ with $D\ge3$, so in our notation $d=D+1$ and
$k=m-D-1$. Their Theorem~1.4 for $D+3$ caps thus corresponds to $k=2$.
The case $k=1$ is classical (see also Lemma~\ref{u:baseline}), and
Ivanov~\cite[Theorem~1.1]{Iva} proved the case $k=d$. See
also~\cite[Section~1]{LSS}. Tikhomirov~\cite{Tik} proved
$R\ge c_0d/\sqrt k$ for an absolute $c_0>0$.
Schejter~\cite[Corollary~3]{Sch} gives the bound $\mu\le\sqrt k/d$
and determines the optimum and equality cases for $k\mid d$.
For $k=3$ we also obtain the integer correction when $3\nmid d$.

\begin{theorem}\label{u:three}
For $d\ge3$, the largest possible value of $\mu(U)$ for $d+3$ unit
vectors in $\R^d$ is $1/\sqrt{\lceil d^2/3\rceil}$. Up to orthogonal
transformations and relabeling, only the balanced arrangement of
three simplices attains it.
\end{theorem}

The next two results hold for all $1\le k\le d$ and require no computer assistance. Set $a=m/k=1+d/k$.

\begin{theorem}\label{u:stability}
There are absolute constants $b,c>0$ with the following property.
Let $U$ be any list of $d+k$ unit vectors in $\R^d$, $1\le k\le d$.
If $R^2-d^2/k\le c\,d/k$, there is a simplex arrangement
$U_*=(u_1^*,\ldots,u_m^*)$ with $d/(2k)\le r_j\le 2d/k$ such that
\[
            R^2\ge\sum_{j=1}^k r_j^2+ba\sum_{i=1}^m |u_i-u_i^*|^2 .
\]
If also $R^2<B+2$, this arrangement is balanced.
\end{theorem}

\begin{theorem}\label{u:rounded}
Let $U$ consist of $d+k$ unit vectors in $\R^d$, $1\le k\le d$.
With $c$ as in Theorem~\ref{u:stability},
\[
         R^2\ge \frac{d^2}k+\min\{\Delta,c\,d/k\}.
\]
In particular, if $d>Ct(k-t)$ for an absolute constant $C$, then
$R^2\ge B$, with equality precisely for balanced simplex arrangements.
\end{theorem}

The dependence on $a$ in Theorem~\ref{u:stability} is sharp up to
an absolute factor (Remark~\ref{tf:scale}).
Theorem~\ref{u:rounded} settles the covering problem for every fixed $k$ in all sufficiently
large dimensions, and in all dimensions when $k\mid d$. If $t=1$ the
sufficient threshold is linear in $k$. The proof gives no numerical
values for $b,c$ or $C$. Our estimates leave open the optimum for
ten or eleven arbitrary directions in $\R^6$. For eleven directions
forming a positive basis, Jarry-Bolduc~\cite[Theorem~3.9]{JB} obtains
$1/\sqrt8$.

\subsection*{Proof ideas}
Choose a facet of an enclosing polytope with probability proportional to
the volume of its pyramid with apex zero. Write the facet plane as
$\ip{V}{x}=1$, triangulate the facet using its vertices, and choose a
simplex by area. If $p_i$ is the probability that the simplex contains
vertex $i$, the divergence theorem gives the estimate
\[
 d^{3/2}\le\tr\bigl((\E VV^T)^{-1/2}\bigr)
       \le\sum_i\sqrt{p_i(1-p_i)}\,|b_i-z|\qquad(z\in\R^d)
\]
when the polytope contains $\B$. The two Euclidean bounds follow by
using $p_i(1-p_i)\le1/4$ and $\sum_i p_i=d$, respectively.
The diagonal entries of $\E VV^T$ also give a replacement theorem for
polars of unconditional, quadratically convex bodies
(Section~\ref{sec:replace}). In particular,
$\vein(B_p^d)=2d^{2-1/p}$ for $1\le p\le2$.

For the covering problem it pays to ask which $k$ labels the facet
omits. In a simplex arrangement each facet omits one label per simplex.
In Section~\ref{sec:caps} we show that this combinatorial condition
alone gives the integer bound. It need not hold for an arbitrary hull.
For stability we recover the blocks from the slacks
$1-\ip{u_i}{V}$ at the omitted labels.
We translate the polar in opposite directions and use an integer
count of omitted labels to control all blocks at once. Independent
choices within the blocks then yield a quadratic inequality whose
error measures the distance to the arrangement.

For $k=3$ there is another way to detect the blocks. The planar Gale
diagram shows that if no such partition exists, two changes of omitted
labels must be possible separately but impossible together.
Section~\ref{th:section} turns this conflict into a lower bound on the
slack error. Table~\ref{th:coverage} lists the remaining finite cases.
For Theorem~\ref{u:three}, read the product and limit arguments in
Section~\ref{sec:caps}, the inverse trace estimate in
Lemma~\ref{com:inverse} and the determinant and reversal identities in
Lemma~\ref{com:exchange}. One can then pass directly to
Section~\ref{th:section} and Appendices~\ref{u:finite}--\ref{sev:appendix}.
The stability proof uses Appendices~\ref{u:est}--\ref{low:section}.

\section{A second moment from the facets}\label{sec:moment}

Let $Q=\conv\{b_1,\ldots,b_m\}$ contain zero in its interior. Write
\[
 Q^\circ=\{v\in\R^d:\ip{v}{x}\le1\text{ for all }x\in Q\}
\]
for its polar. For each facet $F$, let $\nu_F$ be the outward unit
normal, $h_F$ the distance of its plane from zero, and $A_F$ its
$(d-1)$-dimensional volume. The vertex of $Q^\circ$ corresponding to
$F$ is $\nu_F/h_F$. Give it probability
\begin{equation}\label{eq:law}
             \mathbb P\{V=\nu_F/h_F\}
                =\frac{A_F h_F}{d\vol(Q)} .
\end{equation}
These probabilities sum to one because the pyramids over the facets
partition $Q$ up to their boundaries. In particular, with $G=\E VV^T$,
\begin{equation}\label{eq:G}
 G=\frac{1}{d\vol(Q)}\sum_F\frac{A_F}{h_F}\nu_F\nu_F^T .
\end{equation}
This matrix is positive definite since the vertices of $Q^\circ$
span $\R^d$. The matrix $dG$ is the quadratic form defining the
ellipsoid $\Gamma_{-2}Q$ of Lutwak, Yang and Zhang~\cite[(11*)]{LYZ}.

We need to keep track of the original vertices as well. Triangulate
each facet using only its vertices. Conditional on $F$, choose a simplex
$T$ of this triangulation in proportion to its area in $F$.
Let $J_i$ indicate that $b_i$ is a vertex of $T$, and write $p_i=\E J_i$.
Set $J_i=0$ for nonvertices and for all but one copy of a repeated
vertex. Then
\[
               \sum_i J_i=d,\qquad \sum_i p_i=d.
\]
The triangulations affect the $J_i$ but leave the distribution of
$V$ unchanged. To estimate how $V$ depends on each $J_i$, we first
make its second moment matrix the identity.

\begin{lemma}\label{u:cone}
Let $S=\sum_i J_i b_i$. Then $\E V=0$ and
$\E[VS^T]=I_d$. Set $X=G^{-1/2}V$ and $w_i=\E[(J_i-p_i)X]$. Then
\begin{equation}\label{eq:flux}
  \sum_i w_i=0,\qquad \sum_i w_i b_i^T=G^{-1/2},
  \qquad |w_i|^2\le p_i(1-p_i).
\end{equation}
Equality holds for $i$ exactly when $J_i-p_i=\ip{w_i}{X}$ for every
pair $(F,T)$.
\end{lemma}

\begin{proof}
The centroid of $T$ is $S/d$.
Multiplying by its area and summing over the triangulation integrates
the position vector on $F$. The factor $h_F$ in \eqref{eq:law}
cancels the denominator of $V$, so the divergence theorem gives
\[
 \E V=\frac{\int_{\partial Q}\nu\,dA}{d\vol(Q)}=0,
 \qquad
 \E[VS^T]=\frac{\int_{\partial Q}\nu x^T\,dA}{\vol(Q)}=I_d.
\]
Since $\E X=0$, we have $\sum_i w_i b_i^T=\E[XS^T]=G^{-1/2}$.
The vector identity follows from $\sum_i(J_i-p_i)=0$.
Each pair $(F,T)$ has positive probability, and $\E XX^T=I_d$ gives
\[
 \E\bigl(J_i-p_i-\ip{w_i}{X}\bigr)^2=p_i(1-p_i)-|w_i|^2 .\qedhere
\]
\end{proof}

For $c=0$ the following trace argument is also in
Schejter~\cite[(3)--(5)]{Sch}. The identity $\sum_i w_i=0$
allows an arbitrary translation in the trace.
Taking traces in \eqref{eq:flux} gives, for any $c\in\R^d$,
\begin{equation}\label{eq:trace}
  \tr G^{-1/2}
     =\sum_i\ip{w_i}{b_i-c}
     \le \sum_i\sqrt{p_i(1-p_i)}\,|b_i-c|.
\end{equation}
If $\B\subseteq Q$, then $Q^\circ\subseteq\B$, so
$\tr G=\E|V|^2\le1$. Convexity of $t\mapsto t^{-1/2}$ on the
positive eigenvalues gives
\begin{equation}\label{eq:jensen}
              \tr G^{-1/2}\ge\frac{d^{3/2}}{\sqrt{\tr G}}
                    \ge d^{3/2}.
\end{equation}
Equality throughout requires $G=I_d/d$.

\subsection{The Euclidean inequalities}\label{sec:euclidean}

\begin{proof}[Proof of the inequalities in Theorems~\ref{th:ball}
and~\ref{th:scatter}]
Taking $c=0$ in \eqref{eq:trace} and using $p_i(1-p_i)\le1/4$
gives $d^{3/2}\le\frac12\sum_i|b_i|$. For the second inequality,
take $c=\bar b$ instead. Since $\sum_i p_i=d$,
\[
        \sum_i p_i(1-p_i)=d-\sum_i p_i^2
                       \le d-\frac{d^2}{m}=\frac{dk}{m}.
\]
Applying Cauchy--Schwarz to the trace in \eqref{eq:trace} gives
\[
      d^{3/2}\le\sum_i\ip{w_i}{b_i-\bar b}\le
        \left(\frac{dk}{m}\right)^{1/2}
        \left(\sum_i |b_i-\bar b|^2\right)^{1/2}.\qedhere
\]
\end{proof}

\subsection*{Equality in the centered bound}
Suppose equality holds in \eqref{eq:scatter}. Then $G=I_d/d$,
$p_i=d/m$ for every $i$, and every label is used. Equality in
Cauchy--Schwarz for the lists $(w_i)$ and $(b_i-\bar b)$ gives
\[
 b_i-\bar b=\frac{m\sqrt d}{k}w_i,\qquad
 |w_i|^2=p_i(1-p_i).
\]
Indeed the common multiplier is $\tr G^{-1/2}/\sum_i|w_i|^2$.
Lemma~\ref{u:cone} with $X=\sqrt d\,V$ now yields
\[
 \ip{b_i-\bar b}{V}=\frac{m}{k}\left(J_i-\frac d m\right).
\]
For any selected simplex the right side equals one at each of
its vertices, where $\ip{b_i}{V}=1$. Thus $\ip{\bar b}{V}=0$
at every polar vertex, whence $\bar b=0$. We have proved
\begin{equation}\label{eq:levels}
 \ip{b_i}{V}=
 \begin{cases}
      1&\text{if }J_i=1,\\
      -d/k&\text{if }J_i=0,
 \end{cases}
 \qquad
 \sum_i b_i b_i^T=\frac{md}{k}I_d ,
\end{equation}
where the second identity follows by substituting the multiplier in
\eqref{eq:flux}. Any further vertex of the chosen facet would have
$\ip{b_i}{V}=1$ but $J_i=0$, contradicting \eqref{eq:levels}.
Thus each facet has $d$ vertices, and $P=Q^\circ$ is simple,
with exactly $d$ facets through each vertex.

\subsection*{Recovering the simplices}
Let $B$ be the $d\times m$ matrix with columns $b_i$. By \eqref{eq:levels},
$BB^T=(md/k)I_d$, so $(k/md)B^T B$ is the orthogonal
projection onto $B^T\R^d$. We can read off this subspace from
the edges at a single vertex $v$ of $P$.

Let $I$ be the $d$ labels of the facets through $v$. For each $i\in I$,
follow the edge on which the other $d-1$ facets stay tight, and call
its other endpoint $v_i$. The edge directions are linearly independent,
since the $d$ incident facet normals form a basis. At $v_i$ the
$i$th inequality is strict, so simplicity gives exactly one new tight
inequality, with label $j(i)\notin I$. Every label corresponds to
a facet. Thus \eqref{eq:levels} gives, in $\R^m$,
\[
          B^T(v_i-v)=\frac{m}{k}(e_{j(i)}-e_i).
\]
Group each $j\notin I$ with all $i$ such that $j(i)=j$. These $k$
groups partition the labels, allowing singletons for now. In each group,
the differences $e_j-e_i$ span the subspace of vectors supported on
that group whose entries sum to zero. Since the $v_i-v$ span $\R^d$,
$B^T\R^d$ is the direct sum of these subspaces.

In particular $B^T v$ sums to zero in each group. One entry
is $-d/k$ and all others are $1$, so every group has $s=1+d/k$
labels. Thus $k\mid d$. The projection above is
block diagonal with one block $I_s-\mathbf{1}\mathbf{1}^T/s$ per group.
Consequently the groups are mutually orthogonal and within each group
the Gram matrix is
\[
        \frac{md}{k}\left(I_s-\frac{\mathbf{1}\mathbf{1}^T}{s}\right).
\]
This matrix has rank $s-1$, zero row sums and diagonal entries
$(md/k)(1-1/s)=d^2/k$. Thus each group forms a regular simplex
centered at zero with circumradius $d/\sqrt k$.

Conversely, take the stated orthogonal simplices. In its subspace
each has inradius $(d/\sqrt k)/(d/k)=\sqrt k$.
For every unit vector, some orthogonal component has length at least
$1/\sqrt k$, so its scalar product with some vertex is at least one.
The hull contains $\B$ and the centered sum is $md^2/k$.
This proves Theorem~\ref{th:scatter}.

\subsection*{Equality for the vertex index}
Suppose $\sum_i|b_i|=2d^{3/2}$. Discard zero terms, which
leave the hull unchanged since zero is interior.
All bounds in the proof are equalities. Thus $p_i(1-p_i)=1/4$
for every remaining label. Since $\sum_i p_i=d$, we have $m=2d$.
Moreover $w_i=b_i/(2|b_i|)$ and $G=I_d/d$.
On a simplex containing $b_i$, Lemma~\ref{u:cone} gives
\[
        \tfrac12=\ip{w_i}{\sqrt d\,V}=\frac{\sqrt d}{2|b_i|}.
\]
All lengths are $\sqrt d$. The uncentered sum of squares is $2d^2$,
so \eqref{eq:scatter} forces equality also in the centered bound.
The simplices are now orthogonal segments. This proves the
equality assertion in Theorem~\ref{th:ball}.

\begin{corollary}\label{cor:count}
If $Q\supseteq\B$ has $n$ vertices and their lengths sum to
$2d^{3/2}+\delta$, then $(n-2d)^2\le2n\delta$.
In particular $\delta<1/(4d+2)$ forces $n=2d$.
\end{corollary}
\begin{proof}
Every vertex has length at least one. Use
$1-2\sqrt{p(1-p)}\ge 2(p-1/2)^2$ in \eqref{eq:trace} to obtain
\[
 \delta\ge 2\sum_i |b_i|(p_i-1/2)^2
        \ge \frac{2}{n}(d-n/2)^2.
\]
For integers $n\ne 2d$ the last expression is smallest at $n=2d+1$.
\end{proof}
Schejter~\cite[\S3]{Sch} obtains the stronger estimate
$\delta\ge(\min_i |b_i|)(\sqrt{n-d}-\sqrt d)^2$ for the vertices.

\subsection*{A comparison with Gaussian weights}
Return to a hull $Q=\conv\{b_i\}_{i=1}^m$ with $0\in\inter Q$.
Suppose now that $\sum_i b_i b_i^T=I_d$ and $m=d+k$.
Then $\sum_i|b_i|^2=d$, so Cauchy--Schwarz in \eqref{eq:trace} gives
$\tr G^{-1/2}\le d\sqrt{k/m}$. Applying it again to the eigenvalues gives
$\tr G^{1/2}\ge d^2/\tr G^{-1/2}\ge d\sqrt{m/k}$.
For $m=2d$ this gives $\tr G^{1/2}\ge\sqrt2\,d$ under the volume
weights \eqref{eq:law}. Ivanov's Conjecture~4.2~\cite{Iva} asks for
the same bound when each vertex of $Q^\circ$ is weighted by the
standard Gaussian measure of its normal cone in $Q^\circ$.

\section{Replacing an enclosing polytope}\label{sec:replace}

The polar of a box $\prod_j[-y_j,y_j]\subseteq L$ with $y_j>0$
is a cross-polytope $Q_y=\conv\{\pm e_j/y_j:1\le j\le d\}$
containing $L^\circ$. We choose the box using the diagonal of $G$.

Call a convex body $L$ \emph{unconditional} if it is invariant under
all coordinate sign changes, and \emph{quadratically convex} if the set of
squared coordinates $\{(x_1^2,\ldots,x_d^2):x\in L\}$ is convex.
The first condition is also called orthosymmetry.
For these two conditions see Donoho, Liu and MacGibbon~\cite{DLM}
and Li and Neykov~\cite[Definition~2.1]{LN}. Both hold for $B_q^d$, $2\le q\le\infty$,
whose squared coordinates fill the nonnegative part of $B_{q/2}^d$.

\begin{theorem}\label{th:replacement}
Let $L$ be an unconditional, quadratically convex body and let
$K=L^\circ\subseteq Q=\conv\{b_1,\ldots,b_m\}$. There is a point
$y\in L$ with positive coordinates such that $K\subseteq Q_y$ and
\begin{equation}\label{eq:replace}
  2\sum_{j=1}^d\frac{a_j}{y_j}
   \le \sum_{i=1}^m\abs{A b_i}
   \qquad\text{for every }A=\diag(a_1,\ldots,a_d),\quad a_j\ge0 .
\end{equation}
In particular, if $r_j=\max_{x\in L}|x_j|$, then
\begin{equation}\label{eq:vein}
       \vein(K)=2\min_{\substack{y\in L\\ y_j>0\ \forall j}}
                                      \sum_{j=1}^d\frac{r_j}{y_j}.
\end{equation}
\end{theorem}

One $Q_y$ works for every choice of weights. In \eqref{eq:replace}
we count all $2d$ images under $A$ even when some weights vanish.

\begin{proof}
Take $y_j=(\E V_j^2)^{1/2}=\sqrt{G_{jj}}$. Each $y_j$ is positive.
Since $V\in Q^\circ\subseteq L$, quadratic convexity puts
$(\E V_j^2)_j$ in the squared-coordinate image of $L$.
Unconditionality now puts $y$ and all its sign changes in $L$,
and convexity puts their entire box there. This proves the containment.

For each coordinate, apply Jensen's inequality to $t^{-1/2}$ in an
orthonormal eigenbasis of $G$, using the squared components of $e_j$
as weights. This gives $(G^{-1/2})_{jj}\ge G_{jj}^{-1/2}$. Thus
\[
 \sum_j a_j/y_j\le \tr(A G^{-1/2})
    =\sum_i\ip{w_i}{A b_i}\le\tfrac12\sum_i |A b_i|
\]
by Lemma~\ref{u:cone}.

To pass to the norm of $K$, let $R=\diag(r_j)$. Each $r_j e_j$
belongs to $L$, by averaging the other coordinate signs at a maximizer.
Consequently the squared-coordinate image contains the simplex with
vertices $0,r_1^2e_1,\ldots,r_d^2e_d$, or equivalently $R\B\subseteq L$.
It follows that
\[
               \norm{x}_K=\max_{v\in L}\ip{x}{v}\ge |Rx|,
               \qquad \norm{e_j}_K=r_j .
\]
Apply \eqref{eq:replace} to $R$. The resulting lower bound is at least
the right side of \eqref{eq:vein}. Conversely every positive $y\in L$
gives a hull $Q_y$ with cost $2\sum_j r_j/y_j$. The minimum exists
because the objective diverges as a coordinate tends to zero.
Strict convexity gives uniqueness of the minimizing $y$.
\end{proof}

We first classify the minimizers for total \emph{Euclidean} vertex
length. Here the objective in the box coordinates is $2\sum_j1/y_j$.
We return to the norm of $K$ after the proof.

\begin{proposition}\label{prop:equality}
Let $L$ be as in Theorem~\ref{th:replacement}. Let $y$ be the unique
minimizer of $\sum_j1/y_j$ over the positive points of $L$, and set
$D=\diag(1/y_1,\ldots,1/y_d)$. A polytope $Q\supseteq L^\circ$
minimizes total Euclidean vertex length among such polytopes if and
only if its vertices are $\pm Du_1,\ldots,\pm Du_d$ for an
orthonormal eigenbasis of $D$.
\end{proposition}

\begin{proof}
Every enclosing polytope of this form has cost $2\tr D$, optimal
by \eqref{eq:replace}. Conversely, suppose the vertices $b_i$ of $Q$
attain the minimum. Then $G_{jj}=y_j^2$ by uniqueness, and equality
in Jensen's inequality makes each $e_j$ an eigenvector of $G$.
Thus $G^{-1/2}=D$. Put $c_i=b_i/|b_i|$. Equality in the trace
estimate gives $w_i=c_i/2$ and $p_i=1/2$. Hence $m=2d$ and
Lemma~\ref{u:cone} gives
\[
                 \ip{Dc_i}{V}=2J_i-1 .
\]
Each vertex $v$ of the facet $\ip{b_i}{v}=1$ of $Q^\circ$
corresponds to a facet of $Q$ with vertex $b_i$. Some simplex of
its triangulation contains this vertex, so $\ip{Dc_i}{v}=1$.
The polar facet spans $\R^d$ since its affine hull misses zero.
Thus $Dc_i=b_i$.

Substituting in \eqref{eq:flux} yields $\sum_i c_i c_i^T=2I_d$.
Thus $2|DV|^2=\sum_i\ip{c_i}{DV}^2=2d$ at every polar vertex, so
$DQ^\circ\subseteq\sqrt d\,\B$. By polarity,
$\sqrt d\,\conv\{c_i\}=\sqrt d\,D^{-1}Q$ contains $\B$.
The $2d$ points $\sqrt d\,c_i$ attain equality in Theorem~\ref{th:ball}.
Hence the $c_i$ form $d$ orthogonal antipodal pairs, and each is an
eigenvector of $D$ since $Dc_i=b_i=|b_i|c_i$.
\end{proof}

For the vertex index, normalize all $r_j$ to one by replacing
$(L,K)$ with $(R^{-1}L,RK)$. In these coordinates $\|x\|_K\ge|x|$
and the minima coincide by \eqref{eq:vein}. Equality must hold at
each vertex. Thus the minimizing polytopes are precisely those
in the proposition with $\|u_j\|_K=1$ for every $j$. Enclosure is essential. For
$L=B_\infty^d$ we have $D=I_d$, yet a rotated $B_1^d$ need not
contain $B_1^d$.

\subsection*{Examples}
Let $1\le p\le2$ and let $q$ be its conjugate exponent. Taking
$L=B_q^d$ in \eqref{eq:vein}, we find by symmetry and strict
convexity of $\sum_j1/y_j$ that $y_j=d^{-1/q}$ at the minimum. Hence
\begin{equation}\label{eq:lp}
                         \vein(B_p^d)=2d^{\,2-1/p}.
\end{equation}
This recovers Bezdek and Litvak's formula for $p=1$
\cite[Proposition~5.1]{BL}. For $p<2$, the only Euclidean unit
vectors of $\ell_p$ norm one are $\pm e_j$. The unique minimizing
hull is therefore $d^{1-1/p}B_1^d$.
For $1<p\le2$, \eqref{eq:lp} also gives the illumination parameter of
$B_p^d$, since this parameter equals the vertex index for smooth
bodies \cite[Section~3]{BL}.

Already in dimension two the coordinate construction fails for $p>2$.
The four vertices of the square $[-1,1]^2$ have total $\ell_p$ length
$4\cdot2^{1/p}$, less than the minimum $4\cdot2^{1-1/p}$ among
enclosing coordinate diamonds.

For an example with blocks of possibly different sizes, let
$x=(x^{(1)},\ldots,x^{(s)})$ with $x^{(j)}\in\R^{d_j}$ and
$\sum_jd_j=d$. Define
\[
 K=\left\{x:\sum_{j=1}^s|x^{(j)}|^p\le1\right\},
 \qquad 1\le p\le2 .
\]
The polar is given by the conjugate block norm, whose squared-coordinate
image is convex since $q/2\ge1$. At fixed block lengths $z_j=|y^{(j)}|$,
the entries of the minimizing $y$ in each block are equal. Thus
\[
 \tfrac12\vein(K)=\min_{\substack{z_j>0\\\norm{z}_q\le1}}
                      \sum_j\frac{d_j^{3/2}}{z_j}
       =\left(\sum_j d_j^{\,3p/(2(2p-1))}\right)^{(2p-1)/p}.
\]
For finite $q$, H\"older's inequality gives the minimum at $z_j$
proportional to $d_j^{3/(2(q+1))}$, with $\|z\|_q=1$.
For $q=\infty$ take $z_j=1$.

\subsection*{Enclosing an ellipsoid}
Every centered ellipsoid $E$ has vertex index $2d^{3/2}$ by linear
invariance. The Euclidean cost depends on the semiaxes $t_j$. With
$Z=\sum_j t_j^{2/3}$ we have
\[
      \inf_{E\subseteq\conv\{b_i\}}\sum_i |b_i|=2 Z^{3/2}.
\]
In principal coordinates, \eqref{eq:replace} with $A=I_d$ reduces
the problem to minimizing $2\sum_j1/y_j$ under $\sum_j t_j^2 y_j^2\le1$.
H\"older's inequality gives the minimum at $y_j=t_j^{-2/3}/\sqrt Z$.
By Proposition~\ref{prop:equality}, the optimal vertices are exactly
$\pm\sqrt Z\,t_j^{2/3}e_j$ in a principal orthonormal basis. Rotations
among axes of equal length preserve $E$ and exhaust the choices.

\section{Coverings and omitted labels}\label{sec:caps}

\begin{lemma}\label{u:baseline}
For $m=d+k$ unit vectors in $\R^d$, $k\ge1$, one has
\[
                         \mu(U)\le\frac{\sqrt k}{d}.
\]
Equality holds if and only if $k\mid d$ and $U$ consists of the vertices
of $k$ regular simplices centered at zero in mutually orthogonal
subspaces of dimension $d/k$.
\end{lemma}

\begin{proof}
We may assume $\mu=\mu(U)>0$. Put $b_i=u_i/\mu$. By
Theorem~\ref{th:scatter},
\[
                  \frac{md^2}{k}\le\sum_i|b_i-\bar b|^2
                          \le\sum_i|b_i|^2=\frac{m}{\mu^2}.
\]
Equality forces the configuration in Theorem~\ref{th:scatter}. Conversely, for orthogonal
regular unit simplices of dimensions $r_1,\ldots,r_k$, the maximum
scalar product with a vector $v$ is at least
$\max_j |v^{(j)}|/r_j$, where $v^{(j)}$ is its component in the $j$th
subspace. This follows from the inradius $1/r_j$ of a regular unit
simplex. For $|v|=1$ this maximum is at least
$(\sum_j r_j^2)^{-1/2}$. For equality, take $v^{(j)}$ to have length
$r_j/(\sum_\ell r_\ell^2)^{1/2}$ and direction opposite a vertex
of the $j$th simplex.
In particular $r_j=d/k$ gives $\mu=\sqrt k/d$.
\end{proof}

\subsection*{Positive spanning sets}
In direct search $\mu$ is the cosine measure. It is positive exactly
when nonnegative combinations of the vectors fill $\R^d$. Such sets
are positive spanning sets, and the minimal ones are positive bases.
For positive bases of sizes $d+1$ and $2d$, N{\ae}vdal~\cite{Nae}
determined the largest cosine measure.
Hare, Jarry-Bolduc and Planiden~\cite[Corollary~34]{HJP}
optimized the cosine measure in their class $\Omega^+$,
also called orthogonally structured positive bases~\cite{HJKR}.
Jarry-Bolduc~\cite[Theorem~3.9]{JB} proves the value
$1/\sqrt{d+2}$ for positive bases of size $2d-1$.
The preprint~\cite[Theorems~3.1 and~7.1]{DS} establishes the optimum
for direct sums and gives a local quadratic bound for all
configurations near a fixed orthogonal union of regular simplices.
The constants depend on the list of simplex dimensions.
Averaging over polar vertices appears in both
\cite[Lemma~3.7]{JB} and \cite[Section~3]{DS}.

The deposited abstract by Z.~He~\cite{He} reports an explicit
neighborhood of each such arrangement and a quadratic estimate there.
In Theorem~\ref{u:stability} we assume only an upper bound on $R$.
We recover the blocks and their dimensions from the directions,
with constants independent of $d$ and $k$.

The factor $m/\mu^2$ appears in bounds on the number of function
evaluations in direct search \cite{KR,DVZ}. Dodangeh, Vicente and
Zhang~\cite[Theorem~4.1]{DVZ} proved the lower bound $cd^2$ for
an absolute constant $c>0$. For a positive spanning set of size $m$,
$0<\mu\le1$, so Lemma~\ref{u:baseline} gives
\[
 \frac{m}{\mu^2}\ge
       \max\left\{m,\frac{md^2}{m-d}\right\}\ge d(d+1).
\]
The two bounds coincide at $m=d(d+1)$. Kone\v{c}n\'y and
Richt\'arik~\cite[Section~1.1]{KR} conjectured the lower bound $d^2$,
which already follows by polarity from Ivanov's estimate
$1/\mu\ge\sqrt m\log(m/(m-d))$ \cite[Corollary~5.2]{Iva}.
Lemma~\ref{u:baseline} improves the logarithmic bound in (5.6) of~\cite{Iva} for every $m>d$,
since $\log x<(x-1)/\sqrt x$ for $x=m/(m-d)>1$.

For $m\le 2d$ we obtain $m/\mu^2\ge 2d^2$, with equality only for
$d$ orthogonal antipodal pairs. For $m>2d$ this can fail. The regular
pentagon gives $5/\cos^2(\pi/5)<8$ \cite[Section~4]{DVZ}.

\subsection{A combinatorial condition for the integer bound}
For a positively spanning list, apply the cone law of
Section~\ref{sec:moment} directly to the unit vectors. The first
inequality of \eqref{eq:jensen} needs no containment hypothesis.
Together with \eqref{eq:trace} and Cauchy--Schwarz it gives
\[
 \frac{d^{3/2}}{\sqrt{\tr G}}\le \tr G^{-1/2}
 \le \left(m\sum_i p_i(1-p_i)\right)^{1/2}\le\sqrt{dk}.
\]
Thus even the mean squared radius satisfies
\begin{equation}\label{u:mean}
        d^2/k\le\tr G=\E|V|^2\le R^2.
\end{equation}
To recover the cost of integral dimensions, we shall keep track of the
labels missing from a facet. Write $S$ for the set of labels omitted by
the sampled simplex. In the next lemma even the distribution on the
sets $S$ can vary. This freedom will let us take limits.

\begin{lemma}\label{u:product}
Partition the labels of $U$ into $k$ blocks of sizes $r_j+1$,
$r_j\ge1$, so $\sum_j r_j=d$. Suppose a square-integrable random
$V\in\mathcal P(U)$ and a random set $S=\{i_1,\ldots,i_k\}$ with
one label $i_j$ from each block satisfy
\[
 \ip{u_i}{V}=1\quad(i\notin S),\qquad
 \E V=0,\qquad \E[V(\textstyle\sum_j u_{i_j})^T]=-I_d .
\]
Then $R^2\ge\E|V|^2\ge\sum_j r_j^2$. Equality in the second
inequality forces a simplex arrangement with the given blocks.
\end{lemma}
\begin{proof}
Put $c_j=\E u_{i_j}$. Within each block the vectors $u_i-c_j$ span
a space of dimension at most $r_j$. The matrix identity forces these
spaces together to span $\R^d$. Since $\sum_j r_j=d$, their sum
is direct and each dimension is $r_j$.

Concatenate orthonormal bases of these spaces into a matrix $T$,
and let $z$ stack the block coordinates of the vectors $u_{i_j}-c_j$.
Then $\E[Vz^T]=-T^{-T}$ and $\E|z_j|^2=1-|c_j|^2$.
Write $T=OH^{1/2}$ with $O$ orthogonal and $H=T^T T$.
For $D=\diag(r_j I_{r_j})$ and $Y=-ODz$ we obtain
\[
 \E |Y|^2=\sum_j r_j^2(1-|c_j|^2),\qquad
 \E\ip{V}{Y}=\tr(DH^{-1/2})\ge\tr D=\sum_j r_j^2 .
\]
The inequality is Jensen's inequality on each diagonal entry,
since $H$ has diagonal one. Expanding $\E|V-Y|^2$ proves the bound.
Equality forces each $c_j=0$, $H=I$ by strict convexity, and
$V=Y=-\sum_jr_j u_{i_j}$. Every label has positive omission
probability, since otherwise its scalar product with $\E V$ would
be one. When $i$ is omitted from block $j$, any other label $\ell$
therefore satisfies $\ip{u_\ell}{u_i}=-1/r_j$ if it belongs to
the same block. This proves the assertion.
\end{proof}

Call a list \emph{generic} if every $d$ columns are linearly independent
and every $d+1$ columns are affinely independent. Every generic
positively spanning list has a simplicial hull, and each label is a
vertex since the columns have unit length. A set $S$ complementary
to a facet will be called a \emph{root}. We say the incidences are
a \emph{product} if there is a partition as in Lemma~\ref{u:product}
for which all roots are transversals, that is, they meet each block once.

\begin{lemma}\label{u:limits}
Every positively spanning list is a limit of generic positively spanning
lists $U_n$, with $R(U_n)\to R(U)$. If a subsequence has product
incidences for one fixed partition, there is a limiting law satisfying
the hypotheses of Lemma~\ref{u:product} for $U$.
\end{lemma}
\begin{proof}
The excluded dependencies are finitely many proper determinant
conditions on the product of spheres. They can be avoided by arbitrarily
small perturbations. Also $|\mu(U_n)-\mu(U)|\le\max_i|u_{n,i}-u_i|$.
Along a further subsequence fix the facet sets and take simultaneous
limits of their probabilities and bounded polar vertices.
All contact equations persist. Lemma~\ref{u:cone} gives the two moment
identities in Lemma~\ref{u:product} by subtracting the included sum from
the total. Both identities pass to the limit, even if a facet acquires
extra contacts or its probability tends to zero.
\end{proof}

\subsection*{Why the maximum matters}
One might try to prove $\E|V|^2\ge B$ without any incidence hypothesis.
This fails already for ten directions in $\R^6$. For $z\in\R^5$ set
\[
 u(z)=\frac{(144-|z|^2,24z)}{144+|z|^2}
\]
and take $z$ from the following list, using both signs in each pair.
\[
 \begin{gathered}
 0,\quad (9,0,0,0,0),\quad (-5,\pm8,0,0,0),\quad
 (-5,0,\pm16,0,0),\\
 (2,-4,0,\pm16,0),\qquad(2,4,0,0,\pm16).
 \end{gathered}
\]
For each nonsingular six-column submatrix $U_F$, solve $U_F^T v=\one$
and retain it if $U^T v\le\one$. All other inequalities are strict
in the 43 retained cases. Weighting by $|\det U_F|$ and normalizing gives
\[
     9.985<\E|V|^2<9.986<10=B(6,4)<\frac{197}{18}=R^2 .
\]
The program \texttt{mean-ten.py} checks these rational calculations
and interior containment of zero. The stability proof below uses
the bound on \emph{every} polar vertex when changing the probabilities.

\section{Moments and exchanges near the continuous bound}
\label{com:section}

Throughout Sections~\ref{com:section}--\ref{tf:section} we take
$1\le k\le d$ and assume that the unit columns of $U$ positively span
$\R^d$. Thus $a\ge2$.
We first take a generic configuration, so its facets have
exactly $d$ labels. Write $J=\ind{S}$ for the indicator of the $k$ omitted labels.
Thus $\one-J$ is the inclusion vector of Section~\ref{sec:moment}. Write $\pi_S$ for the cone probability and
$V=V_S$ for the corresponding polar vertex. The identities of
Lemma~\ref{u:cone} become
\begin{equation}\label{com:flux}
 \E V=0,\qquad \E[V(UJ)^T]=-I_d.
\end{equation}
Set $p=\E J$, $G=\E VV^T$, $F=\gamma UU^T$ and
$M=(k/d)G$, where $\gamma=d/m=1-1/a$ and $a=m/k$.
In particular $\tr M\ge d$ by \eqref{u:mean}.
The scaled slack vector and its error are
\begin{equation}\label{com:slack}
 h=\frac{\one-U^TV}{a},\qquad
 \zeta=h-J,\qquad e=|\zeta|.
\end{equation}
Both $h$ and $\zeta$ vanish off $S$, and $h$ is positive on $S$.

Consider first the case of $k$ orthogonal regular simplices of the same
dimension $r=d/k$. The polar vertex has component $-r u_i$ in a block
whose omitted label is $i$. Hence $h=J$. The $k$ omissions are independent
and uniform by symmetry, so $G=rI$ and $F=M=I$. We shall estimate
how far these identities can fail when the squared radius is close
to $d^2/k$. The next estimate also applies to $k=3$, where
we need explicit constants.

\begin{lemma}[Inverse trace estimate]\label{com:inverse}
Suppose $\tr M\le d+\eps$, where $\eps\ge0$.
If $x_1,\ldots,x_d$ are the positive square roots of the eigenvalues of
$F^{1/2}MF^{1/2}$, then
\begin{align}
 \sum_{r=1}^d x_r^{-2}
 &\le d-a\sum_i(p_i-a^{-1})^2,
 &2\sum_{r=1}^d x_r&\le2d+\eps.\label{com:spectral} \\
 \E e^2&=\frac{\tr(FM)-d}{a}.&&\label{com:exact-cost}
\end{align}
In particular, if $b>1$ and $2b+b^{-2}-3>\eps$, then
\begin{equation}\label{com:inverse-bound}
 \tr(FM)-d\le\eps+
 \frac{b^2}{2b+1}\left(\eps-a\sum_i(p_i-a^{-1})^2\right).
\end{equation}
\end{lemma}

\begin{proof}
Let $C=\Cov J$ and $O=(UU^T)^{-1/2}U$.
The cross covariance in \eqref{com:flux} implies $G\succ0$ and, on
expanding the covariance of $UJ-\E UJ+G^{-1}V$, gives
\begin{equation}\label{com:schur}
 UCU^T\succeq G^{-1}.
\end{equation}
Consequently
\[
 \sum_r x_r^{-2}
 =a\tr((UU^T)^{-1}G^{-1})
 \le a\tr(OCO^T)\le a\tr C
 =d-a\sum_i(p_i-a^{-1})^2.
\]
The nuclear norm inequality gives
$\sum_r x_r\le\sqrt{\tr F\tr M}\le d+\eps/2$.
Since $\E h=\one/a$ and $h^TJ=\one^Th$,
\[
 \E e^2=\frac{m+\tr(GUU^T)}{a^2}-k
          =\frac{\tr(FM)-d}{a},
\]
which proves \eqref{com:exact-cost}.
Finally,
\[
 \sum_r\frac{(x_r-1)^2(2x_r+1)}{x_r^2}
       +a\sum_i(p_i-a^{-1})^2\le\eps.
\]
Here the summand equals $2x_r+x_r^{-2}-3$ and is nonnegative.
Its monotonicity for $x_r>1$ forces $x_r<b$. Thus
$\sum_r(x_r-1)^2\le b^2(\eps-a\sum_i(p_i-a^{-1})^2)/(2b+1)$.
Combining this with $2\sum_r(x_r-1)\le\eps$ proves the claim.
\end{proof}

\subsection{Finding the blocks in the kernel}
For the stability theorem we let $\eps\to0$, allowing both $d$ and $k$
to vary. All implicit constants are absolute. At the end of
Section~\ref{tf:section} we pass from sequences to a single choice of
constants in Theorem~\ref{u:stability}.

Lemma~\ref{cl:clusters} groups the labels by their kernel columns.
Proposition~\ref{trn:count} shows that exactly $k$ groups remain.
We then choose one representative of each group independently.
This gives a positive relation among the directions
(Lemma~\ref{trn:uniform}) and a bound on the error in their Gram
matrix (Proposition~\ref{tf:certificate} and Lemma~\ref{tf:gram}).

In the equal-dimensional example, the indicators of the blocks form
an orthogonal basis of $\ker U$. Our aim is to recover the partition
from an arbitrary basis of this kernel when the radius is nearly optimal.

Let $P$ be the orthogonal projection onto the row space of $U$ and $Q=I-P$.
We use $\dagger$ for the Moore--Penrose inverse, $\preceq$ for the
positive semidefinite order, and $\|\cdot\|_F$ and $\|\cdot\|_{\op}$
for the Frobenius and operator norms.
Put
\[
 K=U^TU,\qquad A=K^\dagger,\qquad A_0=A-\gamma P,
 \qquad v=h-\one/a.
\]
Thus $A_0$ vanishes on $\ker U$, and
$|V|^2/a^2=v^TAv$.
Choose $X\in\R^{k\times m}$ with $X^TX=aQ$ and $XX^T=aI_k$,
write $x_i$ for its columns, and set $d_i=|x_i|^2-1$.
Write $X_S$ for the columns indexed by $S$. We have $Xh=X\one/a$
at every root. In the example, a choice of coordinates makes $x_i$
the $j$th coordinate vector for every $i$ in block $j$.
Then $A_0=0$ and each $d_i=0$. Thus we look
for groups of nearly coincident columns of $X$.

\begin{lemma}[Uniform moment estimates]\label{com:moments}
There are absolute constants $\eps_0>0$ and $C_0$ such that, whenever
\begin{equation}\label{com:radius-window}
 R^2\le d^2/k+(a-1)\eps,\qquad 0\le\eps\le\eps_0,
\end{equation}
the loss $\ell=(R^2-|V|^2)/a^2$ is nonnegative and
\begin{align}
 \|F-I\|_F^2+\|M-I\|_F^2&\le4\eps,
 &\E e^2&\le3\eps/a,\label{com:frame}\\
 \|A_0\|_F^2+|\tr A_0|&\le C_0\eps,
 &\E(\ell+|A_0v|^2)&\le C_0\eps/a,\label{com:loss}\\
 \Cov h&\preceq C_0P/a,
 &\Cov J&\preceq C_0I/a.\label{com:covariances}
\end{align}
All singular values of $U$ lie between $1/2$ and $2$. Moreover,
\begin{align}
 p_i&=a^{-1}(1+O(\sqrt\eps)),
 &\sum_i(p_i-a^{-1})^2&\le C_0\eps/a^2,\label{com:marginals}\\
 \sum_i\frac{(Q_{ii}-p_i)^2}{Q_{ii}}&\le C_0\eps,
 &\frac1a\sum_i\min(d_i^2,|d_i|)&\le C_0\eps.\label{com:leverage}
\end{align}
The constants in the $O$ notation are absolute. The selected columns satisfy
\begin{equation}\label{com:selected}
 \E\sum_{j\in S}\min(d_j^2,|d_j|)\le C_0\eps,
 \quad\left|\E\sum_{j\in S}d_j\right|\le C_0\eps,
 \quad\E|X_S^Ty|^2\le2|y|^2\quad(y\in\R^k).
\end{equation}
\end{lemma}

The proof is in Appendix~\ref{u:est}.

\begin{lemma}[Exchange and reversal]\label{com:exchange}
For each root $S$ and each $i\notin S$ there is a unique adjacent
root $T=S-\{j\}+\{i\}$, with $j\in S$. The operation
$(S,i)\mapsto(T,j)$ is an involution and
\begin{equation}\label{com:determinant}
 \pi_Sh_{S,j}=\pi_Th_{T,i}.
\end{equation}
More generally, $\pi_Sh_{S,j}$ depends only on the unchanged
$(k-1)$-set $S\setminus\{j\}$.
Let $e_j$ denote a coordinate vector. For $g=X_S^{-1}x_i$,
with coordinates indexed by $S$, one has
\begin{equation}\label{com:coordinates}
 h_{T,i}g=h_S|_S-h_T|_S,
 \qquad g_j=\frac{h_{S,j}}{h_{T,i}}=\frac{\pi_T}{\pi_S},
 \qquad |g-e_j|\le\frac{e_S+e_T}{h_{T,i}}.
\end{equation}
In particular every nonnegative function $f$ of roots satisfies
\begin{equation}\label{com:reversal}
 \E_S\sum_{i\notin S}\frac{\pi_{T(S,i)}}{\pi_S}f(T(S,i))
 =d\E f.
\end{equation}
\end{lemma}

\begin{proof}
Removing $i$ from the facet complementary to $S$ gives a ridge,
which belongs to exactly two facets. This proves uniqueness and the
involution. The cone probability is proportional to the absolute
determinant of its $d$ columns. Adjoin $u_j$ and a final row of ones.
The resulting augmented determinant is the facet determinant times
$1-u_j^TV_S=ah_{S,j}$, up to sign. Its columns are exactly the
complement of $S\setminus\{j\}$, which proves the stronger
constant assertion and \eqref{com:determinant}.
The complementary $d$ columns of $U$ are independent, so $X_S$ is
invertible. Now $Xh_S=Xh_T$ gives the first identity in
\eqref{com:coordinates}. Its $j$th coordinate gives the second.
Identify $j$ with $i$ when comparing the two supported slack
vectors to their all-ones vectors. Their difference, divided by
$h_{T,i}$, is $g-e_j$, proving the norm bound.
Finally change variables by the directed-edge involution to obtain
\eqref{com:reversal}.
\end{proof}

\subsection{Clusters of kernel columns}

The exchange identities turn the mean slack estimate into a statement
about every kernel column.  To do this we count the
exchanges that can lead to a given omission set.
We use the notation of Lemmas~\ref{com:moments} and~\ref{com:exchange}.
All assertions below are uniform along sequences of generic configurations
with $\eps\to0$ and $a\ge2$.

\begin{lemma}\label{cl:clusters}
There are disjoint nonempty classes $C_1,\ldots,C_r$ of labels and a set
$\mathcal E$ of remaining labels with the following properties.  The constants
are absolute, and the assertions hold for sufficiently small $\eps$.
\begin{enumerate}
\item One has $r\le k$.  Within each class,
\begin{equation}\label{cl:long}
 \bigl|\norm{x_i}-1\bigr|\le C\sqrt\eps,
 \qquad \norm{x_i-x_l}\le C\sqrt\eps
 \quad(i,l\in C_j).
\end{equation}
Columns in different classes are at distance at least $1/5$.
If $n_j=|C_j|$ and $\nu_j=n_j/a$, then
\begin{equation}\label{cl:sizes}
 0.9a\le n_j\le(1+C\sqrt\eps)a,
 \qquad
 1-C\eps-C\sqrt{\eps/a}\le \nu_j\le1+C\sqrt\eps.
\end{equation}
\item For $i\in\mathcal E$ one has $0<\norm{x_i}\le C\sqrt\eps$, and
\begin{equation}\label{cl:short}
 \sum_{i\in\mathcal E}\norm{x_i}^{-2}\le Ca\eps,
 \qquad |\mathcal E|\le Ca\eps^2,
 \qquad \sum_{i\in\mathcal E}p_i\le C\eps^2.
\end{equation}
With probability $1-O(\eps)$ the omission set meets every class and
contains no label of $\mathcal E$.  Repeated selections within a class are not
excluded by this assertion.
\item Let $c_j=\ind{C_j}$, $t_j=Pc_j$,
$\bar x_j=n_j^{-1}\sum_{i\in C_j}x_i$, and
$\eta_j=\norm{t_j}^2/a$.  Then
\begin{equation}\label{cl:indicators}
 \eta_j=\nu_j(1-\nu_j\norm{\bar x_j}^2)=O(\sqrt\eps),
 \qquad \norm{t_j}_\infty=O(\eps^{1/4}).
\end{equation}
Moreover, $H_j=c_j^Th$ has mean $\nu_j$ and variance at most $C\eta_j$.
\item For each fixed label $i$ there is an event $\mathcal A_i$ of
probability at least $0.98$ on which every selected column has squared
length $1+O(\sqrt\eps)$ and the insertion of $i$ replaces a label $j$
with
\begin{equation}\label{cl:insertion}
 x_i=X_Sg_i,\qquad \norm{g_i-f_j}\le C\sqrt\eps.
\end{equation}
Here $f_j$ is the coordinate vector for the position of $j$ in $S$.
If $i\in S$, the insertion is the loop $j=i$ and $g_i=f_i$.
The event is allowed to depend on $i$.
\end{enumerate}
\end{lemma}

Here is the idea behind the estimates. Insert a fixed label $i$ into
a random omission set. If the old and new errors are small, the
exchange identity forces the incoming column to have coordinates
close to those of the outgoing column in this basis. The basis
itself may be poorly conditioned. Instead we bound how often an
exchange can arrive at the same omission set, using $XX^T=aI$.
This gives many nearby columns for every column of nearly unit
length. A second application, now to two columns at once, controls
the diameter of each class. The count of missing classes uses the
reverse exchanges. Appendix~\ref{u:clusterproof} gives the proof.

If $a$ stays bounded, \eqref{cl:short} immediately gives
$\mathcal E=\varnothing$ for sufficiently small $\eps$, and
\eqref{cl:indicators} gives $\max_j a\eta_j=o(1)$.
When $a\to\infty$, the latter assertion requires the translations
in the next section.

\section{Translations and integer cluster counts}
\label{trn:section}

Two labels from one cluster may still be omitted together, and some
columns may be short. We shall exclude short columns and show that
almost every root meets each cluster exactly once. Real translations
of the polar control the error in each cluster. A complex translation
uses the integrality of the omission count to bound the sum of the
errors independently of the number of clusters.

Let $1\le k\le d$. We work along a sequence of generic configurations with
\[
 R^2\le d^2/k+(a-1)\eps,\qquad \eps\longrightarrow0.
\]
All asymptotic statements below are uniform over the clusters and labels.
The constants in the final estimates are absolute. For each regular
cluster $C$ from Lemma~\ref{cl:clusters}, put
\[
 c_C=\one_C,\quad n_C=|C|,\quad \nu_C=n_C/a,\quad
 t_C=Pc_C,\quad \eta_C=|t_C|^2/a,\quad
 H_C=c_C^Th,\quad K_C=c_C^TJ.
\]
Write $\Pi$ for the orthogonal projection onto the span of the $c_C$,
and $\bar x_C=n_C^{-1}\sum_{i\in C}x_i$.

\begin{proposition}\label{trn:count}
For all sufficiently late members of the sequence there are exactly $k$
regular clusters and no short columns. Moreover,
\begin{gather}
 c_*:=\sum_C\eta_C=O(\eps),\qquad
 \tr(\Pi P)=O(\eps),\qquad
 \sum_C(\nu_C-1)^2=O(\eps),\label{trn:count-estimates}\\
 W:=\frac1a\sum_C\sum_{i\in C}|x_i-\bar x_C|^2
 =\tr(\Pi P),\qquad
 \Prob\{K_C=1\text{ for all }C\}=1-O(\eps).
 \label{trn:dispersion}
\end{gather}
The cluster diameters are $O(\sqrt\eps)$ and
$\norm{X_S}_{\op}\le2$ with probability tending to one under the original
cone law. Along any subsequence on which $a$ is bounded, all cluster sizes
equal $a$, and $a$ is an integer. In particular all cluster sizes are at
least two, and
\[
 (a-1)/2\le n_C-1\le2(a-1)
\]
eventually.
\end{proposition}

\subsection{The translated cone identity}

The weights below are the Wachspress coordinates of a point in the
simple polar, written with a common denominator
\cite[(2.3)--(2.4)]{FGS}. We derive the identity to make clear why
we may also use complex arguments.
For a positive vector $f\in\one+\im P$, define
\[
 F_f(S)=\prod_{i\in S}f_i,\qquad
 \pi_f(S)=\frac{\pi(S)F_f(S)}{\E F_f}.
\]
Choose $b\in\R^d$ with $f=\one-U^Tb$. The polar of the translated
polytope $\{v:U^Tv\le\one\}-b$ is
$\conv\{u_i/f_i\}$. The projective map
$y\mapsto y/(1-y\cdot b)$ maps each old facet simplex to the
corresponding new one. If its omitted set is $S$, its cone volume is
multiplied by $\prod_{i\notin S}f_i^{-1}$. Multiplication by the common
factor $\prod_i f_i$ gives precisely the weights $\pi_f$.
The polar vertex becomes $V-b$. The zero-flux identity for the boundary
of this transformed convex hull therefore gives $\E_fV=b$, and hence
\begin{equation}\label{trn:polynomial}
 \E_fh=f/a,\qquad
 \E\big[(ah-f)F_f\big]=0.
\end{equation}
Here the original values $h$ and $V$ are fixed observables.
The second identity is polynomial in $f$. Since it holds on a real open
subset of $\one+\im P$, it holds on its complexification as well.
No complex probability measure is required.

\subsection{Paired real translations}

The complex argument will require $|t_C|^2=a\eta_C=o(1)$ at every
cluster. For bounded $a$ this follows from Lemma~\ref{cl:clusters}.
In that case even the cluster sizes must eventually coincide, and we
can bypass the change of sampling law in Section~\ref{tf:section}.
Suppose now that $a\to\infty$. Fix a cluster and abbreviate
$t=t_C$, $\eta=\eta_C$, $\nu=\nu_C$, $H=H_C$, and $K=K_C$.
Fix a constant $M>0$. For $|s|\le M$ set $f=\one+st$ and
$D_f=\diag(f)$. Lemma~\ref{cl:clusters} gives
$\norm{t}_\infty=o(1)$, so $1/2\le f_i\le2$ eventually.
Let $\E_s$ denote expectation under $\pi_f$, and put
$C_s=\Cov_s(h)$ and $L_s=\E_s e^2$.

Differentiating \eqref{trn:polynomial} in every row-space direction gives
\[
 \E_s[(h-f/a)J^T]D_f^{-1}P=P/a.
\]
Since $Qh=Q\one/a$ is constant, $C_s=PC_sP$.
The inverse of $PD_f^{-1}P$ on $\im P$, extended by zero, is
\[
 B_s=PD_fP-PD_fQ(QD_fQ)^{-1}QD_fP.
\]
Indeed this is the Schur complement of the $Q$ block of $D_f$.
The inverse in this expression acts on $\im Q$.
Using $J=h-\zeta$ now yields
\begin{equation}\label{trn:covariance}
 C_s=B_s/a+\E_s[(h-f/a)\zeta^T]D_f^{-1}B_s,
 \qquad \norm{C_s}_{\op}\le4/a+16L_s.
\end{equation}
For the inequality, $\norm{B_s}_{\op}\le2$ and
$\norm{D_f^{-1}B_s}_{\op}\le4$. Testing in a maximum-variance direction
gives $\norm{C_s}_{\op}\le2/a+4\sqrt{\norm{C_s}_{\op}L_s}$.
Apply $4\sqrt{xy}\le x/2+8y$.

The radius estimate at a single translation contains a linear term
of unknown sign. We shall cancel it by averaging at $s$ and $-s$. Write $T=\diag(t)$ and
$A_0=(U^TU)^\dagger-\gamma P$ as in Lemma~\ref{com:moments}.
Pairing \eqref{trn:covariance} with $A_0$ gives an error at most
\[
 4\sqrt{L_s\E_s|A_0(h-f/a)|^2}
 \le C\sqrt\eps\,(L_s+1/a).
\]
The last bound uses \eqref{trn:covariance} and
$\norm{A_0}_F^2=O(\eps)$. Expanding the Schur complement gives
\[
 B_s=P+sPTP-s^2PTQ(QD_fQ)^{-1}QTP.
\]
The last term before its minus sign is positive semidefinite, with trace
at most
\[
 2s^2\norm{QTP}_F^2
 \le2M^2\sum_i Q_{ii}t_i^2\le C M^2\eta.
\]
Here $\max_iQ_{ii}\le C/a$ by Lemma~\ref{cl:clusters}.
Since $\E_s v=st/a$, $\tr A_0=O(\eps)$, and
$\norm{A_0}_{\op}=O(\sqrt\eps)$, we obtain, uniformly for this fixed $M$,
\begin{equation}\label{trn:linear-trace}
 \E_s(v^TA_0v)
 =\frac{s}{a}\tr(A_0T)+o(1/a)+O(\sqrt\eps)L_s.
\end{equation}
For clarity, the omitted terms are bounded by
$C\eps/a+C_M\sqrt\eps\,\eta/a+C\sqrt\eps/a$.
This includes the separate mean term $s^2t^TA_0t/a^2$.

The support identities $h^TJ=\one^Th$ and $|J|^2=k$ imply exactly
\[
 \E_s|v|^2=L_s+k\gamma+2\gamma s\one^Tt/a.
\]
At every vertex, the assumed radius bound reads
\[
 \gamma|v|^2+v^TA_0v
 \le k\gamma^2+(a-1)\eps/a^2.
\]
Average this inequality at $s$ and $-s$, using
\eqref{trn:linear-trace}. Both linear terms cancel. Nonnegativity of
$L_s,L_{-s}$ and absorption of their $O(\sqrt\eps)$ coefficients give
\begin{equation}\label{trn:shifted}
 \sup_{C,\,|s|\le M}L_s=o(1/a),\qquad
 \norm{\Cov_s h}_{\op}\le5/a,\qquad
 \norm{\Cov_s J}_{\op}\le12/a.
\end{equation}
The last estimate follows from $J=h-\zeta$.
The numerical constants are independent of $M$. Only the index beyond
which they hold depends on $M$.

We next amplify a small translation of the mean of a cluster count.
Equation~\eqref{trn:polynomial} and \eqref{trn:shifted} imply
\[
 \E_sH=\nu+s\eta,\qquad \Var_sH\le5\eta.
\]
Use the fixed observable $D=(H-1)\ind{K=1}$.
On $K=1$, $H-1$ is a single coordinate of $\zeta$, so
$\E_sD^2=o(1/a)$. Differentiating the product weights gives
\begin{equation}\label{trn:singleton}
 \left|\frac{d}{ds}\E_sD\right|
 =|\Cov_s(D,J^TD_f^{-1}t)|
 \le o(a^{-1/2})\sqrt{48\eta}.
\end{equation}
Eventually $|\E_sH-1|\le1/8$ throughout the fixed interval.
On $|H-1|\ge1/4$ one has
$|H-1|\le16|H-\E_sH|^2$.
On the remaining event with $K\ne1$, $K=0$ is impossible because $H=0$
there. If $K\ge2$, then
\[
 e\ge\frac{|H-K|}{\sqrt K}
 >\frac{K-5/4}{\sqrt K}>1/2.
\]
Consequently
\[
 |\E_s(H-1)-\E_sD|\le80\eta+o(1/a).
\]
Choose $M=200$ so that $2M>160$. The endpoint means differ by $400\eta$, the two tail
errors cost at most $160\eta+o(1/a)$, and
\eqref{trn:singleton} bounds the remaining difference. Thus
\begin{equation}\label{trn:small-phase}
 240\eta\le o(1)\sqrt{\eta/a}+o(1/a),\qquad
 \sup_C a\eta_C=o(1).
\end{equation}
The last implication follows by setting $x=a\eta$ and absorbing
$o(1)\sqrt x$ with Young's inequality.
If $a$ is bounded instead, \eqref{trn:small-phase} already follows from
$\sup_C\eta_C=o(1)$ in Lemma~\ref{cl:clusters}. The rest of the argument
therefore applies to both regimes.

\subsection{Integer phases and the total error}

Put $\theta=2\pi$ and, for each cluster, define
\[
 F_C=\prod_{i\in S}(1+\mathrm i\theta t_{C,i}),\qquad
 l_i=\log(1+\mathrm i\theta t_{C,i})-\mathrm i\theta t_{C,i}.
\]
The logarithm is principal, and
$|l_i|\le C t_{C,i}^2$ and
$0\le\Re l_i\le\theta^2t_{C,i}^2/2$.
Summing the complex version of \eqref{trn:polynomial} over the cluster
gives
\begin{equation}\label{trn:character}
 \E[(H_C-\nu_C)F_C]=\mathrm i\theta\eta_C\E F_C.
\end{equation}
The integer count $K_C$ removes the large part of the phase. Indeed
$Qh=Q\one/a$ and $J=h-\zeta$ give
\[
 J^Tt_C=K_C-c_C^TQ\one/a+c_C^TQ\zeta.
\]
Since $e^{\mathrm i\theta K_C}=1$, comparison with the constant
\[
 F_C^0=\exp(-\mathrm i\theta c_C^TQ\one/a+p^Tl)
\]
only involves $\mathrm i\theta c_C^TQ\zeta+(J-p)^Tl$.
At every root, \eqref{trn:small-phase} gives
$0\le\Re(J^Tl)\le C|t_C|^2=Ca\eta_C=o(1)$. Also
$0\le\Re(p^Tl)\le C\eta_C$, since $p_i\le2/a$.
Integrating the exponential
along the segment between these exponents, and using the covariance
bound for $J$ on the real and imaginary parts of $l$, gives
\begin{equation}\label{trn:phase-error}
 \E|F_C-F_C^0|^2
 \le C\left(\E|c_C^TQ\zeta|^2+
                   \norm{t_C}_\infty^2\eta_C\right).
\end{equation}
In detail,
$\E|(J-p)^Tl|^2\le C\norm{l}^2/a
\le C\norm{t_C}_\infty^2\eta_C$.
Also $|F_C^0|\ge1$, while each right-hand side in
\eqref{trn:phase-error} tends uniformly to zero, since
$\E|c_C^TQ\zeta|^2\le n_C\E e^2=O(\eps)$.
Hence $|\E F_C|\ge1/2$ eventually.
Subtract $F_C^0$ in the left side of \eqref{trn:character}, and use
$\Var H_C\le C\eta_C$. Cauchy--Schwarz gives
\[
 \eta_C\le C\E|F_C-F_C^0|^2.
\]
This also holds when $\eta_C=0$.

The normalized disjoint indicators $c_C/\sqrt{n_C}$ are orthonormal.
Therefore
\[
 \sum_C\E|c_C^TQ\zeta|^2
 \le (\max_C n_C)\E|Q\zeta|^2
 \le Ca\E e^2=O(\eps).
\]
Summing \eqref{trn:phase-error} thus yields
$c_*\le C\eps+o(1)c_*$. Absorption proves
\begin{equation}\label{trn:summed}
 c_*=O(\eps),\qquad
 \tr(\Pi P)=\sum_C\eta_C/\nu_C=O(\eps).
\end{equation}
In particular the constant in this estimate does not depend on the
number or sizes of the clusters.

\subsection{Counting the clusters and excluding short columns}

The original moment bound and disjointness give
\[
 \sum_C\E(K_C-H_C)^2\le(\max_C n_C)\E e^2=O(\eps),
 \qquad \sum_C\Var K_C=O(\eps).
\]
Here the second estimate follows from
$\Var H_C\le C\eta_C$ and \eqref{trn:summed}.
Uniformly $\E K_C=1+o(1)$, by $\nu_C=1+o(1)$ and the marginal estimate
in Lemma~\ref{com:moments}. For any integer $K$ with
$|\E K-1|\le1/2$ one has
$(K-1)^2\le4(K-\E K)^2$ pointwise. Hence
\[
 \E\sum_C(K_C-1)^2=O(\eps).
\]
With probability $1-O(\eps)$ each regular cluster occurs exactly once.
By \eqref{cl:short}, the probability that the omission set contains
any short label is at most $\sum_{i\in\mathcal E}p_i=O(\eps^2)$.
Thus with positive probability we have one label per regular cluster
and no short label. Since the omission set has size $k$, there are
exactly $k$ regular clusters.
Jensen's inequality also gives
\[
 \sum_C(\nu_C-1)^2
 \le\E\sum_C(H_C-1)^2=O(\eps).
\]

At this stage short labels have not been deleted. Their squared lengths
are included in the exact identity
\[
 \frac1a\norm{X(I-\Pi)}_F^2
 =k-\tr(\Pi Q)=\tr(\Pi P)=O(\eps).
\]
Let $Y$ be the $k$ by $k$ matrix with columns $\bar x_C$.
Then
\[
 Y\diag(\nu_C)Y^T=X\Pi X^T/a=I+o_{\op}(1).
\]
Its singular values therefore tend uniformly to one.
Moreover, $p_i\le2/a$ implies that the expected sum of the selected
regular columns' squared deviations from their cluster means is
$O(\eps)$. With probability tending to one a root is a transversal of
the regular clusters, has no short label, and its matrix $X_S$, ordered
by cluster, differs from $Y$ in Frobenius norm by $o(1)$.
In particular $\norm{X_S}_{\op}\le2$ with probability tending to one.

If a short label $i$ existed, intersect this event with its fixed-label
insertion event from Lemma~\ref{cl:clusters}, of probability at least $0.98$. At a root in their intersection, some regular selected label $j$
satisfies
\[
 x_i=X_Sg_i,\qquad
 |g_i-e_j|\le C\sqrt\eps,
 \qquad |x_i-x_j|\le2C\sqrt\eps.
\]
Here $e_j$ denotes the coordinate vector indexed by $j$.
This contradicts $|x_i|=O(\sqrt\eps)$ and
$|x_j|=1+O(\sqrt\eps)$. Thus there are no short labels, and the preceding
trace identity is exactly \eqref{trn:dispersion}. It also shows
$c_*\le(\max_C \nu_C)W\le2W$ eventually.

Finally, if $a$ stays bounded, uniform $\nu_C\to1$ forces all integer
$n_C$ to be equal for large index. Their sum is $ak$, so each equals $a$.
If $a\to\infty$, $n_C/a\to1$ directly gives the remaining size bounds.
Every sequence has subsequences in one of these two regimes, which
completes the proof of Proposition~\ref{trn:count}.

\subsection{Independent representatives and the common relation}

The cluster estimates give many well-conditioned bases. They do not yet
give a positive relation whose coefficients are almost constant on each
cluster. We obtain that relation by choosing representatives independently
and applying the bound on the largest polar radius.

We continue along a sequence with $\eps\to0$ and use the partition
$C_1,\ldots,C_k$ of Proposition~\ref{trn:count}. Put
\[
 n_j=|C_j|,\qquad \nu_j=n_j/a,\qquad
 \bar x_j=\frac1{n_j}\sum_{i\in C_j}x_i,\qquad
 Y=[\bar x_1\ \cdots\ \bar x_k].
\]
Write $\nu=(\nu_1,\ldots,\nu_k)^T$. Let $N$ have column $f_j$ at every label in $C_j$, where $f_j$ is the
$j$th coordinate vector in $\R^k$, and let $\Pi$ project onto the
cluster-constant vectors in $\R^m$. The preceding estimates give
\begin{equation}\label{trn:basis-dispersion}
 \begin{gathered}
 |\nu-\one|^2=o(1),\qquad
 W:=\frac1a\sum_j\sum_{i\in C_j}|x_i-\bar x_j|^2
       =\tr(\Pi P)=O(\eps),\\
 \max_j\mathop{\rm diam}\{x_i:i\in C_j\}=O(\sqrt\eps).
 \end{gathered}
\end{equation}
All estimates below are uniform in the number of clusters. The argument
uses $a\ge2$ and does not require $a\to\infty$.

\begin{lemma}\label{trn:bases}
There is an event $\mathcal H$ of cone probability bounded below by an
absolute positive constant on which every omission set $S$ is a
transversal. In cluster order, put $G_S=X_S^{-1}X$ and
$D_S=X_S^{-1}Y$, and write $g_{S,i}$ for column $i$ of $G_S$. Uniformly on
$\mathcal H$,
\begin{align}
 \|X_S\|_{\op}+\|X_S^{-1}\|_{\op}&=O(1),\notag\\
 \max_{i\in C_j}|g_{S,i}-f_j|&=O(\sqrt\eps),
 &\frac1a\|G_S-N\|_F^2+\|D_S-I\|_F^2&=o(1),\label{trn:reference}\\
 e_S^2+\operatorname{loss}_S+|A_0v_S|^2&=O(\eps/a).
 \notag
\end{align}
Here $v_S=h_S-\one/a$ and
$\operatorname{loss}_S=(R^2-|V_S|^2)/a^2$.
Every single replacement of a selected label by a label in its cluster
is a feasible omission set, with $\pi_T/\pi_S$ bounded above and away from zero for the resulting root $T$.

Set $r_j=n_j-1$ and $\rho_j=r_j/(a-1)$. There is a unique
$y\in\ker U$ with arithmetic mean $\rho_j$ on $C_j$. If
\[
 b_i=y_i-\rho_j\quad(i\in C_j),\qquad
 D_y^2=\frac1a\sum_i b_i^2,
\]
then
\begin{equation}\label{trn:pointwise-relation}
                  \max_i|b_i|=o(1)(1+D_y).
\end{equation}
\end{lemma}

To prove the lemma, first choose a typical transversal. The matrix
of its columns is close to the matrix of cluster averages. The
averages determine $y$ uniquely. To bound a single coefficient of
$y$, compare the polar radius at a transversal with the radius after
one exchange, and then average over the starting transversal.
The details are in Appendix~\ref{u:indproof}.

\begin{lemma}\label{trn:uniform}
The relation in Lemma~\ref{trn:bases} satisfies
\[
                      D_y=o(1),\qquad \max_i|b_i|=o(1).
\]
Consequently $\lambda=(a-1)y$ is positive, $U\lambda=0$, and, on $C_j$,
the ratios $\omega_i=\lambda_i/r_j$ satisfy
\begin{equation}\label{trn:tilt-input}
 \frac1{n_j}\sum_{i\in C_j}\lambda_i=r_j,\qquad
 \max_i|\omega_i-1|=o(1),\qquad
 \sum_j\frac1{n_j}\sum_{i\in C_j}(\omega_i-1)^2=o(1).
\end{equation}
Choosing one label uniformly and independently in every cluster gives a
feasible omission set with probability $1-o(1)$.
\end{lemma}

For the proof, suppose the dispersion $D_y$ stays away from zero.
Under independent choices the constraint $U y=0$ makes the sum
of the selected coefficients control the total slack. A fourth moment
bound gives a fluctuation of this sum in the direction that increases
the radius, with probability bounded below. The quadratic error in
the radius tends to zero in probability, so some feasible choice
violates the assumed radius bound. We give the estimates in
Appendix~\ref{u:indproof}.

\section{A quadratic certificate and stability}
\label{tf:section}

The cone law samples only feasible omissions, but its coordinates are
dependent. Independent choices simplify second moments, at the cost
of sometimes choosing an infeasible set. We show how to retain the
sharp bound despite this loss.

We first consider the case $a\to\infty$ along a sequence with
$\eps=(R^2-d^2/k)/(a-1)\to0$.  Write $C_1,\ldots,C_k$ for the blocks
from Proposition~\ref{trn:count}, $n_j=|C_j|$ and $r_j=n_j-1$.  Lemmas
\ref{trn:bases} and \ref{trn:uniform} give a positive dependence
\begin{equation}\label{tf:relation}
 \begin{gathered}
 U\lambda=0,\qquad \lambda_i=r_j\omega_i\quad(i\in C_j),\qquad \E_j\omega_i=1,\\
 \max_i|\omega_i-1|=o(1),\qquad \sum_j\E_j(\omega_i-1)^2=o(1),
 \end{gathered}
\end{equation}
where $\E_j$ denotes uniform averaging on $C_j$.  Also
$\sum_j(n_j/a-1)^2=o(1)$, so $r_j/(a-1)\to1$ uniformly.

\subsection{Harmonic sampling}
We want the mean of $\lambda_i u_i$ in a block to be a multiple of
its ordinary centroid. Sampling with probability proportional to
$1/\lambda_i$ cancels the varying coefficient and makes
$\E\lambda_{i_j}^2=r_j\E\lambda_{i_j}$. Put
\[
 \mu_j=(\E_j\omega_i^{-1})^{-1},\qquad
 q_i=\frac{\mu_j}{n_j\omega_i}\quad(i\in C_j).
\]
Choose $i_j\in C_j$ independently with probabilities $q_i$.
Unsubscripted expectations in this argument refer to these choices.  The arithmetic and harmonic means give $\mu_j\le1$, and
\begin{equation}\label{tf:tilt-small}
 \sum_j(1-\mu_j)
 \le\sum_j(\mu_j^{-1}-1)
 =\sum_j\E_j\frac{(\omega_i-1)^2}{\omega_i}=o(1),\qquad
 \sum_j\E_j(n_jq_i-1)^2=o(1).
\end{equation}
In particular $q_i\asymp1/a$ uniformly.

Which independent choices are actual roots? Fix a reference root
$S\in\mathcal H$ from Lemma~\ref{trn:bases}. Write $e_j=f_j$ for the coordinate vectors in this basis. Set $g_i=g_{S,i}$,
$D=D_S$ and $b=D\nu=X_S^{-1}X\one/a$. The preceding lemmas give
\[
 \|D-I\|_F=o(1),\qquad
 \max_{i\in C_j}|g_i-e_j|=o(1),\qquad
 \sum_j\E_j|g_i-e_j|^2=o(1).
\]
For $M=[g_{i_1}\ \cdots\ g_{i_k}]$ and $D_q=\E M$, these imply
$\|D_q-I\|_F=o(1)$.  Moreover, Cauchy's inequality and
\eqref{tf:tilt-small} give
\[
 |(D_q-D)\one|
 \le\left(\sum_j\E_j(n_jq_i-1)^2\right)^{1/2}
      \left(\sum_j\E_j|g_i-e_j|^2\right)^{1/2}=o(1).
\]
Thus $|D_q\one-b|=o(1)$.  Regard
\[
 W=(M-D_q,(M-D_q)\one)
\]
as a vector in the orthogonal sum of a matrix space and $\R^k$, using the Frobenius norm on matrices.
Its independent centered summands have uniformly vanishing norms and
total second moment $o(1)$.  On the event
\begin{equation}\label{tf:safe}
 \mathcal A=\{|W|\le1/8\}
\end{equation}
we have $\|M-I\|_{\op}\le1/4$ and $|M\one-b|\le1/4$ for sufficiently
large indices.  Hence $|M^{-1}b-\one|\le1/3$.
Put $M^{-1}b$ on the chosen transversal and zeros elsewhere to
obtain $h$. Then $h$ is positive on that transversal and $Xh=X\one/a$.
Since $\ker X=\im U^T$, we have $\one-ah=U^TV$ for some feasible $V$.
The complementary $d$ contacts are independent by invertibility of $M$,
so $V$ is a polar vertex. Lemma~\ref{low:transfer}, applied after rescaling $W$,
now shows that every function $f$ of degree at most two in the independent
choices that is nonnegative on $\mathcal A$ satisfies
\begin{equation}\label{tf:positive}
 \tfrac13\E|f|\le\E f.
\end{equation}
Here degree at most two means a sum of functions each depending
on at most two choices.

We apply this to the deficit in Cauchy--Schwarz between the polar
vertex and the weighted sum of the omitted directions. The key point
is that the contact equations eliminate the vertex from the scalar
product, leaving a quadratic function of the choices.

\begin{proposition}\label{tf:certificate}
Let $B_* =\sum_jr_j^2$.  For all sufficiently large indices,
$R^2\ge B_*$.  More precisely, set
\[
 L=\sum_j\lambda_{i_j}u_{i_j},\quad
 s=\sum_jn_jr_j-\sum_j\lambda_{i_j},\quad
 f=|L|^2-s^2/R^2,
\]
and let
\[
 m_j=\E(\lambda_{i_j}u_{i_j})=r_j\mu_j\E_ju_i,\qquad
 Z=\sum_jr_j^2(1-\mu_j),\qquad \rho=R^2-B_*.
\]
There is an absolute constant $C$ such that
\begin{equation}\label{tf:defect}
 \E|f|+Z+\sum_j|m_j|^2\le C\rho.
\end{equation}
\end{proposition}

\begin{proof}
At a feasible transversal the unchosen labels satisfy $V\cdot u_i=1$. Their weights sum to $s$, so
$U\lambda=0$ gives $V\cdot L=-s$.  Since $|V|\le R$, we have $f\ge0$.
The function $f$ has degree at most two, so \eqref{tf:positive} applies.
Direct computation gives
\[
 \E\lambda_{i_j}=r_j\mu_j,\qquad
 \E\lambda_{i_j}^2=r_j^2\mu_j,\qquad
 \E s=B_*+\sum_jr_j(1-\mu_j)\ge B_*.
\]
Independence and Jensen's inequality therefore imply
\begin{equation}\label{tf:quadratic-mean}
 \E f\le B_*-Z-\sum_j|m_j|^2
                   +\left|\sum_jm_j\right|^2-\frac{B_*^2}{R^2}.
\end{equation}
The remaining cross term is small relative to the displayed defects.
Indeed, the kernel relation gives the exact identity
\[
 \sum_jm_j=
 \sum_j\left(1-\frac{n_j}{a\mu_j}\right)m_j
       +\frac1a\sum_j\sum_{i\in C_j}(r_j-\lambda_i)u_i.
\]
The vector of coefficients in the first sum has norm $o(1)$ by
\eqref{tf:tilt-small} and the block-size estimate.  For the second term,
$\|U\|_{\op}\le2$ and \eqref{tf:relation} give
\[
 \frac1{a^2}\sum_jr_j^2\sum_{i\in C_j}(\omega_i-1)^2
 \le\max_j\frac{n_j\max_{i\in C_j}\omega_i}{a^2}
          \sum_jr_j^2(\mu_j^{-1}-1)=o(1)Z.
\]
Here $\max_j n_j/a^2=O(1/a)=o(1)$ and
$\mu_j^{-1}-1=(1+o(1))(1-\mu_j)$ uniformly.
Consequently $|\sum_jm_j|^2=o(1)(Z+\sum_j|m_j|^2)$.  Absorbing this
in \eqref{tf:quadratic-mean} yields
\[
 \tfrac13\E|f|\le\E f
 \le B_*-B_*^2/R^2-\tfrac12\left(Z+\sum_j|m_j|^2\right).
\]
This first gives $R^2\ge B_*>0$, and then
$B_*-B_*^2/R^2=B_*\rho/R^2\le\rho$, proving the claim.
\end{proof}

\subsection{Recovering the contact matrix}
\begin{lemma}\label{tf:gram}
Under the hypotheses above, let $K_*$ be the block matrix with diagonal
entries $1$, entries $-1/r_j$ between distinct labels in $C_j$, and
entries $0$ between different blocks.  Then
\begin{equation}\label{tf:gram-bound}
 \|U^TU-K_*\|_F^2\le C\rho/a
\end{equation}
with an absolute constant $C$.
\end{lemma}

The key is to use the slack in Cauchy--Schwarz at every contact.
On the event $\mathcal A$, each unselected label $\ell$ satisfies
$u_\ell\cdot V=1$. The estimate on $f$ then controls
$u_\ell\cdot L+s/R^2$ in mean square. Conditional variances of this
sum control the entries in row $\ell$ of the Gram matrix. The proof
in Appendix~\ref{u:recovery} removes the restriction to $\mathcal A$
while retaining the factor $\rho$, even for $\rho=0$.

\subsection{Alignment and closure}
\begin{lemma}\label{tf:alignment}
Suppose the least nonzero singular value of $U$ is at least $1/2$.
For the matrix $K_*$ in Lemma~\ref{tf:gram}, there is a matrix $U_*$
of centered regular unit simplices in mutually orthogonal subspaces,
with the prescribed blocks, such that
\[
 \|U-U_*\|_F^2\le5\|U^TU-K_*\|_F^2.
\]
\end{lemma}
\begin{proof}
Write $K_*=HDH^T$, where $H^TH=I$ and $I\preceq D\preceq2I$.
Its rank is $\sum_jr_j=d$.  The singular-value assumption implies
\[
 \|U(I-HH^T)\|_F
 \le2\|U^TU(I-HH^T)\|_F\le2\|U^TU-K_*\|_F.
\]
Set $A=H^TU^TUH$.  The polar decomposition gives $UH=OA^{1/2}$,
where $O$ can be chosen orthogonal even if $UH$ is singular.
For $X=A^{1/2}-D^{1/2}$, the identity
$A^{1/2}X+XD^{1/2}=A-D$ has denominators at least $1$ in left and
right eigenbases.  Hence $\|X\|_F\le\|A-D\|_F$.
Take $U_*=OD^{1/2}H^T$.  Its Gram matrix is $K_*$, and the two
errors in the right spaces $\im H$ and $(\im H)^\perp$ are orthogonal.
The squared bounds therefore add to give the stated constant $5$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{u:stability}]
Take $\eps=(R^2-d^2/k)/(a-1)$. For generic configurations with
$\eps\to0$ and $a\to\infty$,
Proposition~\ref{tf:certificate} and Lemmas~\ref{tf:gram} and
\ref{tf:alignment} give
\begin{equation}\label{tf:inverse-final}
 R^2\ge\sum_jr_j^2+ba\sum_i|u_i-u_i^*|^2
\end{equation}
with an absolute $b>0$.  The singular-value hypothesis follows from
Lemma~\ref{com:moments}.

For a sequence with bounded $a$, Proposition~\ref{trn:count} gives exactly
$k$ blocks, $n_j/a\to1$ uniformly, and
$\tr(\Pi P)=O(\eps)$, where $\Pi$ projects onto block-constant vectors.
All integer $n_j$ are eventually equal, since their pairwise differences
tend uniformly to zero.  Their sum is $ak$, so each equals $a$ and
$a$ is an integer.  Put $\gamma=1-1/a$ and
$K_*=(I-\Pi)/\gamma$.  Lemma~\ref{com:moments} and equality of the
ranks of $P$ and $I-\Pi$ give
\[
 \|K-P/\gamma\|_F^2=O(\eps),\qquad
 \|P-(I-\Pi)\|_F^2=2\tr(\Pi P)=O(\eps).
\]
Here $\sum_jr_j^2=d^2/k$, so $\rho=R^2-d^2/k$ and
$\eps=\rho/(a-1)\le2\rho/a$.  Thus
$\|K-K_*\|_F^2\le C\rho/a$ with an absolute multiplicative constant.
Lemma~\ref{tf:alignment} again proves \eqref{tf:inverse-final}.

These sequential statements give absolute constants for the theorem.
Otherwise there would be generic failures with $\eps\le1/N$ for
the coefficient $b=1/N$.  A subsequence has bounded $a$ or has
$a\to\infty$, and the corresponding estimates give an absolute
positive coefficient for all its sufficiently large indices, a
contradiction.  The required bounds
$(a-1)/2\le r_j\le2(a-1)$ follow from the block-size estimates.
Zero excess is covered by the equality case of the continuous bound.

Finally, reduce the resulting excess window by a factor of two.
Approximate an arbitrary positively spanning unit configuration by
generic unit configurations in the larger window.  Positive spanning
is open and $R$ is continuous there, as in Lemma~\ref{u:limits}.
Pass to a fixed partition and a convergent subsequence of orthogonal
alignments in the fixed dimension.  Inequality~\eqref{tf:inverse-final}
and the model geometry pass to the limit.

Among integer partitions of $d$ into $k$ positive parts, the least
sum of squares is $B$, attained only by the balanced partition.
Indeed, moving one unit from a larger part to a smaller one decreases
the sum by at least two if the parts differ by at least two.
Thus $R^2<B+2$ forces balance in \eqref{tf:inverse-final}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{u:rounded}]
If $R^2-d^2/k\le c\,d/k$, Theorem~\ref{u:stability} gives
$R^2\ge B$. Otherwise the excess already exceeds $c\,d/k$.
When $d>t(k-t)/c$, every list with $R^2\le B$ therefore satisfies
\eqref{tf:inverse-final}, and equality forces a balanced arrangement.
Conversely each balanced arrangement attains $B$.
\end{proof}

\section{Three extra directions}\label{th:section}

For $k=3$, the affine Gale diagram is planar. Two exchanges that fail
together give an angular gap of at least $\pi$. The gap
forces a definite error in three neighboring slack vectors. Averaging this
error proves the result for $d\ge29$ without a computer. When $3\nmid d$
and $d<29$, we use the exact inequalities in the appendices.

Throughout this section, $m=d+3$, $a=m/3$, and
$B=\lceil d^2/3\rceil$. We first assume that the unit directions are generic
and positively span $\R^d$. In particular, every $d+1$ directions are
affinely independent. Let $S$ denote a facet omission, let $V_S$ be its
polar vertex, and write
\[
 h_S=\frac{\one-U^TV_S}{a},\qquad
 e_S^2=\norm{h_S-\ind S}^2.
\]
The vector $h_S$ is positive on $S$ and zero elsewhere. Probabilities and
expectations refer to the cone law of Lemma~\ref{u:cone}.

\subsection{Planar incidence and incompatible exchanges}

\begin{lemma}\label{th:gale}
The labels split into $s$ nonempty clusters $I_1,\ldots,I_s$, in cyclic
order, where $s\ge3$ is odd. A triple is a facet omission if and only if it
chooses one label from each of three different clusters whose three cyclic
index gaps are odd. For $s=3$ these are exactly the transversals of the
three clusters, and $|I_j|\ge2$ for every $j$.
\end{lemma}

\begin{proof}
We recall the planar Gale construction \cite{Zie}. For its
use in the different problem of maximizing volume with $d+3$
vertices, see~\cite{HL}. Append a row of ones to $U$. Its kernel has dimension two. Choose a basis
and let $z_i\in\R^2$ be the rows of the resulting $m\times2$ matrix.
An affine functional on the original directions is a vector orthogonal to
both kernel columns. Hence a set $F$ is the complete vertex set of a face
if and only if
\[
       \sum_{i\notin F}b_i z_i=0\qquad (b_i>0).
\]
The generic assumptions exclude zero Gale rows and collinear pairs.
A minimal positive dependence in the plane therefore has three terms.
Consequently the omissions are exactly the triples with zero in the
interior of their convex hull.

Represent the projective directions by vectors $b_1,\ldots,b_m$ in one
open half-plane, in angular order, and write $z_i=\rho_i\sigma_i b_i$,
where $\rho_i>0$ and $\sigma_i\in\{1,-1\}$. For $i<j<\ell$, the vector
$b_j$ is a positive combination of $b_i,b_\ell$. Thus the triple is positive
exactly when $\sigma_i=\sigma_\ell\ne\sigma_j$. Moving a direction past
the projective cut reverses its sign. Choose the cut so that the first
and last signs agree, and merge each maximal constant run into a cluster.
The runs alternate, their number is odd, and the triple rule becomes the
odd-gap rule in the statement. There are at least three runs because
positive triples exist. No positive triple uses two labels in one run,
and replacing a label by another in its run preserves positivity.
Conversely, any two different runs occur together in a positive triple,
by inserting an intervening opposite sign or an exterior matching sign.
Thus no further clusters are merged.

If $s=3$, every omission is a transversal. A singleton cluster would then
be omitted from every facet. This is impossible because each distinct unit
direction is an exposed vertex, exposed by its own scalar product.
\end{proof}

For $s\ge5$, choose one label per cluster. Any two chosen labels
occur together in a root, so they would need distinct blocks in
a product with only three blocks. Table~\ref{th:coverage}
organizes the proof by $d$ and $s$. Exchange estimates exclude an
interval above $B$. The Gram inequalities also apply directly at a
limit, as needed for nongeneric configurations.

\begin{table}[htbp]
\centering
\small
\caption{Proof of Theorem~\ref{u:three} by dimension and number of Gale clusters.}
\label{th:coverage}
\begin{tabular}{@{}llll@{}}
\toprule
Dimension & Clusters & Argument & Reference \\
\midrule
all & $s=3$ & Product incidence & Lemma~\ref{u:product} \\
$3\mid d$ & all & Continuous bound & Lemma~\ref{u:baseline} \\
$d\ge29$ & $s\ge5$ & Inverse trace & Proposition~\ref{th:tail} \\
$25,26,28$ & $s\ge5$ & Marked exchanges & Proposition~\ref{fl:marked} \\
$7\le d\le23$, $3\nmid d$ & $s=5$ & Projected pentagons & Proposition~\ref{gr:pentagon} \\
$19,20,22,23$ & $s\ge7$ & Disjoint pairs & Lemma~\ref{ch:matching} \\
$11,13,14,16,17$ & $s\ge7$ & Grouped charges & Proposition~\ref{ch:group} \\
$7,8,10$ & $s\ge7$ & Signed charges and projection & Proposition~\ref{ch:residual} \\
$5$ & $s\ge5$ & Gram inequalities & Proposition~\ref{gr:eight} \\
$4$ & $s\ge5$ & Planar and cyclic cases & Proposition~\ref{sev:seven} \\
\bottomrule
\end{tabular}
\end{table}

Fix a root $S=\{1,2,3\}$. Give each base label its own color.
The exchange $T(S,i)=S-\{j(S,i)\}+\{i\}$ of Lemma~\ref{com:exchange}
assigns color $j(S,i)$ to $i\notin S$. Figure~\ref{u:figure} shows why
two exchanges can fail together. To measure the cost of this failure, set
$\phi(r)=2\bigl(\sqrt{1+(1-r)^2/(1+r^2)}-1\bigr)$ for $r>0$.

\begin{lemma}\label{th:fail}
At every root $S$ of a nonproduct configuration there are outside
labels $i,j$ whose individual exchanges are legal but whose joint
exchange fails. Name the colors in cyclic order so that $i$ has
color $1$ and $j$ has color $2$. Write the root slacks as
$(\alpha,\beta,c)$ and put
\[
 T_1=S-\{1\}+\{i\},\quad T_2=S-\{2\}+\{j\},\qquad
 r=\frac{h_{T_1,3}}{h_{T_1,2}},\quad
 t=\frac{h_{T_2,3}}{h_{T_2,1}}.
\]
Then
\begin{equation}\label{th:obstruction}
       c\ge\beta r+\alpha t,\qquad
 \frac{\pi_{T_1}}{\pi_S}e_{T_1}^2\ge\alpha\phi(r),\qquad
 \frac{\pi_{T_2}}{\pi_S}e_{T_2}^2\ge\beta\phi(t).
\end{equation}
For a general neighbor $T=T(S,i)$, let $r_{S,i}$ be the ratio of the slacks in $T$ at the two
unchanged labels, in either order. Then
\begin{equation}\label{th:rootcost}
 \frac{331}{1000}
 \le 7e_S^2+\sum_{i\notin S}h_{S,j(S,i)}\phi(r_{S,i})
 \le 7e_S^2+\sum_{i\notin S}\frac{\pi_{T(S,i)}}{\pi_S}e_{T(S,i)}^2.
\end{equation}
\end{lemma}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.86cm,y=1.86cm,font=\small,
    >={Stealth[length=4.5pt]},
    base/.style={circle,fill=black,inner sep=1.5pt},
    new/.style={rectangle,draw=black,fill=white,thick,inner sep=1.9pt}]
\coordinate (O)  at (0,0);
\coordinate (z1) at (1,0);
\coordinate (z2) at (0,1);
\coordinate (z3) at (-1,-1);
\coordinate (zi) at (.25,-.75);
\coordinate (zj) at (-.75,.25);
\def\rad{1.55}
\fill[black!7]  (O) -- (-90:\rad) arc (-90:45:\rad) -- cycle;
\fill[black!15] (O) -- (45:\rad)  arc (45:180:\rad) -- cycle;
\fill[black!24] (O) -- (180:\rad) arc (180:270:\rad) -- cycle;
\draw[densely dashed] (O) -- (45:\rad)  node[above right=-2pt] {$-z_3$};
\draw[densely dashed] (O) -- (180:\rad) node[left=-1pt]        {$-z_1$};
\draw[densely dashed] (O) -- (-90:\rad) node[below=-1pt]       {$-z_2$};
\node at (-30:1.17) {color $1$};
\node at (112:1.25) {color $2$};
\node at (247:1.25) {color $3$};
\draw[very thick,dash pattern=on 4pt off 2.5pt,line join=round]
      (zi) -- (zj) -- (z3) -- cycle;
\foreach \p in {z1,z2,z3} \draw[thin] (O) -- (\p);
\foreach \p in {zi,zj}    \draw[thick] (O) -- (\p);
\draw[->,thick] (-71.57:.3) arc (-71.57:161.57:.3);
\node[anchor=west] at (20:.36) {$>\pi$};
\node[base] at (z1) {};  \node[right=2pt]       at (z1) {$z_1$};
\node[base] at (z2) {};  \node[above=2pt]       at (z2) {$z_2$};
\node[base] at (z3) {};  \node[below left=1pt]  at (z3) {$z_3$};
\node[new]  at (zi) {};  \node[below right=1pt] at (zi) {$z_i$};
\node[new]  at (zj) {};  \node[above left=1pt]  at (zj) {$z_j$};
\fill (O) circle (1.6pt);
\end{tikzpicture}
\caption{An incompatible pair of exchanges in the Gale plane. The
rays $-z_1,-z_2,-z_3$ bound the three cones. The squares mark
$z_i=(1,-3)/4$ and $z_j=(-3,1)/4$, which can replace $z_1=(1,0)$
and $z_2=(0,1)$ separately. The gap from $z_i$ to $z_j$ exceeds
$\pi$, so the dashed triangle with third vertex $z_3=(-1,-1)$
misses the origin.}
\label{u:figure}
\end{figure}

\begin{proof}
Choose Gale coordinates
\[
       z_1=(1,0),\qquad z_2=(0,1),\qquad
       z_3=-(\alpha/c,\beta/c).
\]
Indeed $\alpha z_1+\beta z_2+cz_3=0$, since the slack vector is the
restriction of an affine functional. An exchange of color $j$ puts its
new Gale row in the open cone generated by the negatives of the other
two base rows. If $\theta=\arg(\alpha,\beta)$, the three cones occupy
the angular intervals
\[
 (-\pi/2,\theta),\qquad (\theta,\pi),\qquad (\pi,3\pi/2).
\]
The boundary rays, opposite the base rows, contain no Gale row. Thus every transversal has the
cyclic color order $1,2,3$.

If all transversals were positive triples, their complementary facets
would already saturate every ridge. Specifically, at a ridge obtained by
removing a label of color $j$, the two transversal facets exchange the
two available labels of that color. The connected facet adjacency graph
would then contain no other facets, giving product incidence. A nonproduct
therefore has a failed transversal. Three rays in cyclic order positively
span zero exactly when all their successive angular gaps are below $\pi$.
Choose a gap of at least $\pi$ and call its endpoints $i,j$,
renumbering the colors cyclically so that these labels have colors $1,2$.

Allow $T_1=S$ if $i=1$ and $T_2=S$ if $j=2$ for the moment.
Write $x=h_{T_1,2}$, $y=h_{T_2,1}$, $z=h_{T_1,i}$, and $w=h_{T_2,j}$.
The two positive relations give
\[
 z_i=\frac{x}{zc}(\alpha r,\beta r-c),\qquad
 z_j=\frac{y}{wc}(\alpha t-c,\beta t),
 \qquad
 \det(z_i,z_j)=\frac{xy}{zwc}(\beta r+\alpha t-c).
\]
The chosen gap makes the determinant nonpositive, proving the first
inequality in \eqref{th:obstruction}. Restoring the third base label
leaves the gap unchanged, so $\{i,j,3\}$ is not a root. If $i=1$, then $r=c/\beta$, which
contradicts that inequality because $\alpha t>0$. Similarly $j\ne2$.
Thus both neighbors are genuine outside exchanges. For a specified illegal
double exchange with both single exchanges legal, neither gap touching
the unchanged base ray can fail. The same calculation therefore applies
to that specified pair of colors.

For a neighboring triple with slacks $z,x,rx$, minimization over $x>0$
and then $z>0$ gives
\[
 \frac{e_T^2}{z}\ge
 z-2+\frac{1+(1-r)^2/(1+r^2)}{z}\ge\phi(r).
\]
The exchange identity $\pi_Sh_{S,j}=\pi_Th_{T,i}$ from
Lemma~\ref{com:exchange} proves the other inequalities in
\eqref{th:obstruction} and the last inequality of \eqref{th:rootcost}.
Lemma~\ref{th:scalar} in Appendix~\ref{u:finite} gives its first inequality, since every unused
summand is nonnegative.
\end{proof}

\subsection{Dimensions at least 29}

\begin{proposition}\label{th:tail}
If $d\ge29$ and a generic configuration satisfies
$R^2\le B+1/1000$, its facet omissions have product incidence.
\end{proposition}

\begin{proof}
Use $F=(d/m)UU^T$ and $M=(3/d)G$ from Lemma~\ref{com:inverse}.
Since $B-d^2/3\le2/3$, we have
\[
 \tr M\le d+\eps,\qquad \eps=\frac{2003}{1000d}.
\]
Choose $b=59/50$. The inverse-trace estimate applies because
\[
 2b+b^{-2}-3=\frac{6804}{87025}>
                  \frac{2003}{29000}\ge\eps.
\]
Its slack identity and spectral bound yield
\[
 \E e_S^2=\frac{3}{d+3}\bigl(\tr(FM)-d\bigr)
 \le\frac{3\eps}{d+3}\left(1+\frac{b^2}{2b+1}\right).
\]
The reversal of directed exchanges in Lemma~\ref{com:exchange} gives
\[
 \E\left[7e_S^2+
       \sum_{i\notin S}\frac{\pi_{T(S,i)}}{\pi_S}e_{T(S,i)}^2\right]
 =(d+7)\E e_S^2.
\]
Both $(d+7)/(d+3)$ and $1/d$ decrease with $d$. Consequently the last
expectation is at most its bound at $d=29$, namely
\[
 \frac{3(d+7)}{d+3}\frac{2003}{1000d}
       \left(1+\frac{(59/50)^2}{2(59/50)+1}\right)
 \le\frac{214178787}{649600000}<\frac{331}{1000}.
\]
This contradicts Lemma~\ref{th:fail} if the configuration is nonproduct.
\end{proof}

\subsection{Finite exclusions and limiting equality}

The marked-exchange estimate improves the average cost by recording which
slack coordinate is transported. Disjoint incompatible pairs and then
charges grouped by their common determinant give the exclusions in
Proposition~\ref{ch:group}. For the five-cluster lists and the final
seven-cluster lists, one projects away the within-cluster differences.
The removed dimensions contribute a positive quadratic term, which
constrains the Gram matrix of the projected normals. Strict rational
certificates exclude every matrix satisfying those necessary constraints.

For fixed $d$, the odd integer $s$ is at most $d+3$, and the
positive sizes $w_j=|I_j|$ sum to $d+3$. The programs enumerate
the required compositions up to the stated cyclic or dihedral
symmetries. Some certificates subdivide a whole parameter box or
simplex. Others verify polynomial coefficients or dual inequalities
directly. None requires a discretization of the Gale directions.

\begin{proof}[Proof of Theorem~\ref{u:three}]
The case $\mu\le0$ is immediate. Otherwise $R=1/\mu$ is finite. If
$3\mid d$, Lemma~\ref{u:baseline} proves the assertion, so assume
$3\nmid d$ and suppose $R^2\le B$.

By Lemma~\ref{u:limits} take generic approximants $U_n$ with
$R(U_n)\to R(U)$. Pass to a subsequence with fixed labeled facet
incidences and cluster order. The exclusions in Table~\ref{th:coverage}
have one of two limiting forms. The exchange and charge estimates hold
in a fixed positive radius window above $B$, and hence exclude that
subsequence eventually. The projected Gram estimates exclude limits at
$R^2\le B$ directly. Their contact witnesses have bounded norm, and their
normalized relation coefficients lie in compact sets. The appendix proofs
pass these witnesses and coefficients to the limit before applying the
strict rational inequalities. The seven- and eight-direction proofs
include the corresponding limiting arguments. Thus no nonproduct
subsequence can survive.

We are left with a product with three fixed blocks of sizes
$r_j+1$, where $r_j\ge1$ and $r_1+r_2+r_3=d$. Lemmas~\ref{u:limits}
and \ref{u:product} apply to the limiting cone law and give
\[
       R^2\ge\E\norm V^2\ge r_1^2+r_2^2+r_3^2
                          \ge\left\lceil\frac{d^2}{3}\right\rceil=B.
\]
Equality in the last inequality means that the three dimensions differ
by at most one. Equality in the product lemma makes the three blocks
centered regular simplices in mutually orthogonal subspaces. All labels participate, even in the limit. Conversely, the polar of
the balanced arrangement is a product with $R^2=\sum_j r_j^2=B$.
\end{proof}

\section{Concluding remarks}

In the vertex-index problem the number of points may vary.
Pad the shorter of two lists with zeros, then minimize the sum of the
Euclidean distances between matched points over all bijections.
Denote this distance by $D$.

\begin{question}
If $\B\subseteq\conv\{b_i\}$ and $\sum_i|b_i|\le
(1+\eps)2d^{3/2}$, $0<\eps\le1$, is there an orthonormal basis
$(u_j)$ such that
\[
        D\big((b_i),(\pm\sqrt d\,u_j)_{j=1}^d\big)
                   \le C\sqrt\eps\,2d^{3/2}
\]
with an absolute constant $C$?
\end{question}
Such an estimate would control both the motion of the vertices and
the total length of any extra points, uniformly in the dimension.
The exponent cannot be increased, even in the plane. Take the
polar of the rectangle with half-sides $\cos(\pi/4+s)$ and
$\sin(\pi/4+s)$. Its four vertex lengths differ from $\sqrt2$
by order $|s|$, but the total length increases by order $s^2$.

For $d\ge10^6$ and $\eps\le10^{-8}/d^2$ the answer follows from
Schejter~\cite[Lemma~5]{SchB}. Indeed, discard redundant labels.
Their total length is at most $2d^{3/2}\eps$ by Theorem~\ref{th:ball}.
The lemma matches the $2d$ remaining vertices to a regular
cross-polytope with sum of squared distances at most
$2d^2(36^2+16^2)\eps$. Cauchy--Schwarz gives the asserted bound
in this range with $C=41$.

For a covering the number of directions is fixed. The issue is
where to measure the excess. Theorem~\ref{u:stability} starts at
$d^2/k$, which can be far below the conjectured optimum $B$.

\begin{question}
Do there exist absolute constants $b>0$ and $0<\eta<2$ such that
$R^2\le B+\eta$ implies
\[
 R^2\ge B+ba\min_{U_*}\sum_i|u_i-u_i^*|^2,
\]
where the minimum runs over all balanced simplex arrangements,
including all orthogonal images and labelings?
\end{question}
Since $\sum_j r_j^2\equiv d\pmod 2$, the restriction $\eta<2$
excludes every unbalanced simplex arrangement with the same $d$ and $k$. A positive answer would settle the covering conjecture
and give a uniform estimate for the distance from equality.

\appendix
\section{Proof of the uniform moment estimates}\label{u:est}
\begin{proof}
The first inequality in \eqref{com:spectral} and arithmetic--geometric
mean give $\det F\det M\ge1$. Summing $f(t)=t-1-\log t$ over the
eigenvalues of $F$ and $M$ therefore gives at most $\eps$.
For sufficiently small absolute $\eps_0$, these eigenvalues lie in
$[1/2,2]$, where $f(t)\ge(t-1)^2/4$.
This proves the first assertion in \eqref{com:frame}, and
\[
 \tr(FM)-d
 =\tr(M-I)+\tr((F-I)(M-I))\le3\eps
\]
proves the second. It also gives the stated singular value bounds.
If $f_r$ are the eigenvalues of $F$, those of $A_0$ on $\im P$
are $\gamma(f_r^{-1}-1)$. Since $\sum_r(f_r-1)=0$,
\[
 \tr A_0=\gamma\sum_r\frac{(f_r-1)^2}{f_r}=O(\eps),
 \qquad \|A_0\|_F^2=O(\eps).
\]
Next $\Cov h=a^{-2}U^TGU\preceq C_0P/a$ and $\E v=0$.
Hence $\E|A_0v|^2\le\|\Cov h\|\|A_0\|_F^2$.
The bound \eqref{u:mean} gives
$\E\ell\le(a-1)\eps/a^2$.
Writing $J=h-\zeta$ proves the other covariance bound.

Support of $\zeta_i$ on $\{i\in S\}$ yields
$(p_i-a^{-1})^2\le p_i\E\zeta_i^2$.
First use $\E\zeta_i^2\le3\eps/a$ to obtain
$ap_i=1+O(\sqrt\eps)$, and then sum to obtain
\eqref{com:marginals}. In particular $p_i\le2/a$ after reducing
$\eps_0$.

For the leverage estimate define
$D=\E[(ah-\one)(J-p)^T]$.
Equation~\eqref{com:flux} gives $PD=D$ and $DP=P$.
Also $D_{ii}=1-p_i$, so $D-P=DQ$ has diagonal $Q_{ii}-p_i$.
For a centered vector $A$ and any square-integrable vector $B$,
$\|\E[AB^T]\|_F^2\le\|\Cov A\|_{\op}\E|B|^2$ by applying
Cauchy--Schwarz separately to each column. Since $Qh$ is constant,
\[
 \|DQ\|_F^2
 \le\|\Cov(ah)\|\E|Q(J-p)|^2
 \le C_0a\E e^2=O(\eps).
\]
Positive spanning supplies a strictly positive vector in $\ker U$,
so every $Q_{ii}>0$. Rowwise Cauchy--Schwarz now gives
$(Q_{ii}-p_i)^2\le Q_{ii}\|(DQ)_{i,*}\|^2$.
Splitting $aQ_{ii}\le2$ and $aQ_{ii}>2$, and using
\eqref{com:marginals}, proves the second inequality in
\eqref{com:leverage}. Its selected version follows from $p_i\le2/a$.
For the signed selected mean use $\sum_i d_i=0$, apply Cauchy--Schwarz
to $\sum_{|d_i|\le1}(p_i-a^{-1})d_i$, and use
$|p_i-a^{-1}|\le3/a$ on the remaining terms.
Finally
$\E|X_S^Ty|^2=\sum_i p_i(x_i^Ty)^2\le2|y|^2$ by $XX^T=aI$.
\end{proof}

\section{From slack estimates to clusters}\label{u:clusterproof}
\begin{proof}[Proof of Lemma~\ref{cl:clusters}]
Put $d_i=\norm{x_i}^2-1$ and $z_S=XJ_S-w$, where
$w=X\one/a=Xh$.  The moment estimates give
\begin{align}
 &\E e^2\le C\eps/a,\qquad
 \E\sum_{j\in S}\min\{d_j^2,|d_j|\}\le C\eps,
 \qquad \E\norm{z_S}^2\le C\eps,\label{cl:start}\\
 &\E\norm{X_S^Ty}^2
   =\sum_i p_i\ip{x_i}{y}^2\le2\norm{y}^2
   \quad(y\in\R^k).\label{cl:direction}
\end{align}
Choose a fixed sufficiently large constant in Markov's inequality.
There is an event $\mathcal G_0$ of probability at least $0.99$ on which
\begin{equation}\label{cl:source}
 e_S\le C\sqrt{\eps/a},\qquad
 \max_{j\in S}|d_j|\le C\sqrt\eps,
 \qquad \norm{z_S}\le C\sqrt\eps.
\end{equation}
The second assertion follows because, once the sum in
\eqref{cl:start} is less than one, each of its terms is $d_j^2$.
The bound on $z_S$ uses $z_S=-X\zeta_S$ and $\norm{X}=\sqrt a$.

Fix an inserted label $i$ and a destination $T$.
For any two sources $S=T-i+j$ and $S'=T-i+j'$ in $\mathcal G_0$,
\[
 x_j-x_{j'}=z_S-z_{S'}.
\]
Their removed columns consequently lie in a ball of radius
$C\sqrt\eps$ and have lengths $1+O(\sqrt\eps)$.
Their scalar products with one fixed unit vector are at least $1/2$.
Since $XX^T=aI$, there are at most $4a$ such sources.
The exchange law gives
\[
 \pi_S\le2(1+e_T)\pi_T
 \quad(S\in\mathcal G_0).
\]
Reversing the exchanges with fixed inserted label therefore yields
\begin{equation}\label{cl:reverse}
 \E\left[\ind{S\in\mathcal G_0,\ i\notin S}
                \frac{e_{T_i}^2}{1+e_{T_i}}\right]
       \le Ca\E e^2\le C\eps.
\end{equation}
Here $T_i$ is the destination after inserting $i$.
By Markov's inequality we may discard a set of probability at most
$0.01$ and have $e_{T_i}\le C\sqrt\eps$ whenever $S\in\mathcal G_0$
and $i\notin S$. The exchange formula then gives
\eqref{cl:insertion}, with the loops included.  This proves the last
assertion of the lemma without any estimate on $\norm{X_S}$.

Intersect $\mathcal A_i$ with
$\norm{X_S^Tx_i}\le10\norm{x_i}$.
By \eqref{cl:direction} the resulting event $\mathcal B_i$ has
probability at least $0.96$.  On it,
\begin{equation}\label{cl:scalar}
 \norm{x_i}^2
 =\ip{x_i}{x_j}+(X_S^Tx_i)^T(g_i-f_j)
 \le\ip{x_i}{x_j}+C\sqrt\eps\norm{x_i}.
\end{equation}
Every column is nonzero, since positive spanning gives a strictly
positive vector in $\ker U$ and hence $Q_{ii}>0$.
Dividing \eqref{cl:scalar} by $\norm{x_i}$ first shows that
\begin{equation}\label{cl:upper}
 \norm{x_i}\le1+C\sqrt\eps\quad\hbox{for every }i.
\end{equation}

Call a label regular if $|d_i|\le\eps^{1/4}$.
For a regular $i$, equations~\eqref{cl:source} and~\eqref{cl:scalar}
give $\norm{x_i-x_j}\le C\eps^{1/8}$ on $\mathcal B_i$.
The selected label $j$ is regular.  With
$\delta=C\eps^{1/8}$, the ball of radius $\delta$ about each regular
column therefore contains at least $0.9a$ regular labels, because
$p_l\le(1+O(\sqrt\eps))/a$.

Two such disjoint balls whose centers are less than $1/5$ apart would
contradict $XX^T=aI$.  Indeed, for small $\eps$, all the columns in
their union have scalar product at least $0.9$ with the normalized
first center, whereas the union has at least $1.8a$ labels.
Consequently two regular columns at distance less than $1/5$ are at
distance at most $2\delta$.  This relation is transitive for small
$\eps$, since $4\delta<1/5$.
Its equivalence classes have diameter at most $2\delta$, contain
at least $0.9a$ labels, and have at most $(1+o(1))a$ labels, again
by testing $XX^T=aI$ against a normalized member.

Fix regular labels $i,l$ in one such class $C$, and write
$K_C=|S\cap C|$.  The event $\mathcal B_i$ ensures $K_C\ge1$, so
$\Prob(K_C\ge1)\ge0.96$.
Also $\E K_C\le1+o(1)$ by the upper bound on $|C|$.
Thus $\Prob(K_C\ge2)\le0.04+o(1)$.
With probability at least $0.8$, both $\mathcal B_i$ and
$\mathcal B_l$ hold and $C$ is represented exactly once.
Both insertions then replace its same representative $j$.
For $y=x_i-x_l$, equation~\eqref{cl:direction} leaves a source in
this event with $\norm{X_S^Ty}\le3\norm{y}$.
It follows that
\[
 \norm{y}^2=(X_S^Ty)^T(g_i-g_l)
       \le C\sqrt\eps\norm{y}.
\]
Every class therefore has diameter $O(\sqrt\eps)$.
It contains a column selected on one of the events $\mathcal B_i$,
whose length is $1+O(\sqrt\eps)$.
This proves \eqref{cl:long}, and the same Parseval argument improves
the size upper bound to $(1+C\sqrt\eps)a$.

We next show that every nonregular label is very short.
Fix $i$ and put $s=\norm{x_i}$.
If $s>K\sqrt\eps$, for a sufficiently large absolute $K$,
\eqref{cl:scalar} gives
$\ip{x_i}{x_j}\ge3s^2/4$ on $\mathcal B_i$.
The diameter bound just proved shows that every member $l$ of the
class containing $j$ satisfies $\ip{x_i}{x_l}\ge s^2/4$.
Since
\[
 \sum_l\ip{x_i}{x_l}^2=as^2,
\]
at most $C/s^2$ different classes can arise this way.
One class consequently receives the insertion on an event of
probability at least $cs^2$.
Fix a member $v$ of that class and set $y=x_i-x_v$.
By \eqref{cl:direction}, some source in this event satisfies
$\norm{X_S^Ty}\le C\norm{y}/s$.
At that source,
\[
 y=X_S(g_i-f_j)+(x_j-x_v),\qquad
 \norm{y}^2\le C\sqrt\eps\norm{y}(1+1/s).
\]
Using $s\le2$ from \eqref{cl:upper} gives
$\norm{x_i-x_v}\le C\sqrt\eps/s$ and hence
$s|s-1|\le C\sqrt\eps$.
Thus either $s\le C\sqrt\eps$ or
$|s-1|\le C\sqrt\eps$ and $x_i$ lies within $C\sqrt\eps$ of the
class of $v$.  In the latter case $i$ is regular and belongs to that
class.  This proves the dichotomy.

The weighted leverage estimate in Lemma~\ref{com:moments} states that
\[
 \sum_i\frac{(Q_{ii}-p_i)^2}{Q_{ii}}\le C\eps,
 \qquad Q_{ii}=\norm{x_i}^2/a,\qquad p_i\ge1/(2a).
\]
For a short column, $\norm{x_i}^2\le1/4$ eventually, and its summand
is at least $1/(16a\norm{x_i}^2)$.
This proves the first inequality in \eqref{cl:short}.
The other two follow from $\norm{x_i}^2\le C\eps$ and $p_i\le2/a$.

It remains to prove simultaneous coverage of the classes.
Choose a small fixed $c_0>0$ and set
\[
 \mathcal G=\{\norm{z_S}\le c_0,\ e_S\le1/4,\ S\cap\mathcal E=\varnothing\}.
\]
Equations~\eqref{cl:start} and~\eqref{cl:short} show that
$\Prob(\mathcal G^c)=O(\eps)$.
Suppose $S\in\mathcal G$ misses a class and $i$ belongs to it.
Its insertion displaces a label $j$ in a different class and gives
\begin{equation}\label{cl:arrival}
 z_T=z_S+x_i-x_j,
 \qquad \norm{z_T}\le4,
 \qquad \ip{x_i}{z_T}\ge c>0.
\end{equation}
The last inequality follows from the separation $1/5$,
\eqref{cl:long}, and the choice of $c_0$.
In particular $e_T\ge c/\sqrt a$.
For a fixed $T$, every possible inserted label is the sole member
of its class in $T$.
All columns in that class have scalar product at least $c/2$ with
$z_T$.  Each such class contains at least $0.9a$ labels, and
\[
 \sum_l\ip{x_l}{z_T}^2=a\norm{z_T}^2\le16a.
\]
There are therefore only an absolute constant number of possible
inserted labels at $T$.
For each one there are at most $Ca$ possible sources in $\mathcal G$.
To see this, repeat the source count preceding \eqref{cl:reverse}
with $\norm{z_S-z_{S'}}\le2c_0$.

Let $M(S)$ be the number of missed classes.
Reversal, now summed over all insertions into missed classes, gives
\begin{align*}
 0.9a\E[\ind{\mathcal G}M(S)]
 &\le Ca\E[(1+e_T)\ind{e_T\ge c/\sqrt a}]\\
 &\le Ca^2\E e^2\le Ca\eps.
\end{align*}
The middle inequality uses $a\ge2$.
Thus with probability $1-O(\eps)$ every class is present and there
is no short label.  In particular $r\le k$.
For each class, $\E K_C\ge1-C\eps$, while
\[
 |\E K_C-\nu_C|
 \le\sqrt{n_C}\left(\sum_i(p_i-1/a)^2\right)^{1/2}
 \le C\sqrt{\eps/a}.
\]
This completes \eqref{cl:sizes}.

Finally, $Q=X^TX/a$ gives
\[
 (Pc_C)_i=\ind{i\in C}-\nu_C\ip{x_i}{\bar x_C},\qquad
 \norm{Pc_C}^2/a=\nu_C(1-\nu_C\norm{\bar x_C}^2).
\]
Equations~\eqref{cl:long} and~\eqref{cl:sizes} prove
$\eta_C=O(\sqrt\eps)$ and the bound
$(Pc_C)_i=O(\sqrt\eps)$ on $C$ and on the short labels.
For the remaining labels, Parseval and Cauchy's inequality within
$C$ give
\[
 \sum_{i\notin C}\ip{x_i}{\bar x_C}^2
 \le a\norm{\bar x_C}^2(1-\nu_C\norm{\bar x_C}^2)
 \le Ca\eta_C.
\]
Every other class has order $a$ members and diameter $O(\sqrt\eps)$.
It follows that
$|\ip{x_i}{\bar x_C}|\le C(\sqrt{\eta_C}+\sqrt\eps)$ there.
This proves \eqref{cl:indicators}.
The final mean and variance assertions follow from $\E h=\one/a$,
$Qh$ being deterministic, and
$\norm{\Cov h}\le C/a$.
\end{proof}

\section{Independent choices within the clusters}\label{u:indproof}

\begin{proof}[Proof of Lemma~\ref{trn:bases}]
The identity $XX^T=aI$ gives
\[
 I-Y\diag(\nu)Y^T
   =\frac1a\sum_j\sum_{i\in C_j}
           (x_i-\bar x_j)(x_i-\bar x_j)^T.
\]
The right side is positive semidefinite with trace $W=o(1)$.
Thus $Y$ and $Y^{-1}$ have uniformly bounded operator norms. Under the
cone law, the omission set is a transversal with probability $1-o(1)$,
and $p_i\le C/a$ gives
\[
 \E\sum_{i\in S}|x_i-\bar x_{j(i)}|^2\le CW=o(1).
\]
Restrict to an event where this sum tends uniformly to zero, and then
apply Markov's inequality to $e_S^2+\operatorname{loss}_S+|A_0v_S|^2$
using Lemma~\ref{com:moments}. The resulting event
$\mathcal H$ has probability at least, say, $1/2$. Write
$S=\{s_1,\ldots,s_k\}$ with $s_j\in C_j$. On this event
$\|X_S-Y\|_F=o(1)$. This proves the norm and $D_S$ bounds. The diameter
bound proves the uniform column estimate, while
\[
 \frac1a\|G_S-N\|_F^2
 \le C\left(W+\sum_j \nu_j|x_{s_j}-\bar x_j|^2\right)=o(1)
\]
proves its summed version.

For $i\in C_j$, write $g=g_{S,i}$. Replacing column $j$ in $X_S$ by $x_i$ gives
the supported solution
\[
 h_{T,i}=h_{S,s_j}/g_j,\qquad
 h_{T,s_\ell}=h_{S,s_\ell}-g_\ell h_{T,i}\quad(\ell\ne j).
\]
Since $h_S|_S=\one+o(1)$ in Euclidean norm and $g=f_j+O(\sqrt\eps)$,
all these coordinates are positive. The equation $Xh_T=X\one/a$
then gives a polar vertex with omission set $T$. Lemma~\ref{com:exchange}
gives $\pi_T/\pi_S=g_j=1+O(\sqrt\eps)$. For a selected label we include
the loop $T=S$.

Because $Y$ is invertible, the equations $Y^Tz=\rho$ have a unique
solution. Set $y=X^Tz$. This proves existence and uniqueness of the
relation. On a reference set, put $w_S=X_S^Tz=y|_S$, so that
$y_i=w_S^Tg_{S,i}$. Conditional cone expectation, denoted by $\E'$, has
selection probabilities at most $C/a$. Since
$\rho-\one=a(\nu-\one)/(a-1)$, it follows that
\begin{equation}\label{trn:selected-relation}
             \E'|w_S-\one|^2\le CD_y^2+o(1).
\end{equation}

We next estimate each coordinate before estimating $D_y$. Fix a label
$i\in C_j$, let $T=T(S,i)$ be its replacement, and put
$\ell_i=\operatorname{loss}_T$. Each destination has at most $n_j\le Ca$
sources, and their cone probabilities have bounded ratios. Reversing
these exchanges therefore gives
\begin{equation}\label{trn:label-loss}
           \E'\ell_i\le Ca\,\E\operatorname{loss}=O(\eps).
\end{equation}
The same estimate holds after averaging over $i\in C_j$.

Here is the radius calculation needed for this estimate to control the
relation. Write $q=g-f_j$, $z_i=h_{T,i}$,
$v_S=h_S-\one/a$, and $d_i'=e_i-\iota_Sg$, where $\iota_S$ is the
coordinate inclusion and $e_i\in\R^m$. Subtracting the two squared
radii, and using $h_{S,s_j}=z_i g_j$, gives the exact identity
\begin{align}\label{trn:radius-subtraction}
 \one^Tg-1
 &=\frac{\ell_i-\operatorname{loss}_S}{2z_i\gamma^2}
   +\frac{z_i|q|^2}{2\gamma}
   -\frac{\zeta_S|_S\cdot q}{\gamma}\notag\\
 &\hspace{6mm}
   +\frac{\langle A_0v_S,d_i'\rangle}{\gamma^2}
   +\frac{z_i(d_i')^TA_0d_i'}{2\gamma^2}.
\end{align}
Indeed the Euclidean part of the radius difference is
$-2z_i\gamma^2(\one^Tg-1)+\gamma z_i^2|q|^2
-2\gamma z_i\zeta_S|_S\cdot q$.
The remaining two terms come from $A_0$.
All terms after the loss difference in
\eqref{trn:radius-subtraction} are uniformly $o(1)$, since
$\gamma\ge1/2$, $|d_i'|=O(1)$ and
$\|A_0\|_{\op}=O(\sqrt\eps)$. The loop satisfies the same identity.
Thus \eqref{trn:label-loss} gives
$\E'|\one^Tg_{S,i}-1|=o(1)$ uniformly in $i$.

Center $y_i=\one^Tg_{S,i}+(w_S-\one)^Tg_{S,i}$ within its cluster.
The centered columns have norm $O(\sqrt\eps)$.
Averaging over $S$ and using \eqref{trn:selected-relation} proves
\eqref{trn:pointwise-relation}. No bound on $D_y$ has been assumed.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{trn:uniform}]
All probabilities in this proof refer to the independent choices, not
the cone law. Let $T=\{i_1,\ldots,i_k\}$ be the chosen transversal and
let $J_T$ be its indicator. Independence and centering give
\[
 \E\|X_T-Y\|_F^2\le CW=o(1),\qquad
 \E|X_T\one-Y\one|^2\le CW=o(1).
\]
Since $X\one/a=Y\nu$ and $|\nu-\one|=o(1)$, with probability $1-o(1)$
the matrix $X_T$ is invertible and
\[
 h_T|_T=X_T^{-1}Y\nu=\one+\delta,
                  \qquad |\delta|=o_{\Prob}(1).
\]
In particular its entries are positive. Extending by zero, the vector
$h_T-\one/a$ lies in $\im U^T$, and hence defines an actual polar
vertex $V_T$. This proves feasibility. The separate estimate for the
sum of columns is essential here, since multiplying a Frobenius error
by $\one$ would introduce a factor $\sqrt k$.

Put $Z=\sum_j b_{i_j}$. The common relation gives
$y^Th_T=y^T\one/a=\rho^T\nu$, so
\begin{equation}\label{trn:sum-slack}
 \sum_j\delta_j
   =-Z+\rho^T(\nu-\one)-(\rho-\one+b_T)^T\delta
   =-Z+o_{\Prob}(1)(1+D_y).
\end{equation}
For the last equality use $\sum_j(\nu_j-1)=0$,
$\rho^T(\nu-\one)=a|\nu-\one|^2/(a-1)=o(1)$, and
$\E|b_T|^2=(1+o(1))D_y^2$.

We also need a quadratic estimate whose error is independent of $k$.
Set $v=J_T-\one/a$, $\mu=\E v$, and let $D_n$ be diagonal with
entry $1/n_j$ on $C_j$. Direct calculation gives
\begin{equation}\label{trn:independent-covariance}
 |\mu|^2=o(1/a),\qquad
 \operatorname{Cov}(J_T)=D_n(I-\Pi),\qquad
 \|D_n-I/a\|_F=o(a^{-1/2}).
\end{equation}
It follows from $\|A_0\|_F^2=O(\eps)$ that
$|A_0v|=o_{\Prob}(1)$. Moreover,
\[
 \E(v^TA_0v)
 =\tr\bigl(A_0D_n(I-\Pi)\bigr)+\mu^TA_0\mu=o(1).
\]
To see the last assertion, split $D_n=I/a+(D_n-I/a)$ and use
$\tr A_0=O(\eps)$, Frobenius Cauchy--Schwarz, and
\[
 |\tr(A_0\Pi)|\le\|A_0\|_{\op}\tr(P\Pi)=o(1).
\]
For concentration write $J_T-\E J_T=\sum_j Z_j$, where the $Z_j$ are
independent centered vectors supported in $C_j$, of norm at most one.
The diagonal quadratic terms are independent. Distinct unordered
cross terms are uncorrelated, even when they share one cluster.
Writing $A_{j\ell}$ for the blocks of $A_0$, the variance is
\[
 \sum_j\Var(Z_j^T A_{jj}Z_j)
 +4\sum_{j<\ell}\E(Z_j^T A_{j\ell}Z_\ell)^2
 \le 2\|A_0\|_F^2=o(1).
\]
The linear term involving $\mu$ is negligible by
\eqref{trn:independent-covariance}. We have proved
\begin{equation}\label{trn:quadratic-error}
             |A_0v|=o_{\Prob}(1),\qquad
                 v^TA_0v=o_{\Prob}(1).
\end{equation}
These estimates remain valid after replacing $v$ by
$v+\iota_T\delta$, by expanding the correction.

Suppose that $D_y$ is bounded away from zero on a subsequence.
The centered independent summands of $Z$ have total variance
$\sigma^2=(1+o(1))D_y^2$, and
\eqref{trn:pointwise-relation} gives $\max_i|b_i|=o(\sigma)$.
Their fourth moments therefore satisfy
\[
 \E Z^4\le3\sigma^4+\max_i|b_i|^2\sigma^2\le4\sigma^4.
\]
H\"older's inequality gives $\E|Z|\ge\sigma/2$.
Since $\E Z=0$, the negative part satisfies
$\E Z_-\ge\sigma/4$. Cauchy--Schwarz applied above the level
$\sigma/8$ gives
\[
 \Prob\{Z\le-\sigma/8\}
 \ge\frac{(\E Z_- -\sigma/8)^2}{\E Z_-^2}\ge\frac1{64}.
\]
This event intersects all the preceding events of probability $1-o(1)$.
On their intersection \eqref{trn:sum-slack} gives
$\sum_j\delta_j\ge\sigma/8-o_{\Prob}(D_y)$.
Because $|v|^2=k\gamma$ and $v\cdot\iota_T\delta
=\gamma\sum_j\delta_j$, the polar radius satisfies
\begin{align*}
 \frac{|V_T|^2}{a^2}
 &=k\gamma^2+2\gamma^2\sum_j\delta_j+\gamma|\delta|^2
    +(v+\iota_T\delta)^TA_0(v+\iota_T\delta)\\
 &\ge k\gamma^2+c\sigma
\end{align*}
on a subset of probability bounded below, for an absolute $c>0$.
This contradicts
$R^2/a^2\le k\gamma^2+(a-1)\eps/a^2=k\gamma^2+o(1)$.
Thus $D_y=o(1)$, and \eqref{trn:pointwise-relation} gives the uniform
bound. Finally $\rho_j=1+o(1)$ uniformly and $n_j/a=1+o(1)$, which
prove positivity and \eqref{trn:tilt-input}.
\end{proof}

\section{Recovery of the contact matrix}\label{u:recovery}
Use the independent choices and notation of Section~\ref{tf:section}.
\begin{proof}[Proof of Lemma~\ref{tf:gram}]
On $\mathcal A$, the associated vertex satisfies
\[
 \left|L+\frac{s}{R^2}V\right|^2
 =|L|^2-\frac{2s^2}{R^2}+\frac{s^2|V|^2}{R^4}\le f.
\]
Let $B_l$ be the event that label $l$ is not selected.  On
$\mathcal A\cap B_l$ its contact equation is $u_l\cdot V=1$.
Summing these equations in squared residual form and using
$\|U\|_{\op}\le2$ and \eqref{tf:defect} gives
\begin{equation}\label{tf:cut-residual}
 \sum_l\E\left[\ind{\mathcal A}\ind{B_l}
          (u_l\cdot L+s/R^2)^2\right]\le C\rho.
\end{equation}

Removing the cutoff must preserve the factor $\rho$, even when it is
arbitrarily small.  The following elementary estimate does so.
For independent centered pairs $(Z_j,W_j)$, with $Z_j$ scalar and $W_j$
vector valued, put $S=\sum_jZ_j$, $T=\sum_jW_j$,
$v=\sum_j\E|W_j|^2$ and $M=\max_j\|W_j\|_\infty$.
Expanding the product and retaining the nonzero pairings gives
\[
 \E(S^2|T|^2)\le(3v+M^2)\sum_j\E Z_j^2.
\]
The terms with a repeated index cost at most
$(v+M^2)\sum_j\E Z_j^2$.  The other terms cost at most
$4\sum_{i<j}|\E(Z_iW_i)\cdot\E(Z_jW_j)|
\le2v\sum_j\E Z_j^2$, by Cauchy's inequality.  Thus for any constant
$b$,
\begin{equation}\label{tf:relative}
 \E[(b+S)^2|T|^2]\le2(3v+M^2)\E(b+S)^2.
\end{equation}

Condition on $B_l$.  This changes only the choice in the block containing
$l$, and $\Prob(B_l)\ge1/2$ uniformly.  The centered contributions to
the safety vector \eqref{tf:safe} still have maximum norm $o(1)$ and
summed second moments $o(1)$.  Their total mean shifts by $o(1)$.
After recentering, failure of $\mathcal A$ therefore requires a norm
at least $1/16$.  Applying \eqref{tf:relative} and Markov's inequality
to the additive scalar function $u_l\cdot L+s/R^2$ shows, uniformly in
$l$, that
\[
 \E[\ind{\mathcal A^c}(u_l\cdot L+s/R^2)^2\mid B_l]
 \le o(1)\E[(u_l\cdot L+s/R^2)^2\mid B_l].
\]
Absorption in \eqref{tf:cut-residual} proves the same bound without
$\ind{\mathcal A}$.

Write $K=U^TU$ and replace each selected $\lambda_{i_j}$ by $r_j$.
The expected squared coefficient change is exactly
\[
 \sum_j\E(\lambda_{i_j}-r_j)^2=Z.
\]
The resulting squared change in all the first residual terms is at most
$\|K\|_{\op}^2Z$.  For the scalar term it is at most $mkZ/R^4$,
which is $O(Z)$ since $R^2\ge k(a-1)^2$ and
$mk/R^4\le a/(a-1)^4\le2$.  The new scalar numerator is the constant
$B_*$.  Taking conditional variances consequently gives
\begin{equation}\label{tf:row-variance}
 \sum_l\Var\left(\sum_j r_j K_{l,i_j}\,\middle|\,B_l\right)
 \le C\rho.
\end{equation}
The choices remain independent after conditioning.  Each allowed label
has conditional probability at least $c_0/a$, for an absolute $c_0>0$.
Since $r_j\asymp a$, the contribution of block $j$ to the variance in
row $l$ is at least
\[
 c_1a\sum_{i\in C_j\setminus\{l\}}
           (K_{li}-\overline K_{lj})^2,
\]
where $\overline K_{lj}$ is the arithmetic average over the indicated
allowed labels.  This follows by minimizing the weighted squared
deviation over its center, then replacing each weight by its lower
bound.  A single allowed label has zero variance and zero scatter.
Equation~\eqref{tf:row-variance} bounds the sum of these scatters by
$C\rho/a$.

It remains to determine their centers.  Put $\bar u_j=\E_ju_i$.
Outside the home block, $\overline K_{lj}=u_l\cdot\bar u_j$.
Inside it, the exact unit diagonal gives
\[
 \overline K_{lj}+1/r_j=(n_j/r_j)u_l\cdot\bar u_j.
\]
Their squared errors, with the appropriate multiplicities, sum to at
most
\[
 C\sum_j n_j|U^T\bar u_j|^2
 \le\frac{C'}a\sum_j|m_j|^2\le C''\rho/a,
\]
because $m_j=r_j\mu_j\bar u_j$, $r_j\asymp a$, $\mu_j\to1$ and
$\|U\|_{\op}\le2$.  The diagonal has no error.  Combining the
scatters and centers proves \eqref{tf:gram-bound}.
\end{proof}

\begin{remark}\label{tf:scale}
The factor $a$ in the stability estimate has the correct order, even
at nondivisible parameters.  Let $k=2$, $d=2r+1$ and $n=r+1$ be
divisible by four.  Start with orthogonal regular simplices of dimensions
$r$ and $r+1$.  In the first block, put $g=n/r$ and replace its Gram
matrix by
\[
 g(I-\one\one^T/n)+z(vv^T-ww^T),\qquad 0<z<1/2,
\]
where the orthonormal sign vectors $v,w$ have entries $\pm n^{-1/2}$,
with the four sign pairs repeated equally.  The matrix is centered,
positive semidefinite of rank $r$, and has unit diagonal.
The scalar-product vector at its $i$th polar vertex is $\one-ne_i$.
All diagonal entries of its pseudoinverse are equal, so
\[
 R^2-B
 =n\left(\frac1{g+z}+\frac1{g-z}-\frac2g\right)
 =\frac{2nz^2}{g(g^2-z^2)}\asymp az^2.
\]
Every balanced model, including after relabeling, has largest Gram
eigenvalue $g$, whereas this example has $g+z$.  Bounded frame norms
therefore force squared distance at least a constant times $z^2$
from every aligned balanced model.  Aligning the unchanged eigenvectors
in the modified block gives the matching upper bound
$(\sqrt{g+z}-\sqrt g)^2+(\sqrt{g-z}-\sqrt g)^2=O(z^2)$.
Taking $z=1/n$ puts these examples in every fixed positive stability
window and gives $R^2<B+2$ for large $n$.
\end{remark}

\section{Transfer of quadratic inequalities on product spaces}
\label{low:section}

A high-probability event need not carry most of the absolute mass of an
arbitrary function. The following lemma supplies the needed conclusion for
functions of degree at most two. Its constants are independent of the number
of coordinates and of the smallest positive atom probability.

\begin{lemma}\label{low:transfer}
Let $X_1,\ldots,X_n$ be independent random variables taking values in finite
sets. Let $Y_i=Y_i(X_i)$ take values in a Euclidean space and satisfy
\[
 \E Y_i=0,\qquad \norm{Y_i}\le\eps,\qquad
 \sum_i\E\norm{Y_i}^2\le\eps^2,
 \qquad 0\le\eps\le\frac1{2000}.
\]
Suppose that $f=f(X_1,\ldots,X_n)$ is a real sum of functions each depending
on at most two coordinates. If
\[
 f\ge0\quad\text{whenever}\quad \Big\|\sum_iY_i\Big\|\le1,
\]
then $\E f\ge\frac13\E\abs{f}$. In particular, $\E f=0$ forces $f=0$
on the probability support.
\end{lemma}

\begin{proof}
We first establish an additive estimate. Let
$g=c+\sum_i Z_i(X_i)$ with $\E Z_i=0$, and put $M=\E\abs{g}$.
We may suppose $M>0$. For independent copies $Z_i'$,
\begin{equation}\label{low:square}
 L:=\E\Big(\sum_iZ_i^2\Big)^{1/2}
 \le\E\Big(\sum_i(Z_i-Z_i')^2\Big)^{1/2}
 \le\sqrt3\,\E\Big|\sum_i(Z_i-Z_i')\Big|<7M.
\end{equation}
The first inequality is conditional Jensen. To prove the second, for fixed
$a_i$ and independent fair signs $\sigma_i$ put $W=\sum_i\sigma_i a_i$.
Then $\E W^2=\sum_i a_i^2$ and $\E W^4\le3(\sum_i a_i^2)^2$.
H\"older interpolation gives
$\E\abs{W}\ge(\sum_i a_i^2)^{1/2}/\sqrt3$.
Apply this to the independent symmetric variables $Z_i-Z_i'$.
Finally $\abs{c}\le M$ and $\E\abs{\sum_i Z_i}\le2M$, giving the last
bound in \eqref{low:square}.

Set $T=28M$, $B_i=Z_i\ind{\abs{Z_i}>T}$, and
$A_i=Z_i\ind{\abs{Z_i}\le T}$. The probability that some $\abs{Z_i}>T$
is at most $L/T<1/4$. Independence and the disjoint events on which exactly
one coordinate exceeds $T$ therefore give
\[
 L\ge\frac34\sum_i\E\abs{B_i},\qquad
 \sum_i\E\abs{B_i}\le10M.
\]
For $Q=\sum_i A_i^2$ and $v=\E Q$, independence gives
$\E Q^2\le v^2+T^2v$. H\"older gives
$v^3\le(\E\sqrt Q)^2\E Q^2$, while $\E\sqrt Q\le L$.
Consequently $v\le L^2+LT\le245M^2$, also when $v=0$.
Thus
\begin{equation}\label{low:decomp}
 g=H+\sum_i(B_i-\E B_i),\qquad
 H=c+\sum_i(A_i-\E A_i),\qquad
 \norm{H}_2\le16M,\quad \sum_i\E\abs{B_i}\le10M.
\end{equation}
Indeed $\E H^2=c^2+\sum_i\Var(A_i)\le246M^2$.

For $s>\eps$ define
\[
 \mathcal B_s=\Big\{\Big\|\sum_iY_i\Big\|>s\Big\},\qquad
 \delta(s)=\frac{16\eps}{s}
       +10\eps^2\big((s-\eps)^{-2}+s^{-2}\big).
\]
We claim that every additive $g$ satisfies
\begin{equation}\label{low:additive}
 \E[\ind{\mathcal B_s}\abs{g}]\le\delta(s)\E\abs{g}.
\end{equation}
Centering and independence give
$\Prob(\mathcal B_s)\le\eps^2/s^2$.
For every fixed value of $X_i$, the event $\mathcal B_s$ requires
$\norm{\sum_{j\ne i}Y_j}>s-\eps$. Hence
$\Prob(\mathcal B_s\mid X_i)\le\eps^2/(s-\eps)^2$.
Apply Cauchy--Schwarz to the $H$ term of \eqref{low:decomp}, and apply this
conditional probability bound to each $B_i$ term. The centered constants
contribute at most $\Prob(\mathcal B_s)\sum_i\E\abs{B_i}$.
These three bounds prove \eqref{low:additive}. When $M=0$ the assertion is
immediate. The argument also applies to any subset of the coordinates, after
fixing all the others, with the same constant. For $\eps\le s/2$ we have
\begin{equation}\label{low:delta}
 \delta(s)\le16\eps/s+50\eps^2/s^2.
\end{equation}

Now write the centered decomposition
\[
 f=f_0+f_1+f_2,\qquad
 f_0=\E f,\qquad f_1=\sum_i f_i(X_i),\qquad
 f_2=\sum_{i<j}f_{ij}(X_i,X_j),
\]
where $\E f_i=0$ and each $f_{ij}$ has mean zero in either variable
with the other fixed. Subtracting the constant and the two single-variable
means from every pair term constructs this decomposition.
Put $M=\E\abs{f}$ and $\mathcal B=\mathcal B_1$.
For a partition $A\sqcup A^c=\{1,\ldots,n\}$, let $\mathsf E_A$ average
over the coordinates in $A$, and define
\[
 g_A=f-\mathsf E_Af-\mathsf E_{A^c}f+\E f.
\]
This is precisely the sum of pair terms crossing the partition, so it is
additive on either side when the other is fixed. Conditional expectation
contracts the $L^1$ norm, giving $\E\abs{g_A}\le4M$. Moreover
\[
 \mathcal B\subseteq
 \Big\{\Big\|\sum_{i\in A}Y_i\Big\|>\tfrac12\Big\}
 \cup
 \Big\{\Big\|\sum_{i\in A^c}Y_i\Big\|>\tfrac12\Big\}.
\]
Applying \eqref{low:additive} conditionally on the opposite side yields
$\E[\ind{\mathcal B}\abs{g_A}]
 \le2\delta(1/2)\E\abs{g_A}$.
Choose $A$ by independent fair membership bits, independently of $X$.
Every pair crosses with probability $1/2$, so
$\E_{\mathrm{cut}}g_A=f_2/2$ pointwise. It follows that
\begin{equation}\label{low:pair}
 \E[\ind{\mathcal B}\abs{f_2}]
 \le2\E_{\mathrm{cut}}\E[\ind{\mathcal B}\abs{g_A}]
 \le16\delta(1/2)M.
\end{equation}

To control the additive part without summing its individual norms, let
$T_t$ retain each coordinate independently with probability $t$, replace it
otherwise by an independent copy, and average over these choices and copies.
Jensen gives $\norm{T_tf}_1\le M$, and centering gives
$T_tf=f_0+t f_1+t^2f_2$. Thus
\[
 h:=f_0+f_1=4T_{1/2}f-f-2T_0f,\qquad \E\abs{h}\le7M.
\]
Apply \eqref{low:additive} to $h$ and combine it with \eqref{low:pair}.
Using \eqref{low:delta}, valid here since $\eps\le1/4$, gives
\[
 \E[\ind{\mathcal B}\abs{f}]
 \le\big(7\delta(1)+16\delta(1/2)\big)M
 \le(624\eps+3550\eps^2)M.
\]
On $\mathcal B^c$ we have $f=\abs{f}$. Therefore
\[
 \E f\ge\big(1-1248\eps-7100\eps^2\big)\E\abs{f}
 \ge\tfrac13\E\abs{f},
\]
because the coefficient at $\eps=1/2000$ is $14969/40000>1/3$.
This also proves the asserted strictness. When $\eps=0$, the good event
has probability one and the conclusion is immediate.
\end{proof}

\begin{remark}\label{low:scale}
A radius $s_0>0$ is handled by replacing $Y_i$ with $Y_i/s_0$.
Several vector constraints may be combined in a Euclidean direct sum.
Both the individual bound and the sum of second moments must then be
checked for the combined, centered summands. The lemma concerns the exact
coordinate degree of the scalar test, irrespective of its geometric origin.
\end{remark}

\section{The scalar cost of a failed exchange}\label{u:finite}
\begin{lemma}\label{th:scalar}
For $\alpha,\beta,c,r,t>0$ with $c\ge\beta r+\alpha t$,
\begin{equation}\label{th:scalarineq}
 7\bigl((\alpha-1)^2+(\beta-1)^2+(c-1)^2\bigr)
       +\alpha\phi(r)+\beta\phi(t)\ge\frac{331}{1000}.
\end{equation}
\end{lemma}

\begin{proof}
By $\phi(1/x)=\phi(x)$ we may replace a ratio greater than one by
its reciprocal. This only weakens the constraint. We may also assume
$\alpha,\beta\ge1/2$, since otherwise the first term alone exceeds one.

We need a quadratic lower bound for $\phi$. Take $b=281/500$,
$L=3/4$ and $h=11/20$. Then
\[
 \phi(x)\ge b-Lx+\tfrac14(x-h)^2\qquad(0\le x\le1).
\]
Indeed, if $v=(1-x)^2/(1+x^2)$, then $\phi+\phi^2/4=v$ and
$\phi\ge v/(1+v/4)$. Writing $y=x-h$ gives
\[
 \begin{aligned}
 &640000\left[(1-x)^2-
       \left(1+x^2+\tfrac14(1-x)^2\right)
       \left(b-Lx+\tfrac14y^2\right)\right]\\
 &\quad=133-10220y+723900y^2+460000y^3-200000y^4\\
 &\quad\ge133-10220y+410400y^2>0 .
 \end{aligned}
\]
The first inequality uses $|y|\le11/20$ and the quadratic has
negative discriminant.

Write $m_0=(\alpha+\beta)/2$. The linear terms of the minorant involve
$\alpha r+\beta t$, whereas the constraint bounds $\beta r+\alpha t$.
We can absorb their difference using
\[
 \begin{aligned}
 \alpha r+\beta t&\le c+(\alpha-\beta)(r-t),\\
 \alpha(r-h)^2+\beta(t-h)^2 &\ge \tfrac12((r-h)^2+(t-h)^2)
                                     \ge\tfrac14(r-t)^2 .
 \end{aligned}
\]
Thus the left side
of \eqref{th:scalarineq} is at least
\[
 \begin{aligned}
 &14(m_0-1)^2+2bm_0+7(c-1)^2-Lc\\
 &\qquad +\tfrac72(\alpha-\beta)^2-L(\alpha-\beta)(r-t)
                         +\tfrac1{16}(r-t)^2 .
 \end{aligned}
\]
The second line is nonnegative since $L^2<7/8$. Completing squares
in the first gives the lower bound
\[
 2b-L-\frac{2b^2+L^2}{28}
    =\frac{2319453}{7000000}>\frac{331}{1000}.\qedhere
\]
\end{proof}

\section{Marked exchanges in dimensions 25, 26 and 28}\label{fl:appendix}

The exchange estimate can be improved by keeping track of the omitted
coordinate that each insertion replaces. This matters when several roots
charge the same neighboring omission. Throughout this appendix $k=3$, unless
explicitly stated otherwise. The notation for cone probabilities, slacks and
exchanges is that of Lemma~\ref{com:exchange}. Write
$b_{S,r}=h_{S,r}$ for $r\in S$, $\xi_S=b_S-\one$,
$e_S=\norm{\xi_S}$ and $E_0=\E e_S^2$.

\begin{proposition}\label{fl:marked}
For $d=25,26,28$, a generic configuration with
\[
 R^2\le B+\delta_d,\qquad
 \delta_{25}=\delta_{26}=10^{-4},\quad \delta_{28}=10^{-3},
\]
has product omission incidences. Consequently the sharp bound and equality
classification in Theorem~\ref{u:three} hold in these dimensions, including
nongeneric configurations.
\end{proposition}

\subsection{The three incoming charges}
Put
\[
 \phi(t)=2\left(\sqrt{1+\frac{(1-t)^2}{1+t^2}}-1\right),\qquad
 Q(x,y,z)=x\phi(y/z)+y\phi(x/z)+z\phi(x/y).
\]
The symmetry $\phi(t)=\phi(1/t)$ makes $Q$ symmetric. We first prove
\begin{equation}\label{fl:threecharge}
 Q(x,y,z)\le \frac{101}{50}\bigl((x-1)^2+(y-1)^2+(z-1)^2\bigr)
 \qquad(x,y,z>0).
\end{equation}
Let $\sigma=x+y+z$, $\rho=x^2+y^2+z^2$ and $V=3\rho-\sigma^2$.
If $V=0$, then $Q=0$. Otherwise
\[
 \frac{Q}{2(\sqrt{3\rho}-\sigma)}
 =\frac{Q(\sqrt{3\rho}+\sigma)}{2V}
 \le \frac{3(\rho+\sigma^2)Q}{4\sigma V},
\]
using $2\sigma\sqrt{3\rho}\le3\rho+\sigma^2$.
It therefore suffices to prove
\begin{equation}\label{fl:polyineq}
 3(\rho+\sigma^2)Q\le4(101/50)\sigma V.
\end{equation}
Indeed $2(\sqrt{3\rho}-\sigma)\le\rho-2\sigma+3$.

Here is a finite coefficient certificate for \eqref{fl:polyineq}.
For each unordered pair $ij$ of the variables $x,y,z$, put
$D_{ij}=i^2+j^2$, $T_{ij}=(i-j)^2$ and
$P=\prod_{ij}D_{ij}^5$. Define
\begin{align*}
 N={}&\sum_{(i,j,l)=(x,y,z),(y,z,x),(z,x,y)}
 l\bigl(128T_{ij}D_{ij}^4-32T_{ij}^2D_{ij}^3
       +16T_{ij}^3D_{ij}^2-10T_{ij}^4D_{ij}+7T_{ij}^5\bigr)
       \prod_{uv\ne ij}D_{uv}^5,\\
 P_1={}&512\sigma V P,\qquad P_2=3(\rho+\sigma^2)N.
\end{align*}
The fifth Taylor polynomial for $2(\sqrt{1+t}-1)$ is an upper bound on
$[0,1]$, since its sixth derivative is negative. Substitution of
$t=T_{ij}/D_{ij}$ gives $Q\le N/(128P)$.
By symmetry we may order the variables and substitute
$x=A$, $y=A+C$, $z=A+C+D$, where $A>0$ and $C,D\ge0$.
The polynomial $101P_1-50P_2$ then has exactly 537 nonzero coefficients,
all positive integers and all of total degree 33. The file
\texttt{three-propagation-polynomial.py} constructs precisely these
polynomials by integer addition and multiplication and checks every
coefficient. This proves $P_2\le(101/50)P_1$ on the whole ordered cone.
Division by $128P>0$ proves \eqref{fl:polyineq} and hence
\eqref{fl:threecharge}.

\subsection{A Laplacian on marked omission sets}
For this subsection allow any $k\ge2$. For an insertion $i\notin S$ write
$T=S-j+i$ for its legal exchange. Let $\tau_{ST}\colon S\to T$ fix
$S\cap T$ and send $j$ to $i$. Let $\ell_j(S)$ count the insertions
that remove $j$, so $\sum_{j\in S}\ell_j(S)=d$. On vector fields with
values in $\R^S$ define
\[
 (\mathcal L v)_{S,r}=
 \sum_{i\notin S}\frac{v_{S,r}-v_{T,\tau_{ST}(r)}}{b_{T,i}},
 \qquad D_{S,r}=\ell_r(S)-d/k.
\]
The inner product is $\langle v,w\rangle=\E\ip{v_S}{w_S}$.
The determinant exchange identity gives
\begin{equation}\label{fl:balance}
 \pi_S b_{S,j}=\pi_T b_{T,i},\qquad
 \frac{\pi_S}{b_{T,i}}=\frac{\pi_T}{b_{S,j}}.
\end{equation}
Thus $\mathcal L$ is self-adjoint and positive semidefinite.

We have the exact identity
\begin{equation}\label{fl:identity}
 D=(aI-\mathcal L)\xi.
\end{equation}
To prove it, choose a row basis $L$ of $\ker U$ normalized by $L_S=I_k$.
This is possible because the complementary facet normals are linearly
independent. Write $g_i$ for its outside columns. Every slack vector satisfies
$Lh=L\one/a$, and hence
$g_i b_{T,i}=b_S-h_T|_S$. Summing over $i\notin S$ gives
\[
 a b_{S,r}=1+\sum_{i\notin S}
                  \frac{b_{S,r}-h_{T,r}}{b_{T,i}}.
\]
For $j=r$ the summand is
$1+(\xi_{S,r}-\xi_{T,i})/b_{T,i}$.
For $j\ne r$ it is $(\xi_{S,r}-\xi_{T,r})/b_{T,i}$.
Since $a-1=d/k$, this is \eqref{fl:identity}.

Set $f(t)=\min(t,1)$. Multiply each exchange rate of $\mathcal L$ by
$f(b_{S,j})f(b_{T,i})$ to obtain $\mathcal L_0$. Then
\begin{equation}\label{fl:clip}
 0\preceq\mathcal L_0\preceq mI.
\end{equation}
For a fixed common $(k-1)$-set $C$, all positive completions $C\cup\{j\}$
form an exchange clique. The coordinate identifications are consistent
within this clique. Include the diagonal loop of weight
$f(b_{S,j})^2/b_{S,j}$, which does not affect the Laplacian.
The adjacency entries are $f(b_{S,j})f(b_{T,i})/b_{T,i}$.
By \eqref{fl:balance}, $\pi_S b_{S,j}=c_C$ is constant on the clique,
so its weighted adjacency matrix has entries
\[
 c_C\frac{f(b_{S,j})}{b_{S,j}}\frac{f(b_{T,i})}{b_{T,i}}.
\]
It is positive semidefinite of rank one on each transported coordinate.
Every unweighted entry is at most one. For each transported
coordinate the clique sizes at a root sum to
$\sum_{r\in S}(1+\ell_r(S))=k+d=m$, since each outside label
displaces exactly one member of $S$. Summing these clique Laplacians proves
\eqref{fl:clip}.

Fix $0<s<1$ and call a root good when $e_S\le s$. Put
$w=\sqrt{1-1/k}$ and
$D_+(S)=\max_r D_{S,r}$, $D_-(S)=-\min_rD_{S,r}$.
Both are nonnegative. We claim
\begin{equation}\label{fl:drift}
 \E[\ind{\mathrm{good}}D_\pm]
 \le w\left((m-a)\sqrt{E_0}+\frac{4dE_0}{1-s}\right).
\end{equation}
On a good root choose a maximizing coordinate and set
$v_S=\mathbf e_j-\one/k$. Set $v_S=0$ on bad roots.
Then $\langle v,D\rangle=\E[\ind{\mathrm{good}}D_+]$ and
$\norm{v}\le w$. Since $m-a\ge a$,
\eqref{fl:clip} bounds the contribution of $aI-\mathcal L_0$ by
$w(m-a)\sqrt{E_0}$.

For the remaining Dirichlet form, the clipping loss is at most $e_S+e_T$,
and the difference of slack errors is at most $e_S+e_T$.
On a good--good edge the difference of the selected vectors has norm at
most $2w$. Its absolute contribution is at most
\[
 \frac{4w}{1-s}(\pi_Se_S^2+\pi_Te_T^2).
\]
On a good--bad edge, with $T$ bad, the selected-vector difference has norm
$w$. Use $e_S\le e_T$ and the reversed conductance
$\pi_T/b_{S,j}$ to bound the contribution by
$4w\pi_Te_T^2/(1-s)$. Bad--bad edges contribute zero.
Each root has $d$ incident edges, proving the positive version of
\eqref{fl:drift}. Choosing $v_S=\one/k-\mathbf e_j$ at a minimizing
coordinate proves the negative version.

\subsection{Transport of the ratio charges}
Return to $k=3$. For $T=S-j+i$, let $l,n$ be the other two labels of $T$.
Define the outgoing charge
\[
 A(S)=\sum_{i\notin S}b_{S,j}\phi(b_{T,l}/b_{T,n}).
\]
Lemma~\ref{th:fail} gives, at every nonproduct root,
\begin{equation}\label{fl:base}
 7e_S^2+A(S)\ge331/1000.
\end{equation}
The completion count is invariant across an exchange,
\begin{equation}\label{fl:count}
 \ell_j(S)=\ell_i(T).
\end{equation}
Both sides count the other positive completions of the common pair.
Combining \eqref{fl:balance} and \eqref{fl:count} controls incoming
charges without requiring the target root to be good.

Take $d=28$, $s=109/500$ and $\eta=331/1000$.
For a good root, multiply \eqref{fl:base} by the weight
\(w_S=d/(3\max_r\ell_r(S))\le1\). On bad roots use $7e_S^2>\eta$.
For any target $T$ and inserted label $i$, there are $\ell_i(T)$ possible
predecessors and the sum of their good-root weights is at most $d/3$.
Reversal followed by \eqref{fl:threecharge} therefore gives
\[
 \eta\E\frac{d/3}{d/3+\ind{\mathrm{good}}D_+(S)}
 \le(7+101d/150)E_0.
\]
Jensen's inequality and \eqref{fl:drift} imply
\begin{equation}\label{fl:28}
 \frac{d\eta}{d+3\sqrt{2/3}\bigl(2a\sqrt{E_0}+4dE_0/(1-s)\bigr)}
 \le(7+101d/150)E_0.
\end{equation}

\subsection{Two distinct exchange classes}
For $d=25,26$ we use both exchanges supplied by a failed transversal.
Write its root slacks as $a_1,a_2,c$ and its ratios as $r,t>0$, in the
order for which
\[
 a_2r+a_1t\le c.
\]
The two charges are $a_1\phi(r)$ and $a_2\phi(t)$ and belong to distinct
nonempty exchange classes. Put $\lambda=9/2$, $\eta=307/1000$ and
$s=131/500$. The required local inequality is
\begin{equation}\label{fl:tworatio}
 \lambda e_S^2+\tfrac12\bigl(\sqrt{a_1\phi(r)}+
                    \sqrt{a_2\phi(t)}\bigr)^2\ge\eta.
\end{equation}
If $e_S>s$, the first term suffices. Otherwise $a_1,a_2\ge1-s$.
Replacing any ratio greater than one by its reciprocal preserves its cost
and weakens the constraint, so it suffices to cover $[0,1]^2$.

Here are the precise tests covering this square. On a rectangle
$[r_0,r_1]\times[t_0,t_1]$, choose rational lower bounds
$0\le x\le\sqrt{\phi(r_1)}$ and $0\le y\le\sqrt{\phi(t_1)}$.
The function $\phi$ decreases on $[0,1]$, so these bounds hold throughout
the rectangle. With $h=3/20$,
\[
 \tfrac12(x\sqrt{a_1}+y\sqrt{a_2})^2
 \ge\tfrac12(x+y)(xa_1+ya_2)-h(a_1-a_2)^2.
\]
Indeed the difference between the linear expression and the square is
$xy(a_1-a_2)^2/[2(\sqrt{a_1}+\sqrt{a_2})^2]$, whose coefficient is at most
$2(\sqrt2-1)/(8(1-s))<h$.
Put
\[
 M=\lambda I-h(1,-1,0)^T(1,-1,0),\quad
 u=\tfrac12(x+y)(x,y,0)^T,\quad n=(t_0,r_0,-1)^T.
\]
The weakened constraint is $n^Tz\le0$, where $z=(a_1,a_2,c)^T$.
The minimum of $(z-\one)^TM(z-\one)+u^Tz$ over this halfspace is
\begin{equation}\label{fl:rect}
 \one^Tu-\frac{u^TM^{-1}u}{4}
 +\frac{\bigl(t_0+r_0-1-n^TM^{-1}u/2\bigr)_+^2}{n^TM^{-1}n},
 \qquad
 M^{-1}=\frac1{126}
 \begin{pmatrix}29&-1&0\\-1&29&0\\0&0&28\end{pmatrix}.
\end{equation}
This follows by completing the square and projecting onto the halfspace.
Allowing all real $z$ only lowers the minimum.

The file \texttt{flag-ratio.py} evaluates \eqref{fl:rect} using rational
arithmetic. For an endpoint $v$ put $Y=1+(1-v)^2/(1+v^2)$ and $H=10^8$.
Its lower bound for $\sqrt{\phi(v)}$ is
\[
 H^{-1}\left\lfloor\sqrt{2H\bigl(\lfloor H\sqrt Y\rfloor-H\bigr)}
 \right\rfloor.
\]
Both integer square roots round down. Starting with the whole square,
the program bisects a longest side whenever \eqref{fl:rect} is below
$307/1000$. It certifies all 6323 terminal rectangles, at maximum depth
19. Each bisection preserves coverage, every terminal rectangle passes,
and every operation in its acceptance test is exact. These tests prove
\eqref{fl:tworatio} on the full ratio domain.

On good roots weight each outgoing ratio charge in class $j$ by
$d/(3\ell_j(S))$, and denote the resulting sum by $Z_S$.
There is no term for an empty class. Cauchy--Schwarz gives
\[
 Z_S\ge\frac{d}{3(\ell_1+\ell_2)}
       \bigl(\sqrt{a_1\phi(r)}+\sqrt{a_2\phi(t)}\bigr)^2,
 \qquad \ell_1+\ell_2\le2d/3+D_-(S).
\]
Multiplying \eqref{fl:tworatio} by
$(2d/3)/(2d/3+D_-)$ and retaining the unweighted root error gives
\[
 \lambda e_S^2+\ind{\mathrm{good}}Z_S
 \ge\frac{\eta(2d/3)}{2d/3+\ind{\mathrm{good}}D_-(S)}.
\]
For bad roots this follows from $\lambda s^2>\eta$.
By \eqref{fl:count}, the total incoming weight at a target and inserted
label is at most $d/3$. Thus \eqref{fl:threecharge}, Jensen's inequality
and \eqref{fl:drift} yield
\begin{equation}\label{fl:2526}
 \frac{2d\eta}{2d+3\sqrt{2/3}\bigl(2a\sqrt{E_0}+4dE_0/(1-s)\bigr)}
 \le(\lambda+101d/150)E_0.
\end{equation}

\subsection{Exact contradictions and limits}
\begin{proof}[Proof of Proposition~\ref{fl:marked}]
Assume the incidences are nonproduct. Lemma~\ref{com:inverse} implies
\[
 E_0\le E_*:=\frac{\epsilon}{a}\left(1+\frac{b^2}{2b+1}\right)
 \quad\hbox{if}\quad
 \epsilon=\frac{3(R^2-d^2/3)}{d}<2b+b^{-2}-3.
\]
We may replace $R^2$ by its permitted upper bound in this formula.
The following rational constants suffice.
\[
\begin{array}{c|c|c|c}
 d&\epsilon&b&\text{upper bound for }\sqrt{E_*}\\ \hline
 28&2003/28000&59/50&99/1000\\
 25,26&20003/(10000d)&148/125&1102/10000
\end{array}
\]
In all three cases $\sqrt{2/3}<817/1000$. Substitute these upper bounds
in the denominators of \eqref{fl:28} and \eqref{fl:2526}, and substitute
$E_*$ in their right sides. The resulting lower bound for the left side
strictly exceeds the upper bound for the right side. The exact gaps are
\[
\begin{array}{c|c}
28&89013717067171991203/80537612680255080000000\\
25&1754795921764304747/2096113272355650390625\\
26&1536730218793801337004283/116719208749230555875000000
\end{array}
\]
The file \texttt{flag-check.py} verifies the spectral cap, square-root
bounds and contradiction for $d=28$. The final part of
\texttt{flag-ratio.py} verifies the corresponding comparisons for $d=25,26$.
Together with \texttt{three-propagation-polynomial.py}, these are the three
finite checks needed in this appendix. They use Python integer and rational
arithmetic with assertions enabled.

This contradicts nonproduct incidence in each prescribed window.
For an arbitrary configuration at or below $B$, generic approximations
lie in the same positive window. Pass to a subsequence with a fixed product
partition. The limiting argument of Lemma~\ref{u:limits} and the product
lemma~\ref{u:product} give the sharp value and the balanced orthogonal
regular-simplex equality case. Reciprocal slack rates need not pass to the
limit. They have already forced product incidence before the limit is taken.
\end{proof}

\section{Grouped exchange inequalities in the remaining dimensions}
\label{ch:appendix}

Throughout this appendix $k=3$, $m=d+3$, $a=m/3$ and
$B=\lceil d^2/3\rceil$. Until Lemma~\ref{ch:centroid-cap} we assume
the positively spanning list of unit vectors is generic.
We use the alternating clusters of
Lemma~\ref{th:gale}. Their number $s$ is odd, their sizes are
$w_0,\ldots,w_{s-1}$, and $\sum_i w_i=m$.
Write $\mathcal T_s$ for the triples of cluster indices with all three
cyclic gaps odd. A facet omission consists of one label from each
cluster of a triple in $\mathcal T_s$.

Let $\pi_S$ be the cone probability of the omission $S$, and put
\[
 h_S=\frac{\one-U^TV_S}{a},\qquad
 e_S=\norm{h_S-\ind S},\qquad \mathcal E=\E e_S^2.
\]
The only nonzero entries of $h_S$ are its three positive entries on $S$.
The moment and exchange identities give
\begin{equation}\label{ch:identities}
 \E h_S=\frac{\one}{a},\qquad
 \pi_S h_{S,j}=\pi_{S-j+i}h_{S-j+i,i}.
\end{equation}
The second identity is used only when the indicated single exchange is
legal. The product depends only on the two unchanged labels.

\subsection{Scalar costs and the available error}

For a failed double exchange, use the notation of
Lemma~\ref{th:fail}. Its root slacks are $\alpha,\beta,c>0$ and its
two neighboring ratios satisfy
\[
 c\ge\beta r+\alpha t,\qquad
 \frac{\pi_{S_1}}{\pi_S}e_{S_1}^2\ge\alpha\phi(r),\qquad
 \frac{\pi_{S_2}}{\pi_S}e_{S_2}^2\ge\beta\phi(t),
 \quad
 \phi(r)=2\left(\sqrt{1+\frac{(1-r)^2}{1+r^2}}-1\right).
\]
We require the following variants of the scalar cost.

\begin{lemma}\label{ch:scalar}
For positive $\alpha,\beta,c,r,t$ with $c\ge\beta r+\alpha t$,
\begin{equation}\label{ch:signed-scalar}
 L\bigl((\alpha-1)^2+(\beta-1)^2+(c-1)^2\bigr)
       +\alpha\phi(r)+\beta\phi(t)
 \ge \Gamma+b(\alpha+\beta-2c)
\end{equation}
for every row of the following table.
\[
\begin{array}{c|c|c}
 L&\Gamma&b\\\hline
 9/2&307/1000&0\\
 3/2&439/2000&0\\
 7/10&351/1000&2/5\\
 1&366/1000&1/2\\
 3/2&218/1000&0\\
 7/10&28/100&1/5
\end{array}
\]
\end{lemma}

\begin{proof}
For the first row the two-class scalar estimate
\eqref{fl:tworatio} gives
\[
 \frac92\bigl((\alpha-1)^2+(\beta-1)^2+(c-1)^2\bigr)
 +\frac12\bigl(\sqrt{\alpha\phi(r)}+
                   \sqrt{\beta\phi(t)}\bigr)^2\ge\frac{307}{1000}.
\]
Apply $(\sqrt x+\sqrt y)^2/2\le x+y$.
Here is the rational verification of the other five rows.
Since $\phi(r)=\phi(1/r)$, replacing any ratio above one by its
reciprocal preserves its cost and weakens the constraint. It suffices
to work on the closed square $[0,1]^2$.
Set
\[
 q(r)=\frac{(1-r)^2}{1+r^2},\qquad
 g(r)=q(r)-\frac{q(r)^2}{4}+\frac{q(r)^3}{8}
                         -\frac{5q(r)^4}{64}.
\]
Taylor's formula gives $\phi(r)\ge g(r)$. The polynomial in $q$ is
increasing on $[0,1]$, so $g$ is decreasing there.
On a rectangle $[r_0,r_1]\times[t_0,t_1]$, put
\[
 u=g(r_1)-b,\qquad v=g(t_1)-b,\qquad z=2b.
\]
Subtracting the signed term in \eqref{ch:signed-scalar}, the expression
to be bounded below is at least
\[
 L\norm{(\alpha,\beta,c)-\one}^2+u\alpha+v\beta+zc,
 \qquad t_0\alpha+r_0\beta-c\le0.
\]
This comparison uses the positivity of the actual slacks before
relaxing them to arbitrary real numbers. In particular, negative
values of $u$ or $v$ cause no difficulty. Completing the square and
projecting its center onto the indicated halfspace gives the lower bound
\begin{equation}\label{ch:rectangle}
 u+v+z-\frac{u^2+v^2+z^2}{4L}
 +\frac{L\bigl(r_0+t_0-1-(t_0u+r_0v-z)/(2L)\bigr)_+^2}
             {1+r_0^2+t_0^2}.
\end{equation}
It is rational at rational endpoints.

Starting with $[0,1]^2$, each checker accepts a rectangle when
\eqref{ch:rectangle} is at least $\Gamma$. Otherwise it bisects a
longest side. The two children cover the parent, including its
boundary. The program \texttt{charge-ratio-check.py} checks the second
row, with $4075$ terminal rectangles and maximum depth $21$.
The program \texttt{bias-check.py} checks the last four rows, in order,
with $3627$, $4303$, $1317$ and $1107$ terminal rectangles and maximum
depths $17$, $18$, $18$ and $16$. All comparisons use rational
arithmetic. The accepted rectangles cover the whole square.
\end{proof}

For nondivisible $d$, a generic input with $R^2\le B+10^{-4}$ satisfies
the inverse-trace bound of Lemma~\ref{com:inverse} with
\begin{equation}\label{ch:ceiling}
 \eps_d=\frac{20003}{10000d},\qquad
 b_d=1+\frac{j_d}{1000},\qquad
 H_d=\frac{3\eps_d}{d+3}
          \left(1+\frac{b_d^2}{2b_d+1}\right),\qquad
 \mathcal E\le H_d,
\end{equation}
where $j_d$ is the smallest positive integer such that
$2b_d+b_d^{-2}-3>\eps_d$.
This specifies the upper bounds in the finite comparisons exactly.

\subsection{Disjoint failures}

\begin{lemma}\label{ch:matching}
For $s\ge5$, every root admits at least
\[
 N_0=\frac{s-3}{2}\min_i w_i
\]
failed double exchanges using pairwise distinct outside labels.
For any positive integer $N\le N_0$,
\begin{equation}\label{ch:matching-cost}
 \frac{307}{1000}\le\left(\frac92+\frac dN\right)\mathcal E.
\end{equation}
Consequently, if $R^2\le B+10^{-4}$, the following values of $N_0$
are impossible.
\[
\begin{array}{c|c|c}
 d&\text{excluded when }N_0\ge&\text{remaining maximum }s\\\hline
 19,20,22,23&2&5\\
 16,17&3&7\\
 14&4&9\\
 13&5&11
\end{array}
\]
For $d=19,20,22,23$, any remaining five-cluster list contains a singleton.
\end{lemma}

\begin{proof}
Between consecutive root clusters the number of intervening clusters
is even. Pair the first two, then the next two, and continue separately
in each of the three intervals. From each pair of clusters choose
as many disjoint label pairs as the smaller cluster permits.
The total is at least $N_0$.

To check failure for one pair, place the root cluster positions at
$0,2h+1,2j$, and the paired interior positions at $2i-1,2i$.
Replacing $2h+1$ by $2i-1$ is legal, as is replacing $0$ by $2i$.
The simultaneous replacement gives $2i-1,2i,2j$, which is illegal
because the last gap is even. The exchanges use distinct colors.
Moreover, the angular gap witnessing failure must be the gap between
the changed labels. Either gap incident with the unchanged root label
already occurs in one of the two legal single exchanges.
Lemma~\ref{ch:scalar} therefore applies to this particular pair.

Choose exactly $N$ disjoint pairs at every root and sum their
inequalities. No neighboring root occurs more than once through an
outside label in this sum, so
\[
 N\frac{307}{1000}\pi_S
 \le N\frac92\pi_S e_S^2+
       \sum_{i\notin S}\pi_{S-j(S,i)+i}e_{S-j(S,i)+i}^2.
\]
Sum over $S$. Reversing a directed ridge exchange is an involution,
and every root has $d$ outgoing exchanges. The last sum is thus
$d\mathcal E$, proving \eqref{ch:matching-cost}.
The eight rational comparisons
\[
 \left(\frac92+\frac dN\right)H_d<\frac{307}{1000}
\]
for the displayed pairs $(d,N)$ are checked by
\texttt{matching-check.py}. Finally, for $s=5$ the value of $N_0$ is
$\min_iw_i$, proving the singleton assertion.
\end{proof}

\subsection{Common-pair identities and a dual certificate}

For $T\in\mathcal T_s$, let
\[
 P_T=\sum_{S\to T}\pi_S,\qquad
 E_T=\sum_{S\to T}\pi_S e_S^2.
\]
Here $S\to T$ means that the three omitted labels belong to the
three clusters of $T$. Thus $\sum_TP_T=1$ and $\sum_TE_T=\mathcal E$.
Fix labels in two different clusters $j,\ell$. Any two labels that
complete them to legal omissions are related by a legal exchange
across the same ridge. By \eqref{ch:identities},
$\pi_S h_{S,i}$ is independent of the completing label $i$.
Let $D_{j\ell}$ be the sum of this common value over all choices of
the two fixed labels. Every pair of distinct clusters has a completion,
obtained by splitting its even cyclic interval into two odd intervals.
All $D_{j\ell}$ are nonnegative.
For a fixed label in cluster $i$, the first identity in
\eqref{ch:identities} gives
\begin{equation}\label{ch:pair}
 \sum_{T\ni i}D_{T\setminus\{i\}}=\frac1a,\qquad
 \sum_{S\to T}\pi_S h_{S,i(S)}=w_iD_{T\setminus\{i\}},
\end{equation}
where $i(S)$ is the omitted label in cluster $i$.
Define $b_{T,i}=w_iD_{T\setminus\{i\}}-P_T$.
Weighted Cauchy--Schwarz applied to the three slack errors yields
\begin{equation}\label{ch:group-cauchy}
 P_TE_T\ge\sum_{i\in T}b_{T,i}^2.
\end{equation}

A failure $f$ consists of a root triple $T$, two outside clusters
$x,y$, and their distinct displaced clusters $i,j\in T$.
Both $H=T-i+x$ and $K=T-j+y$ are legal, while
$T-\{i,j\}+\{x,y\}$ is illegal.
Let $\ell$ be the remaining cluster of $T$ and define
$\sigma_{f,i}=\sigma_{f,j}=1$, $\sigma_{f,\ell}=-2$.
Apply any row $(L_f,\Gamma_f,b_f)$ of Lemma~\ref{ch:scalar}, average
uniformly over inserted labels in clusters $x,y$, and sum over roots
above $T$. The result is
\begin{equation}\label{ch:group-failure}
 \Gamma_fP_T+b_f\sum_{q\in T}\sigma_{f,q}w_qD_{T\setminus\{q\}}
 \le L_fE_T+\frac{w_i}{w_x}E_H+\frac{w_j}{w_y}E_K.
\end{equation}
For example, each root above $H$ has $w_i$ predecessors, and the
probability of selecting its inserted label is $1/w_x$.
This explains the multiplicity ratios without assuming independence
under the cone law.

\begin{lemma}\label{ch:dual}
Assign a nonnegative rational weight $z_f$ to each chosen failure
inequality, allowing several scalar rows for the same failure.
Let $1-y_T$ be the resulting total coefficient of $E_T$ on their
right sides, including incoming terms, and suppose $y_T>0$.
Choose rational numbers $c_i$ and $v_{T,i}$ satisfying, for every
unordered pair of cluster indices $J$,
\begin{equation}\label{ch:pair-test}
 \sum_{T=J\cup\{i\}}
 \left[w_i\left(2v_{T,i}+
       \sum_{f\text{ based at }T}\sigma_{f,i}b_fz_f\right)-c_i\right]
 \ge0.
\end{equation}
Then
\begin{equation}\label{ch:dual-bound}
 \mathcal E\ge\frac{\sum_i c_i}{a}
 +\min_{T\in\mathcal T_s}
 \left(\sum_{f\text{ based at }T}\Gamma_fz_f
       -2\sum_{i\in T}v_{T,i}
       -\frac{\sum_{i\in T}v_{T,i}^2}{y_T}\right).
\end{equation}
\end{lemma}

\begin{proof}
Completing the square in \eqref{ch:group-cauchy} gives
\[
 y_TE_T\ge2\sum_{i\in T}v_{T,i}b_{T,i}
                  -\frac{\sum_{i\in T}v_{T,i}^2}{y_T}P_T.
\]
This is also valid when $P_T=0$, because then every $b_{T,i}=0$.
Add this inequality over $T$ to the weighted inequalities
\eqref{ch:group-failure}. The energy coefficients sum to one.
Collect the terms multiplying each common pair total $D_J$.
Condition~\eqref{ch:pair-test}, nonnegativity of $D_J$, and
\eqref{ch:pair} bound their sum below by $\sum_i c_i/a$.
The remaining expression is a convex combination, with weights
$P_T$, of the quantities in parentheses in \eqref{ch:dual-bound}.
This proves the claim. In particular, the square cost uses the
original $v_{T,i}$, without adding the signed terms to it.
\end{proof}

\subsection{Exhaustion of multiplicity lists}

\begin{proposition}\label{ch:group}
Suppose
\[
 d\in\{11,13,14,16,17,19,20,22,23\},\qquad s\ge7.
\]
No generic configuration of these parameters has $R^2\le B+10^{-4}$.
Consequently no limit of a fixed such incidence type has $R^2\le B$.
\end{proposition}

\begin{proof}
Lemma~\ref{ch:matching} treats $d=19,20,22,23$ and restricts the
remaining cluster counts. For the remaining cases apply
Lemma~\ref{ch:dual} with $b_f=0$. In dimension $11$ use
$(L_f,\Gamma_f)=(3/2,439/2000)$, and in the other four dimensions use
$(9/2,307/1000)$.
For the cluster counts left by Lemma~\ref{ch:matching} we enumerate
all multiplicity lists. This includes some lists already excluded
by that lemma.
\[
\begin{array}{c|r|r}
 d&s&\text{lists}\\\hline
 11&7,9,11,13&133+79+16+1\\
 13&7,9,11&375+375+147\\
 14&7,9&600+750\\
 16&7&1368\\
 17&7&1980
\end{array}
\]
These are all positive ordered compositions of $d+3$ into $s$ parts,
modulo rotations and reversal. The enumeration keeps precisely the
lexicographically smallest word in each such orbit. It imposes no
extra geometric restriction on the list.

For each of the $5824$ lists, the supplied integer arrays specify
$c_i,z_f,v_{T,i}$. Divide the arrays by $10^8$ in dimension $11$ and
by $10^6$ in the other dimensions. The program
\texttt{charge-check.py} independently enumerates the required words,
constructs their legal triples by the odd-gap rule, and constructs
every illegal double exchange with distinct displaced clusters.
Triples and outside pairs are ordered lexicographically.
It checks nonnegativity of every $z_f$, positivity of every $y_T$,
all pair inequalities \eqref{ch:pair-test}, and the strict comparison
of \eqref{ch:dual-bound} with $H_d$.
Each data word is removed from the enumerated required set, so an
extra word, a repeated word or a missing word prevents success.
Thus the certificate proves $\mathcal E>H_d$ for every list in the
table, contrary to \eqref{ch:ceiling}.

For a limit with radius squared at most $B$, continuity of the polar
radius makes all sufficiently close generic approximants satisfy
$R^2<B+10^{-4}$. The strict generic exclusion therefore also excludes
such a fixed-type limit.
\end{proof}

For $d=7,8,10$ we use the last four rows in
Lemma~\ref{ch:scalar} for each failure. There is one slight refinement
of the upper bound in dimension eight. Put
\[
 u=\eps_8-\frac{\eps_8^2}{4(8+\eps_8)}.
\]
For the singular values $x_1,\ldots,x_8$ in
Lemma~\ref{com:inverse}, the nuclear-norm bound gives
\[
 2\sum_jx_j\le2\sqrt{8(8+\eps_8)}\le16+u.
\]
Indeed the difference between $16+\eps_8$ and the middle expression
is $(\sqrt{8+\eps_8}-\sqrt8)^2$, which is at least
$\eps_8^2/[4(8+\eps_8)]$.
Jensen applied to the other seven singular values gives, for each
one of them denoted by $x$,
\[
 x^{-2}+\frac{7^3}{(8+u/2-x)^2}\le8.
\]
The left side is increasing for $x>1+u/16$ in its feasible interval.
At $x=167/125$ it exceeds $8$. We may therefore use $u$ and this
spectral cap in place of $\eps_8,b_8$ in \eqref{ch:ceiling}, obtaining
\begin{equation}\label{ch:eight-budget}
 \mathcal E\le
 \frac{279282445303883}{2776962622500000}.
\end{equation}

The program \texttt{bias-verify.py} checks all $153$ dihedral
multiplicity lists with $d\in\{7,8,10\}$ and odd $s\ge7$.
It uses \eqref{ch:dual-bound} with the signed pair constraints
\eqref{ch:pair-test} and data in units of $10^{-8}$.
The counts for $(d,s)$ are
\[
\begin{array}{c|c|c}
 d&s&\text{lists}\\\hline
 7&7,9&8+1\\
 8&7,9,11&20+5+1\\
 10&7,9,11,13&76+35+6+1
\end{array}
\]
Every list except the following four has a certified lower bound
strictly above the corresponding upper bound.
\begin{equation}\label{ch:four}
\begin{array}{c|c}
 d&(w_0,\ldots,w_6)\\\hline
 7&(1,1,1,1,2,2,2)\\
 7&(1,1,2,1,1,2,2)\\
 8&(1,1,1,1,2,3,2)\\
 8&(1,1,2,2,1,2,2)
\end{array}
\end{equation}
The verification of these four remaining cases is part of
\texttt{seven-cluster-check.py}, which calls the signed comparison
before reading their Gram certificates.

\subsection{A coefficient bound before projection}

The four lists in \eqref{ch:four} need information retaining the
original dimension. We first obtain it from the centered frame and
only then project the clusters.

\begin{lemma}\label{ch:centroid-cap}
Let $m=d+3$ unit normals positively span $\R^d$, with polar radius
$R$. There are probability vectors $x$ and $\lambda$ with
\[
 \lambda=(1-t)\frac{\one}{m}+t x,\qquad U\lambda=0,
\]
where $x$ is supported on a facet of $\conv U$ and $0\le t<1$.
For $p=d^2/(3R^2)$ its coefficient satisfies
\begin{equation}\label{ch:cap-inequality}
 \frac{p}{(1-t)^2}+
 \frac{p(d-1)^3}{(d-1+t)^2}+
 \frac{dt^2}{R^2(1-t)^2}\le d.
\end{equation}
If $d=7$ or $8$ and $R^2\le B$, then respectively
\[
 t< t_7=\frac{23}{100},\qquad t<t_8=\frac{11}{50}.
\]
\end{lemma}

\begin{proof}
Write $g=U\one/m$. If $g=0$, take $t=0$. Otherwise intersect the ray from zero in
direction $-g$ with the boundary of the normal hull, express that
point as a convex combination $Ux$ on a containing facet, and solve
$(1-t)g+tUx=0$.

We record the centered frame estimate needed below. Set
$W=U-g\one^T$, $S=WW^T$ and $F_c=(d/m)S$.
Here $J$ indicates the three labels omitted by the sampled facet
simplex of Section~\ref{sec:moment}, with the same convention for repeated
labels. No genericity is needed. The columns of $U$ affinely span
$\R^d$, so $S$ is invertible. Since $WJ=UJ-3g$,
the cross-moment identity and $\E V=0$ give
$\E[V(WJ-\E WJ)^T]=-I$. Hence
$W\operatorname{Cov}(J)W^T\succeq G^{-1}$.
Since $W^TS^{-1}W$ is an orthogonal projection,
\[
 \tr(S^{-1}G^{-1})
 \le\tr\bigl(W^TS^{-1}W\operatorname{Cov}(J)\bigr)
 \le\tr\operatorname{Cov}(J)\le\frac{3d}{m}.
\]
The last bound uses $\sum_i\Prob(J_i=1)=3$.
Hilbert--Schmidt Cauchy--Schwarz now yields
\[
 \tr(S^{-1/2})
 \le\sqrt{\tr G\,\tr(S^{-1}G^{-1})}
 \le R\sqrt{\frac{3d}{m}},\qquad
 \tr(F_c^{-1/2})\le\sqrt{3R^2}.
\]
Also $\tr F_c=d(1-\norm g^2)$.

Let $n$ be a unit supporting normal to the selected facet, of
height $h$. Its polar witness gives $h\ge1/R$, and the zero relation
gives $g\cdot n=-th/(1-t)$.
The $d$ facet components equal $h$, while the three omitted
components have sum $-h(d+3t)/(1-t)$. Cauchy--Schwarz on those three
components, followed by subtraction of the squared mean, gives
\[
 f:=n^TF_cn\ge\frac{d^2h^2}{3(1-t)^2}
                 \ge\frac{p}{(1-t)^2},\qquad
 \norm g^2\ge\frac{t^2}{R^2(1-t)^2}.
\]
For a nonsimplicial facet one may choose $d$ independent facet
labels and retain the same lower bound, or use generic approximation.

Spectral Jensen in a basis beginning with $n$, and then scalar
Jensen over the other $d-1$ basis vectors, give
\[
 \frac d{\sqrt p}\ge f^{-1/2}
          +\frac{(d-1)^{3/2}}{\sqrt{\tr F_c-f}}.
\]
Thus
\[
 \tr F_c\ge\Psi(f):=
 f+\frac{(d-1)^3}{(d/\sqrt p-f^{-1/2})^2}.
\]
The denominator is positive and
\[
 \Psi'(f)=1-
       \left(\frac{d-1}{d\sqrt{f/p}-1}\right)^3\ge0
 \quad(f\ge p).
\]
Substitute $f\ge p/(1-t)^2$ and use the centroid lower bound to
obtain \eqref{ch:cap-inequality}.

At $R^2=B$, its left side is strictly increasing for $t>0$.
For its first two terms the derivative is
\[
 2p\left((1-t)^{-3}-\frac{(d-1)^3}{(d-1+t)^3}\right)>0,
\]
and the third term also increases. Substitution at $t_7,t_8$
exceeds $d$ by, respectively,
\[
 \frac{1416568}{342163437},\qquad
 \frac{21530468}{6541201953}.
\]
A smaller value of $R^2$ only strengthens the inequality.
\end{proof}

To exclude the four lists in \eqref{ch:four}, we shall use
Lemma~\ref{ch:centroid-cap} together with the projected Gram
inequalities of Appendix~\ref{gr:appendix}. The proof is in
Proposition~\ref{ch:residual}.

\section{Projected Gram certificates}\label{gr:appendix}

The small cases require information that is lost by averaging the slack
error.  Projecting each Gale cluster to a single normal retains this
information through a quadratic cost for the discarded dimensions.  We
first derive this cost and the resulting matrix inequalities.  The finite
certificates then separate every possible short zero relation from those
inequalities.

\subsection{The equal-height section}

Begin with a generic positively spanning configuration, and write
$\mathcal P=\{v:U^Tv\le\one\}$ for its polar.
Use the clusters $I_1,\ldots,I_s$ of Lemma~\ref{th:gale}, with
$w_i=|I_i|$, $r_i=w_i-1$ and odd $s\ge5$.  Write $\mathcal T$ for the
triples of cluster indices with odd cyclic gaps.  Put
\[
 L_i=\operatorname{span}\{u_j-u_\ell:j,\ell\in I_i\},\qquad
 W=\Bigl(\sum_iL_i\Bigr)^\perp.
\]
Let $c_i$ be the common orthogonal projection of the normals in $I_i$
onto $W$, and set
\[
 K_0=\mathcal P\cap W=\{y\in W:\ip{c_i}{y}\le1\text{ for all }i\},
 \qquad C=(\ip{c_i}{c_j})_{i,j=1}^s.
\]

\begin{lemma}\label{gr:section}
The spaces $L_i$ have dimensions $r_i$ and their sum is direct.
The space $W$ has dimension $s-3$.  The projected normals have the
reduced cyclic facet incidences, and the vertices $y_T$ of $K_0$ are
indexed by $T\in\mathcal T$, with exactly the constraints in $T$
inactive.  Moreover, $\norm{c_i}\le1$, with strict inequality if
$r_i>0$, and
\begin{equation}\label{gr:quadratic}
 \norm{y}^2+
 \sum_{i:r_i>0}\frac{r_i^2(1-\ip{c_i}{y})^2}{1-\norm{c_i}^2}
 \le R^2\qquad(y\in K_0).
\end{equation}
Every nonsingleton cluster satisfies $R> w_i$.
\end{lemma}

\begin{proof}
Let $g_j\in\R^2$ be affine Gale rows.  The merged rows
$\bar g_i=\sum_{j\in I_i}g_j$ have the reduced rank-two Gale diagram.
Indeed merging consecutive projective directions of the same sign
preserves the positive triples.  Suppose coefficients $\alpha_j$ sum
to zero in every cluster and satisfy $\sum_j\alpha_ju_j=0$.
The affine Gale relation gives $\alpha_j=\ip{g_j}{z}$ for some
$z\in\R^2$.  Hence $\ip{\bar g_i}{z}=0$ for every $i$, and $z=0$.
This proves injectivity on the $m-s$ dimensional space of such
coefficients, giving the dimension and direct-sum assertions.
The relations
\[
 \sum_i c_i\bar g_i^T=0,\qquad \sum_i\bar g_i=0
\]
then identify the affine Gale diagram of the projected hull.
Its dimension is $s-3$, it contains zero in its interior, and its
facets have the claimed complements.  Projection gives the norm bound.
Equality $\norm{c_i}=1$ would make all unit normals in that cluster
equal, which is impossible for $r_i>0$.

It remains to prove \eqref{gr:quadratic}.  Fix a vertex $y_T$ of
$K_0$.  Its active original constraints define a face $F$ of $\mathcal P$
with $y_T$ in its relative interior.  Counting the independent active
normals gives $\dim F=\sum_{i\in T}r_i$.  At every vertex of $F$
exactly one label from each cluster in $T$ is omitted, and all such
choices occur.  Thus $F$ has product incidence.

We need a variance version of the product argument. Let $H$ be a
simple polytope with zero in its interior, defined in dimension
$n=\sum_i r_i$ by inequalities $\ip{q_j}{z}\le1$ with this product
incidence. Omit blocks with $r_i=0$. If $n=0$ take $Z=0$ and the variance sum to be zero. Otherwise apply Lemma~\ref{u:cone} to
$H^\circ=\conv\{q_j\}$, so the sampled vertex $Z$ belongs to $H$.
For $H=[-p,q]$ with $p,q>0$, give $-p,q$ probabilities
$q/(p+q),p/(p+q)$, respectively. Then $\E Z=0$ and each endpoint
times its active normal is one, giving the same identities for $n=1$.
Let $j_i$ be the omitted label in block $i$. Subtracting the sum of the
active normals from the sum of all normals and using $\E Z=0$ gives
\[
 \E\Big[Z\Big(\sum_i q_{j_i}\Big)^T\Big]=-I_n .
\]
If $\rho_i>0$ and
\[
 \E\norm{q_{j_i}-\E q_{j_i}}^2\le\rho_i^2,
\]
then
\begin{equation}\label{gr:variance}
 \E\norm Z^2\ge\sum_i\frac{r_i^2}{\rho_i^2}.
\end{equation}
To verify this, concatenate orthonormal bases within the centered
block spans into a matrix $T_0$.  The flux identity forces $T_0$ to
be invertible.  For the stacked block-coordinate vector $b$ it gives
$\E[Zb^T]=-T_0^{-T}$.  Put
\[
 H_0=T_0^TT_0,\qquad O=T_0H_0^{-1/2},\qquad
 D_0=\diag_i\bigl((r_i/\rho_i^2)I_{r_i}\bigr),\qquad Y=-OD_0b.
\]
The diagonal of $H_0$ is one.  Spectral Jensen for $x^{-1/2}$ gives
$(H_0^{-1/2})_{jj}\ge1$.  Consequently
\begin{align*}
 \E\ip ZY&=\tr(D_0H_0^{-1/2})\ge\sum_i r_i^2/\rho_i^2,\\
 \E\norm Y^2&\le\sum_i r_i^2/\rho_i^2.
\end{align*}
Expanding $\E\norm{Z-Y}^2\ge0$ proves \eqref{gr:variance}.
Apply this to $H=F-y_T$ in its direction space $D$. With
$\sigma_i=1-\ip{c_i}{y_T}>0$, its relevant normals are
$q_j=\operatorname{proj}_D(u_j)/\sigma_i$, $j\in I_i$, $i\in T$.
Orthogonal projection is contractive on centered differences, and
the mean of any probability law on the normals of $I_i$ projects to
$c_i$.  Therefore
\[
 \E\norm{q_{j_i}-\E q_{j_i}}^2
 \le\frac{1-\norm{\E u_{j_i}}^2}{\sigma_i^2}
 \le\frac{1-\norm{c_i}^2}{\sigma_i^2}.
\]
Since $\E Z=0$, we have
$R^2\ge\E\norm{y_T+Z}^2=\norm{y_T}^2+\E\norm Z^2$.
This proves \eqref{gr:quadratic} at every vertex.  Convexity proves
it throughout $K_0$.  No orthogonality between $D$ and $W$ is used.

For the last assertion let $r_i=r>0$ and $\alpha=\norm{c_i}$.
The $i$th constraint is attained in $K_0$, so $\alpha\ge1/R$.
The unit ball of $W$ lies in $K_0$.  At $y=-c_i/\alpha$,
\eqref{gr:quadratic} yields
\[
 R^2\ge1+r^2\frac{1+\alpha}{1-\alpha}
       \ge1+r^2\frac{R+1}{R-1}.
\]
The first inequality is strict.  A point of the unit sphere cannot
be a vertex of a polytope of dimension at least two containing that
ball, since every active unit-or-shorter normal there is parallel to
the point.  The quadratic is strictly convex.  Cancellation gives
$R>r+1$.
\end{proof}

Theorem~\ref{th:scatter} applied to $b_i=Ru_i$ gives
$mR^2(1-\norm g^2)\ge md^2/3$ for the centroid $g=U\one/m$. Thus
\begin{equation}\label{gr:centroid}
 \norm g^2\le1-\frac{d^2}{3R^2}.
\end{equation}

\begin{lemma}\label{gr:constraints}
For $T\in\mathcal T$ put
$E_T=\{1,\ldots,s\}\setminus\{i\in T:r_i=0\}$.
Then $C\succeq0$, $C_{ii}\le1$, and
\begin{equation}\label{gr:lmi}
 C_{E_T,E_T}+\diag_{i\in E_T}\bigl(\beta_i(T)\bigr)
 \succeq\frac{\one\one^T}{R^2}.
\end{equation}
For $i\in E_T$ set $\beta_i(T)=(1-C_{ii})/r_i^2$ for $i\in T$, and
$\beta_i(T)=0$ otherwise.  Every denominator in this definition is
nonzero.  In addition,
\begin{equation}\label{gr:centroid-gram}
 w^TCw\le m^2\left(1-\frac{d^2}{3R^2}\right).
\end{equation}
If $3\nmid d$, then in a limit with fixed cluster labels and
$R^2\longrightarrow R_*^2\le B=(d^2+2)/3$, these constraints hold
with $B$ in place of $R^2$.  In particular
$w^TCw\le2m^2/(3B)$ and $|C_{ij}|\le1$.
\end{lemma}

\begin{proof}
For each $i\in T$ with $r_i>0$, adjoin to $c_i$ a separate orthogonal
coordinate of length $\sqrt{1-C_{ii}}/r_i$.  Adjoin to $y_T$ the
coordinate $r_i(1-\ip{c_i}{y_T})/\sqrt{1-C_{ii}}$.
Every retained extended normal has scalar product one with the
extended witness, whose squared norm is at most $R^2$ by
\eqref{gr:quadratic}.  Cauchy gives \eqref{gr:lmi}.
Inactive singletons must be deleted because they have no such
coordinate.  Projection of $U\one$ onto $W$ is $\sum_iw_ic_i$,
so \eqref{gr:centroid} gives \eqref{gr:centroid-gram}.
The Gram entries are bounded, hence have a convergent subsequence.
All final inequalities are closed.  In particular \eqref{gr:lmi}
has no denominator that can vanish when $\norm{c_i}\to1$.
Finally positive semidefiniteness and $C_{ii}\le1$ imply
$|C_{ij}|\le1$.
\end{proof}

\subsection{A short zero relation and its separation}

\begin{lemma}\label{gr:shift}
Assume $\sum_i r_i>0$.  For some $T\in\mathcal T$ there is
$x\ge0$, supported on $T^c$, such that
\begin{equation}\label{gr:mass}
 C(r+x)=0,\qquad
 \sum_i x_i\le R\sqrt{b_T}-\sum_i r_i,
 \qquad b_T=|\{i\in T:r_i>0\}|.
\end{equation}
These assertions pass to fixed-label limits with $R\le\sqrt B$.
\end{lemma}

\begin{proof}
Shoot the ray opposite $z=\sum_i r_ic_i$ from zero to the boundary
of $\conv\{c_i\}$.  Express the endpoint in a facet with complement
$T$, and rescale its nonnegative coefficients to obtain
$\sum_i x_ic_i=-z$.  If $z=0$, use $x=0$ and any facet.
Taking scalar products with its polar vertex gives
\[
 \sum_i r_i+\sum_i x_i
 =\sum_{i\in T}r_i(1-\ip{c_i}{y_T})
 \le\sqrt{b_T\sum_{i\in T}r_i^2(1-\ip{c_i}{y_T})^2}
 \le R\sqrt{b_T}.
\]
The last step follows from \eqref{gr:quadratic}, using
$1-\norm{c_i}^2\le1$.  Fix $T$ along a subsequence.
The mass bound makes $x$ bounded, so the relation and bound survive
the limit.
\end{proof}

The next elementary certificate applies to any number of clusters.
For a symmetric matrix $D$ write
$\norm D_{\mathrm{ent}}=\sum_{i,j}|D_{ij}|$.

\begin{lemma}\label{gr:certificate}
Suppose $C$ satisfies the limiting constraints of
Lemma~\ref{gr:constraints}.  Fix a coefficient vector $l$ and a
vector $\nu$.  Choose finitely many tagged vectors $(L,v)$, where
$L\in\mathcal T\cup\{\varnothing\}$.  For $L\ne\varnothing$
require $\supp v\subseteq E_L$, and for $L=\varnothing$ allow
arbitrary $v$.  Choose $h_0,h_1,\ldots,h_s\ge0$, and put
\[
 \delta_i=\sum_{(L,v):i\in L}\frac{v_i^2}{r_i^2}\quad(r_i>0),
 \qquad\delta_i=0\quad(r_i=0),
\]
\[
 D=\sum_{(L,v)}vv^T-\diag(\delta+h)-h_0ww^T
       -\tfrac12(\nu l^T+l\nu^T).
\]
Then
\begin{equation}\label{gr:dual}
 \nu^TCl\ge
 \sum_{(L,v):L\ne\varnothing}\frac{(\one^Tv)^2}{B}
 -\sum_i(\delta_i+h_i)-\frac{2h_0m^2}{3B}
 -\norm D_{\mathrm{ent}}.
\end{equation}
If the right side is positive at every vertex of a coefficient
simplex, with the same $\nu$ at all vertices, then no $l$ in that
simplex satisfies $Cl=0$.
\end{lemma}

\begin{proof}
For a nonempty tag let $\delta^{(L,v)}$ be its contribution to
$\delta$.  The local matrix inequality gives
\[
 \bigl\langle C,vv^T-\diag(\delta^{(L,v)})\bigr\rangle
 \ge(\one^Tv)^2/B-\sum_i\delta_i^{(L,v)}.
\]
An empty tag contributes $v^TCv\ge0$.
Subtract the diagonal and centroid bounds and use
$|\langle C,D\rangle|\le\norm D_{\mathrm{ent}}$.
This proves \eqref{gr:dual}.  For each fixed admissible $C$ the map
$l\mapsto\nu^TCl$ is linear.  Thus positivity at the vertices,
with a common $\nu$, implies positivity throughout their convex hull.
The other certificate data may vary between vertices.
\end{proof}

\subsection{Five clusters}

\begin{proposition}\label{gr:pentagon}
For
\[
 d\in\{7,8,10,11,13,14,16,17,19,20,22,23\},
\]
no sequence of generic configurations with five Gale clusters can
have $R^2\longrightarrow R_*^2\le(d^2+2)/3$.
\end{proposition}

\begin{proof}
First we give the necessary contact bound used to reduce the integer
lists.  Put $S_r=\sum_i r_i^2$.  If a point $z\in K_0$ contacts
all constraints in $A$, let $L=\norm z$.  When
$\sum_{i\in A}r_i^2>0$, we have $L>1$.  The probabilities
$1/(L+1)$ and $L/(L+1)$ at $z$ and $-z/L$ give a random vector $Y$
with
\[
 \E Y=0,\qquad\E\norm Y^2=L,\qquad
 \E\ip{c_i}{Y}^2=1/L\quad(i\in A).
\]
Since $\norm{c_i}\ge1/L$ for contacted indices, averaging
\eqref{gr:quadratic} gives
\[
 R^2\ge S_r+L+\frac{\sum_{i\in A}r_i^2}{L-1}
       \ge S_r+1+2\sqrt{\sum_{i\in A}r_i^2}.
\]
If all contacted weights vanish, the weaker same conclusion follows
from a mean-zero law on two opposite unit points.  Adjacent projected
normals meet at a polar vertex.  Thus, also in limits,
\begin{equation}\label{gr:contact}
 B\ge1+\sum_i r_i^2+2\max_i\sqrt{r_i^2+r_{i+1}^2}.
\end{equation}

Enumerate the positive compositions $w_1+\cdots+w_5=d+3$, modulo
cyclic rotation and reversal.  Lemma~\ref{gr:section} permits
discarding those with $\max_iw_i^2>B$.  The second filter is
\eqref{gr:contact}.  For $d=19,20,22,23$, Lemma~\ref{ch:matching}
also requires a singleton.  These filters leave the following
numbers of tuples.
\begin{center}
\begin{tabular}{c*{12}{r}}
\toprule
$d$&7&8&10&11&13&14&16&17&19&20&22&23\\
Tuples&7&12&30&38&76&102&171&208&161&193&266&292\\
\bottomrule
\end{tabular}
\end{center}

Here $\sum_i r_i=d-2=m-5$.  For each of the five possible triples
$T$, Lemma~\ref{gr:shift} immediately excludes the case
$Bb_T<(m-5)^2$.  Otherwise put
\[
 c_T=\frac{\lfloor1000\sqrt{Bb_T}\rfloor+1}{1000}-(m-5)>0.
\]
The coefficient vector $(r+x)/m$ belongs to the closed triangle
with vertices
\begin{equation}\label{gr:triangle}
 \frac rm,\qquad\frac{r+c_Te_j}{m}\quad(j\notin T).
\end{equation}
The rounding only enlarges its domain.  These vectors need not have
coordinate sum one.

The supplied rational certificates exclude each triangle by
Lemma~\ref{gr:certificate}.  A record may subdivide a triangle by
an edge midpoint.  Replacing one endpoint of that edge in the first
child and the other in the second covers the entire parent,
including its boundary.  Each terminal triangle has a single
vector $\nu$ and an endpoint certificate for each of its three
vertices.  Thus the endpoint tests exclude every possible relation
in \eqref{gr:mass}, including those on subdivision boundaries.

The program \texttt{pentagon-verify.py} reconstructs the compositions,
the five triples and the triangles before reading the certificate
data.  It checks the integer signs and supports, the midpoint
coverings, and \eqref{gr:dual} using exact rational arithmetic.
For the contact filter it first checks
$q=B-1-\sum r_i^2\ge0$ and only then squares to test
$q^2\ge4(r_i^2+r_{i+1}^2)$.
There are $1\,556$ tuples and $7\,780$ choices of $T$.
The mass bound excludes $3\,925$ choices.  The other $3\,855$
triangles have $5\,888$ terminal triangles and $17\,664$ strict
endpoint tests.  The maximum subdivision depth is two.
The smallest lower bound in \eqref{gr:dual} is
$143662007503/66>0$ in the integer scaling of the records.
Every required tuple is read exactly once, and every required
triangle is checked.  This proves the exclusion.
\end{proof}

The data are stored in the compressed line files in
\texttt{pentagon-data/}.  A tuple record contains the proof
trees for its eligible triples in lexicographic order.  At a leaf,
the scalar charges are nonnegative integers, followed by tagged
integer vectors.  Tag zero means the global Gram inequality.
A positive tag identifies a triple, and its vector coordinates run
through $E_T$ in increasing order.  The verifier uses the scalar
charges directly in \eqref{gr:dual}. If the vectors are scaled by
a factor $c$, the charges and $\nu$ scale by $c^2$.

\subsection{Four lists with seven clusters}

Here we return to the four lists in \eqref{ch:four}. We number the
clusters from $0$ to $6$ as in Appendix~\ref{ch:appendix}. In this
subsection $t$ denotes the coefficient in Lemma~\ref{ch:centroid-cap}.

\begin{proposition}\label{ch:residual}
For $d\in\{7,8,10\}$, no limit of generic configurations with a
fixed alternating diagram of $s\ge7$ clusters has $R^2\le B$.
\end{proposition}

\begin{proof}
The signed charge comparison excludes every type except
\eqref{ch:four}, with the positive generic radius margin $10^{-4}$.
Fix one of the four remaining lists and an approximating sequence.
Let $c_i$ be the common projected normal of cluster $i$ in the
equal-height space from Lemma~\ref{gr:section}, and let
$C=(c_i\cdot c_j)$. Apply Lemma~\ref{ch:centroid-cap} in the original
space of each approximant, using that approximant's own radius.
Project the resulting zero relation and aggregate its coefficients
within clusters. This gives
\[
 -\sum_i\frac{w_i}{m}c_i=\sum_i y_i^0c_i,
 \qquad y_i^0\ge0,\qquad\sum_i y_i^0=\frac{t}{1-t}.
\]

A second boundary intersection reduces the support of this relation.
Write $z=\sum_i(w_i/m)c_i$. If $z=0$, take $y=0$.
Otherwise the point $-z/\sum_i y_i^0$ belongs to the projected hull.
Extend its ray to the boundary, express the boundary point as a
convex combination on a containing reduced facet, and scale back to
$-z$. The resulting coefficients $y_i$ are nonnegative, are supported
on that facet, and satisfy
\[
 \sum_i y_i\le\frac{t}{1-t},\qquad
 \sum_i\left(\frac{w_i}{m}+y_i\right)c_i=0.
\]
The projected original facet need not itself be a reduced facet.
This second intersection is precisely what supplies the required
reduced support.

There are $14$ legal triples on seven alternating clusters.
Every reduced facet is the complement of one of them and has four
labels. Fix this complement along a subsequence, say $T^c$.
The limiting Gram matrix therefore has a kernel vector $l$ in
\begin{equation}\label{ch:simplex}
 \conv\left(\frac wm,\quad
       \frac wm+\frac{t_d}{1-t_d}\mathbf e_j\ (j\notin T)\right).
\end{equation}
The vector $l$ need not have coordinate sum one. Only $Cl=0$ matters.

Here the limit requires some care because the squared radii of the approximants
may exceed $B$. Their parameters $t$ stay uniformly below one.
Indeed, dotting their zero relation with an original facet witness
of norm at most $R$ gives
\[
 t\le\frac{3R-d}{3(R+1)}<1.
\]
The Gram entries and all reduced coefficients are consequently
bounded. Pass to a subsequence fixing the original facet and the
reduced facet, and take their limits. Inequality
\eqref{ch:cap-inequality}, with the approximants' own radii, passes
to the limit and gives the cap used in \eqref{ch:simplex}.
By Lemma~\ref{gr:constraints}, the limiting $C$ satisfies
\[
 C\succeq0,\qquad C_{ii}\le1,\qquad
 w^TCw\le\frac{2m^2}{3B}.
\]
For each $L\in\mathcal T$, put $r_i=w_i-1$ and
$I_L=\{0,\ldots,6\}\setminus\{i\in L:r_i=0\}$.
Define $\delta_{L,i}$ only for $i\in I_L$. Then
\[
 C_{I_L,I_L}+\diag_{i\in I_L}(\delta_{L,i})
 \succeq\frac{\one\one^T}{B},\qquad
 \delta_{L,i}=\begin{cases}
 (1-C_{ii})/r_i^2&i\in L,\\
 0&i\notin L.
 \end{cases}
\]
Every $r_i$ used in a denominator is positive. These are closed
inequalities. In particular, they do not divide by a possibly
vanishing $1-C_{ii}$ after taking a limit.

For each of the four lists and each of the $14$ choices of $T$,
the rational certificate of Lemma~\ref{gr:certificate} excludes
every matrix satisfying these conditions and $Cl=0$ for some
$l$ in \eqref{ch:simplex}. Each initial simplex has five endpoints.
The data subdivide it by midpoint edge bisections into terminal
simplices. At a terminal simplex one common vector $\nu$ is used
at all five endpoints. At every endpoint the rational Gram
inequality certifies $\nu^TCl>0$, so linearity gives the same strict
inequality throughout that simplex. This contradicts $Cl=0$.
The common choice of $\nu$ is needed for this interpolation, even
though the other certificate coefficients may vary by endpoint.

The program \texttt{seven-cluster-check.py} verifies the two cap
substitutions, the exact four remaining cases of the signed comparison,
all $14$ legal triples, every local support, and every strict
endpoint inequality. Its $56$ initial simplices are covered by
$94$ terminal simplices and $470$ endpoint tests, with maximum
subdivision depth $2$. The smallest raw rational margin is
$10877383089228/11>0$.
The test excludes a relaxation in which the rank restriction on
$C$ has been dropped, so no assumption about rank persistence or
distinct projected vertices is needed in the limit. This proves
the proposition.
\end{proof}

\subsection{Eight directions in dimension five}

\begin{proposition}\label{gr:eight}
For eight unit directions in $\R^5$, $R^2\ge9$ whenever the
polar is bounded.  Equality holds precisely for two centered
equilateral triangles and an antipodal pair in mutually orthogonal
subspaces.  Every fixed nonproduct generic incidence list is
excluded as a limiting list at $R^2\le9$.
\end{proposition}

\begin{proof}
Normalize the first sign of a projectively ordered Gale word to
plus.  There are $2^7=128$ words to test.  Its facets are the
complements of triples $i<j<\ell$ satisfying
$\sigma_i=\sigma_\ell\ne\sigma_j$.  Keeping exactly the words in
which every label belongs to some facet gives $80$ words.
Of these, $16$ have three clusters and product incidence.
Lemma~\ref{u:product} gives $R^2\ge2^2+2^2+1^2=9$, with the claimed
equality classification, including fixed-incidence limits.

Another $40$ words have a cofacial cluster of size at least three.
Lemma~\ref{gr:section} excludes them strictly.  We record why this
strictness persists when a size-three cluster degenerates.
Along a proposed sequence with $R\to3$, its common projection
has $\norm c\ge1/R$.  Evaluating the one-block part of
\eqref{gr:quadratic} at $-c/\norm c$ bounds $\norm c$ away from
one.  Identify the equal-height spaces orthogonally and pass to
limits of their projected constraints.  The limiting intersection
contains its unit ball.  Every point in it, scaled slightly toward
zero, satisfies the approximating inequalities.  Hence the
one-block quadratic inequality holds throughout this intersection.
In particular the intersection lies in the ball of radius three
and is compact. The strictly convex left side cannot attain its maximum at the
unit point $-c/\norm c$, which is not a vertex in dimension at
least two.  The final inequality in the proof of
Lemma~\ref{gr:section} is therefore still strict and gives $R>3$.
Clusters of larger size have an immediate radius gap.

The remaining $24$ words are rotations and reversals of
\[
 \texttt{++-++-++},\qquad
 \texttt{++-+-+-+},\qquad
 \texttt{++-+--++}.
\]
Rotation moves the first sign to the end with its sign reversed,
then renormalizes the first sign to plus.  We now exclude these
three orbits by a coefficient cap and exact Gram certificates.

Take a fixed-incidence limiting configuration with $R^2\le9$.
It has a polar witness of norm at most three for every designated
facet, even if some limiting facets coincide.  Put
$u=\one/8$ and $g=Uu$.  By \eqref{gr:centroid},
$\norm g^2\le2/27$.  The ray opposite $g$ meets a designated
facet $F$ at a convex combination $Ux$, and
\begin{equation}\label{gr:eight-relation}
 U\lambda=0,\qquad \lambda=(1-t)u+tx,\qquad
 0\le t\le\sqrt6-2<9/20.
\end{equation}
The bound follows from $\norm{Ux}\ge1/3$ and
$t\norm{Ux}=(1-t)\norm g$.  If $g=0$, use $t=0$.
For a limiting configuration the same statement follows by choosing
the ray endpoint and facet before passage to a subsequence.

For each $i\in F$ there is also the individual cap
\begin{equation}\label{gr:cap}
 tx_i\le1/4.
\end{equation}
Indeed all unit normals of $F$ have common component $h\ge1/3$
along its unit supporting normal.  The triangle inequality on their
orthogonal components gives
\[
 \norm{Ux}^2\ge h^2+(1-h^2)(2x_i-1)_+^2
 \ge\tfrac19+\tfrac89(2x_i-1)_+^2.
\]
Combining this with \eqref{gr:eight-relation} yields
\[
 2tx_i\le t+\sqrt{(2-4t-t^2)/24}\le\tfrac12.
\]
The last comparison follows by squaring, since $t<1/2$ and the
difference of the squared sides, multiplied by $24$, is
$(5t-2)^2$.

Thus $y=tx$ lies in
$0\le y_i\le1/4$, $\sum_{i\in F}y_i\le9/20$.
This polytope has the $26$ vertices
\[
 0,\qquad e_i/4,\qquad e_i/4+e_j/5
 \quad(i,j\in F,\ i\ne j).
\]
At a vertex at most one coordinate is strictly between its bounds,
and if there is such a coordinate the sum constraint is tight.
This proves the asserted enumeration.  The corresponding endpoint
vectors are $l=(1-\sum_i y_i)u+y$.

Set
\[
 H=\frac{9U^TU-\one\one^T}{8}.
\]
Its necessary constraints are
\begin{equation}\label{gr:eight-constraints}
 H_{ii}=1,\quad |H_{ij}|\le5/4,\quad
 H\lambda=-\one/8,\quad
 \one^TH\one\le-8/3,
\end{equation}
together with $H+\one\one^T/8\succeq0$ and
$H_{F',F'}\succeq0$ for every designated facet $F'$.
The local inequality follows from Cauchy against its polar witness.
The centroid bound proves the last scalar inequality.

For each representative facet choose one $\nu$ with $\one^T\nu=1$.
For an endpoint $l$, the certificate gives vectors $a_j$ supported
on designated facets, unrestricted vectors $z_j$, and $h_0\ge0$.
Define
\[
 D=\sum_j a_ja_j^T+\sum_j z_jz_j^T-h_0\one\one^T
      -\tfrac12(l\nu^T+\nu l^T).
\]
Taking the trace against $H$ gives
\begin{equation}\label{gr:eight-test}
 \nu^THl\ge-\left[
 \tfrac18\sum_j(\one^Tz_j)^2-\tfrac83h_0+
 \tr D+\tfrac52\sum_{i<j}|D_{ij}|\right].
\end{equation}
The rational data make the bracket strictly less than $1/8$ at
every endpoint.  A common $\nu$ therefore gives
$\nu^TH\lambda>-1/8$ throughout their convex hull, contradicting
\eqref{gr:eight-constraints}.

The program \texttt{eight-check.py} verifies
\texttt{eight-cert.json}.
It reconstructs all $128$ words, the $80$ admissible words, the
two initial reductions, and all three remaining word orbits.
For each remaining list it enumerates every permutation preserving
its facet set.  The $14$ recorded facet representatives cover all
facets under these permutations.  The verifier checks that $\nu$
is invariant under the selected facet's stabilizer, and that the
stabilizer images of the recorded endpoints cover all $26$
endpoints.  Transport preserves each certificate and its common
$\nu$.  It checks $239$ rational inequalities of the form
\eqref{gr:eight-test}.  The largest bracket is
\[
 \frac{2993482970951}{24000000000000}<\frac18.
\]
The vector coordinates have denominator $10^6$, the scalar charge
has denominator $10^{12}$, and $\nu$ is an integer vector divided
by its positive coordinate sum.  These are exact comparisons.

The strict certificates exclude the remaining nonproduct limits.
Every extremal limit therefore has a product subsequence, where
the limiting form of Lemma~\ref{u:product} applies.  Conversely the two orthogonal
triangles and an antipodal pair have a product polar of squared radius nine.
\end{proof}

The verifiers use Python's standard library and require assertions
to remain enabled.  Their certificates prove the stated finite
inequalities and their combinatorial coverage.  The passage
from these inequalities to arbitrary unit configurations is supplied
by the geometric and limiting arguments above.  No assumption that
the original centroid vanishes, or that a limiting projected Gram
matrix retains its rank, is needed.

\section{Seven directions in four dimensions}\label{sev:appendix}

\begin{proposition}\label{sev:seven}
For seven unit vectors $u_0,\ldots,u_6\in\R^4$,
\[
 \min_{\norm{x}=1}\max_i\ip{u_i}{x}\le\frac1{\sqrt6}.
\]
Equality holds precisely for a centered regular triangle and two antipodal
pairs in mutually orthogonal subspaces, up to an isometry and relabeling.
\end{proposition}

The proof separates five possible facet incidences. The product and stacked
types admit direct estimates. The two covering-pair types share a planar
argument, while the cyclic type uses local Gram matrices. The latter two
arguments use the rational data in
\texttt{plane-cert.json} and \texttt{cycle-cert.json}. We give the geometric
reductions and the complete arithmetic conditions checked by
\texttt{plane-check.py} and \texttt{cycle-check.py} below.
Throughout this appendix put $Q=\conv\{u_0,\ldots,u_6\}$ and
$P=\{v:\ip{u_i}{v}\le1\text{ for all }i\}$.
Only $0\in\inter Q$ needs consideration. In that case
$R=\max_{v\in P}\norm{v}$ is finite and the desired bound is $R^2\ge6$.

\subsection{The five facet incidences}

First suppose that the seven directions are distinct and their convex hull
is simplicial. Append a row of ones to $U$ and choose a basis of the
resulting two-dimensional kernel. Its seven row vectors $g_i\in\R^2$
form an affine Gale diagram. A subset $F$ is the complete vertex set of a
proper exposed face exactly when
\begin{equation}\label{sev:gale}
 \sum_{j\notin F}\alpha_jg_j=0\qquad(\alpha_j>0).
\end{equation}
Indeed, the vector of values of an affine functional belongs to the
orthogonal complement of the Gale matrix. Requiring this vector to vanish
on $F$ and be positive elsewhere gives \eqref{sev:gale}.
A zero Gale vector or an opposite pair would give a facet with at least
five vertices, contrary to simpliciality. Every positive dependence in the
remaining planar diagram contains a positive dependent triple.
Consequently the facets are exactly the complements of triples containing
zero in their interior. Moreover, deleting any label leaves such a triple.
This last condition expresses that the corresponding original point is a
vertex. A positive triple can absorb small positive coefficients on all
other remaining vectors, so it is also sufficient in \eqref{sev:gale}.

A small directional perturbation separates coincident projective directions
without changing any positive triple. Membership can change only through a
zero vector or an opposite pair. Represent the seven projective directions
by vectors $b_0,\ldots,b_6$ in one open half-plane, in angular order, and
write the Gale rays as $s_i b_i$, with $s_i\in\{+,-\}$ and $s_0=+$.
For $i<j<k$, the middle vector $b_j$ is a positive combination of the other
two. The positive triples are therefore precisely
\begin{equation}\label{sev:words}
 i<j<k,\qquad s_i=s_k\ne s_j.
\end{equation}
Deleting any letter must leave at least three sign runs. A word with at
least five runs always has this property, giving
$\binom64+\binom65+\binom66=22$ words. With four runs the two internal
runs must have length at least two, giving four words. With three runs all
three lengths must be at least two, giving three words. There are thus
29 admissible normalized words.

Moving the first projective direction past the end changes
$(s_0,s_1,\ldots,s_6)$ to $(s_1,\ldots,s_6,-s_0)$, followed by a global
sign reversal if necessary. This operation relabels the complex and has
order seven. Its only fixed word is the alternating word. The following
table gives the other four orbits and the alternating orbit. The tuple
sends the old label in projective order to the displayed new label.
The facet counts and sorted vertex facet-degrees follow directly from
\eqref{sev:words}. They distinguish the five complexes, and their orbit
sizes $7+7+7+7+1$ account for all admissible words.
\begin{center}\small
\begin{tabular}{llll}
\toprule
Type and word & Relabeling & Facets & Facet-degrees\\
\midrule
Stacked, $+++-+-+$ & $(0,1,2,5,3,4,6)$ & 11 & $4,4,6,6,8,8,8$\\
Product, $+++--++$ & $(0,1,2,3,4,5,6)$ & 12 & $6,6,6,6,8,8,8$\\
Vertex cut, $++-++-+$ & $(0,1,6,3,4,2,5)$ & 12 & $4,6,6,8,8,8,8$\\
Edge cut, $++-+-++$ & $(0,1,6,3,2,4,5)$ & 13 & $6,6,8,8,8,8,8$\\
Cyclic, $+-+-+-+$ & $(0,1,2,3,4,5,6)$ & 14 & $8,8,8,8,8,8,8$\\
\bottomrule
\end{tabular}
\end{center}
Here ``vertex cut'' and ``edge cut'' refer to the polar combinatorial
operations. Only the following incidences will be used.
In the product type every facet omits one label from each block
$012$, $34$, $56$.
In the stacked type the facets are
\[
0125,0126,0134,0135,0146,0234,0235,0246,1234,1235,1246.
\]
Thus $012$ is a face and no three labels outside $012$ lie in a common
facet. In the vertex-cut type the pairs $01$ and $34$ are edges meeting
every facet. Facets $0135,0145$ contain $01$ and distinguish the two
members of $34$, while $0234,1234$ do the converse. In the edge-cut type
the corresponding pairs are $01$ and $45$, with witnesses
$0146,0156$ and $0245,1245$. These assertions can be checked by taking
the complements in \eqref{sev:words} with the displayed relabelings.
Finally the cyclic facets are
\begin{equation}\label{sev:cyclic-facets}
 \{0,1,2,3\}+i,\qquad \{0,1,3,4\}+i
 \qquad(i\in\mathbb Z/7\mathbb Z).
\end{equation}

\subsection{The product and stacked types}

In the product type Lemma~\ref{u:product} gives
$R^2\ge2^2+1^2+1^2=6$, with precisely the stated equality configuration.

For the stacked type let $A=\{0,1,2\}$,
$L=\operatorname{span}\{u_i-u_j:i,j\in A\}$ and $W=L^\perp$.
Three distinct points on a sphere cannot be collinear, so $\dim L=2$.
Let $c\in W$ be their common projection and $K=P\cap W$.
The unit disk of $W$ lies in $K$.
Since $A$ is a face, some $v\in P$ satisfies
$\ip{u_i}{v}=1$ for all $i\in A$. This $v$ belongs to $W$, whence
$\norm{c}\ge1/R$.
Choose a vertex $y$ of $K$ minimizing $\ip{c}{y}$. Then
$\ip{c}{y}\le-\norm{c}$ and $\norm{y}\ge1$.

Only outside constraints are active at $y$. Exactly two are active, since
three outside constraints cannot be simultaneously active anywhere in $P$.
Their projected normals span $W$. Their common affine equality plane
through $y$ cuts out a two-dimensional face $F$ of $P$.
Within that plane the three constraints from $A$ alone cut out $F$.
To see this, if they admitted a point violating another outside constraint,
the segment from $y$ would first meet an additional outside equality,
which is impossible. Thus $F$ is a triangle containing, about $y$, a
relative disk of radius $s=1-\ip{c}{y}$, because all projected normals
have length at most one.

Write $y$ as a convex combination of the three vertices of $F$, with
coefficients $\lambda_i>0$. If $z_i$ is the displacement of the $i$th
vertex from $y$, projection onto the opposite side's normal gives
$\norm{z_i}\ge s(1-\lambda_i)/\lambda_i$. Consequently
\[
 R^2\ge\norm{y}^2+\sum_i\lambda_i\norm{z_i}^2
 \ge\norm{y}^2+s^2\left(\sum_i\lambda_i^{-1}-5\right)
 \ge1+4(1+1/R)^2.
\]
This is incompatible with $R^2\le6$, since
$1+4(1+1/\sqrt6)^2>6$.

\subsection{The two types with covering pairs}

Consider either of the two remaining noncyclic types, and denote its
specified disjoint pairs by $A$ and $B$. Let $W$ be perpendicular to
their two difference vectors. These differences are independent.
Indeed, on the dual face of $A$ the difference of the $B$ normals takes
both signs, by the displayed facet incidences. A multiple of the $A$
difference would vanish there. Thus $\dim W=2$.
Let $c,e\in W$ be the common projections of the two pairs and put
$a=\norm{c}$, $b=\norm{e}$, $K=P\cap W$.
The same change of sign shows that $\ip{c}{y}=1$ is attained in $K$.
The analogous assertion holds for $e$. Hence
\begin{equation}\label{sev:special-lengths}
 1/R\le a,b<1.
\end{equation}
The upper inequalities follow from the distinctness of the normals in
each pair. The set $K$ is defined by these two special constraints and
three further constraints whose normals have length at most one.

We claim that
\begin{equation}\label{sev:ellipse}
 \Phi(y):=\norm{y}^2+
 \frac{(1-\ip{c}{y})^2}{1-a^2}+
 \frac{(1-\ip{e}{y})^2}{1-b^2}\le R^2
 \qquad(y\in K).
\end{equation}
It suffices to prove this at a vertex $y$ of $K$, since $\Phi$ is convex.
Choose two independent active projected constraints, of which $t$ are
special. They give $2+t$ independent original constraints, defining a
face $F$ of $P$. Every vertex of $F$ meets each of the $2-t$ remaining
pairs. This already accounts for four active constraints. Since $P$ is
simple, no further original constraint can be active at such a vertex.
It follows that $y$ is in the relative interior of $F$, its dimension is
$2-t$, and in its affine span only the remaining pair constraints are
needed. The latter assertion also follows by the segment argument used
for the stacked type.

If $t=2$, both special slacks vanish and $y$ itself is a vertex of
$P$, proving the claim there. Otherwise let $D$ be the direction
space of $F$ and translate $y$ to zero.
For a remaining pair of common slack $s$, divide its normals projected
onto $D$ by $s$. Their half-difference has length at most
$\sqrt{1-a^2}/s$ for pair $A$, and at most $\sqrt{1-b^2}/s$ for pair $B$.
This follows from the parallelogram identity and orthogonal projection.
Put these effective half-differences into the square matrix $T$ on $D$.
Apply Lemma~\ref{u:cone} to the polar of $F-y$ within $D$,
using the rescaled projected normals as in the proof of
\eqref{gr:variance}. This includes the interval case. Let $Z$ be the
sampled vertex of $F-y$, with $\epsilon_i\in\{-1,1\}$ indicating the
active member of each pair in the order used for its half-difference.
The flux identities give
\[
 \E Z=0,\qquad \E[Z\epsilon^T]T^T=I_D.
\]
The fixed pair averages disappear because $\E Z=0$.
In particular $T$ is invertible. Its orthogonal polar factor
$O=T(T^TT)^{-1/2}$ and Cauchy--Schwarz in each coordinate give
\[
 \E\norm{Z}^2
 \ge\sum_i\bigl(\E[(O^TZ)_i\epsilon_i]\bigr)^2
 =\sum_i\bigl((T^TT)^{-1/2}_{ii}\bigr)^2
 \ge\sum_i\norm{T_i}^{-2}.
\]
The last inequality is scalar Jensen applied to the spectral measure of
each diagonal entry. Thus the variance supplies the terms in
\eqref{sev:ellipse} for the remaining pairs. Active special constraints
have zero slack. Since $\E Z=0$,
$R^2\ge\E\norm{y+Z}^2=\norm{y}^2+\E\norm{Z}^2$ proves the claim.

Suppose $R^2\le6$. Evaluating \eqref{sev:ellipse} at $-c/a$ and $-e/b$,
which belong to the unit disk in $K$, gives
\begin{equation}\label{sev:parameter-range}
 1/\sqrt6\le a,b\le2/3.
\end{equation}
After an isometry of $W$, write
$c=(a,0)$ and $e=b(\cos\theta,\sin\theta)$ with $0\le\theta\le\pi$.
The following finite calculation excludes every such section.

\subsection{Exact exclusion of the planar sections}

Put $t=\tan(\theta/4)$ and
\[
 C(t)=\frac{1-6t^2+t^4}{(1+t^2)^2},\qquad
 S(t)=\frac{4t(1-t^2)}{(1+t^2)^2}.
\]
These are $\cos\theta$ and $\sin\theta$.
The necessary parameter range lies in the rational box
\begin{equation}\label{sev:root-box}
 [2/5,2/3]\times[2/5,2/3]\times[0,1].
\end{equation}
The file \texttt{plane-cert.json} is a binary subdivision tree of this
box. An internal node specifies a coordinate and both children obtained
by bisecting that coordinate at its exact midpoint. Each leaf contains
either a special-line index or a finite list of integer pairs $(X,Y)$
representing points $(X,Y)/10^7$.
The checker recursively verifies both children. Hence no parameters are
lost between leaves.

We describe all three permitted leaf conclusions. First, on the attained
special line $\ip{c}{y}=1$, direct minimization of a quadratic gives
\begin{equation}\label{sev:line-min}
 \min\Phi(y)=a^{-2}+\frac{(1-z/a)^2}{1-z^2},
 \qquad z=b\cos\theta.
\end{equation}
For $|z|<1$ this decreases with $a$, and for $z<a$ it decreases with $z$.
Indeed its derivatives are
\[
 \frac{2(az-1)}{a^3(1-z^2)},\qquad
 \frac{2(a-z)(az-1)}{a^2(1-z^2)^2}.
\]
Thus the upper endpoint of the $a$ interval followed by a verified upper
bound for $z$ gives a lower bound, provided that last bound is less than
the chosen $a$. The simpler lower bound $a^{-2}$ is always available.
If either bound exceeds six, the attained line cannot meet $K$.
The checker also permits the same test with $a,b$ interchanged.

Second, a leaf may supply one point in the closed unit disk at which
$\Phi>6$ throughout the box. This contradicts the containment of that
disk in $K$.
Third, a leaf may supply $n\ge4$ exterior points satisfying both special
constraints and $\Phi>6$ throughout the box. For each point $y$ let
$A_y=\{v\in S^1:\ip{v}{y}\ge1\}$.
If every direction belongs to fewer than $n/3$ of these closed arcs,
three normals of length at most one cannot exclude all $n$ points.
At least one point then satisfies all five constraints defining $K$,
contradicting \eqref{sev:ellipse}.
Normalization of a nonzero normal can only enlarge its set of strictly
excluded exterior points, so the arc bound applies to the three remaining
normals without a unit-length assumption.

Here are the interval and integer tests that make these statements exact.
The function $C$ decreases on $[0,1]$. The function $S$ increases until
$C=0$ and then decreases. Thus endpoint values bound both functions,
with upper bound one for $S$ if the interval crosses $C=0$.
For a witness $y=(x,y_2)$ these bounds give a rational upper bound $z_+$
for $C(t)x+S(t)y_2$. The checker verifies
$a_+x\le1$ and $b_+z_+\le1$.
For a fixed directional projection $z$ on this feasible side,
\[
 f(l,z)=\frac{(1-lz)^2}{1-l^2},\qquad
 \partial_l f=\frac{2(1-lz)(l-z)}{(1-l^2)^2}.
\]
It decreases with $z$. Its minimum over the length interval is attained at
\[
 l=\max\{l_-,\min\{l_+,z\}\}.
\]
Using this formula for $(a,x)$ and $(b,z_+)$ gives a rational lower bound
for $\Phi(y)$ on the whole box. A witness is accepted only if this bound
is strictly greater than six. Its membership in or outside the unit disk
is also decided by integer arithmetic.

For the arc test set $s=10^7$ and $N=X^2+Y^2>s^2$.
The counterclockwise endpoint of the arc for $(X,Y)/s$ is
\[
 v=\frac{s(X,Y)+\sqrt{N-s^2}(-Y,X)}{N}.
\]
It belongs to the arc for $(U,V)/s$ exactly when
\begin{equation}\label{sev:radical-test}
 (XV-YU)\sqrt{N-s^2}\ge s(N-XU-YV).
\end{equation}
This is decided by the signs of both sides followed, when appropriate,
by squaring integers. Writing the two coefficients as $l$ and $r$ and
$D=l^2(N-s^2)-r^2$, the acceptance condition is
\[
 [l\ge0\text{ and }(r\le0\text{ or }D\ge0)]
 \quad\text{or}\quad
 [l<0,\ r\le0,\ D\le0].
\]
The checker counts the incidences at every such endpoint and requires
$3\,\mathrm{count}<n$.
These endpoint tests bound overlap everywhere. Starting at any covered
direction and moving counterclockwise to the first ending arc retains
all incidences present at the starting point. Closed arcs include ties.

The complete tree has 147 leaves, comprising 19 attained-line tests,
11 unit-disk tests and 117 arc tests, with at most 19 witnesses per leaf.
Running \texttt{python3 plane-check.py} with assertions enabled checks
these rational inequalities and the complete recursive partition.
This proves that no section satisfying \eqref{sev:ellipse} at $R^2\le6$
exists in either covering-pair type. The certificate is a finite proof
on the full parameter box, not a sample of realizations.

\subsection{The cyclic type}

For the centroid $g=\frac17\sum_i u_i$, Theorem~\ref{th:scatter}
applied to $b_i=Ru_i$ gives, whenever $R^2\le6$,
\begin{equation}\label{sev:centroid}
 R^2\ge\frac{16}{3(1-\norm{g}^2)},\qquad \norm{g}\le\frac13.
\end{equation}
This estimate also holds in the degenerate cases.

Let $u=\one/7$ in this paragraph only.
If $g\ne0$, the endpoint of $Q$ on the ray opposite $g$ is $Ux$ for a
probability vector $x$ supported on one listed facet $F$. Its norm is
$s\ge1/\sqrt6$, since $Q$ contains that ball.
With $t=\norm{g}/(s+\norm{g})$,
\[
 \lambda=(1-t)u+tx,\qquad U\lambda=0,\qquad
 t\le\frac{\sqrt6}{3+\sqrt6}<\frac9{20}.
\]
The last comparison follows from $11\sqrt6<27$.
For $g=0$ take $t=0$ and any listed facet. In both cases
\begin{equation}\label{sev:relation-simplex}
 \lambda\in\conv\left(\{u\}\cup
 \left\{\frac{11u+9e_i}{20}:i\in F\right\}\right).
\end{equation}
Indeed its coefficients at these five points are
$1-20t/9$ and $(20t/9)x_i$.

Set $H=(6U^TU-\one\one^T)/5$.
For every listed facet $T$ its polar vertex $v_T$ has norm at most
$\sqrt6$. Thus for every real vector $r$ supported on $T$,
\[
 5r^THr=6\norm{Ur}^2-(\one^Tr)^2\ge0,
\]
by $\one^Tr=\ip{Ur}{v_T}$.
The diagonal of $H$ is one. Each pair occurs in a listed facet, so
$|H_{ij}|\le1$. Global positive semidefiniteness is not needed.
The relation constructed above instead gives
\begin{equation}\label{sev:negative-relation}
 H\lambda=-\one/5.
\end{equation}

After a cyclic relabeling, $F$ is $0123$ or $0134$. Use the following
probability vector $\nu$, fixed for the chosen facet.
\begin{center}
\begin{tabular}{crrrrrrr}
\toprule
 &0&1&2&3&4&5&6\\
\midrule
$1000\nu$ for $0123$ &190&194&194&190&99&34&99\\
$1000\nu$ for $0134$ &197&208&98&208&197&46&46\\
\bottomrule
\end{tabular}
\end{center}
The reflections $i\mapsto3-i$ and $i\mapsto4-i$ preserve the respective
row and the facet family \eqref{sev:cyclic-facets}.
They exchange the two pairs of vertices of the corresponding $F$.
To prove $\nu^THl>-1/5$ at every vertex $l$ of
\eqref{sev:relation-simplex}, it therefore suffices to test $u$ and the
tilts toward labels 0 and 1 for each row.

The file \texttt{cycle-cert.json} gives six lists of integer vectors
$v\in\mathbb Z^7$, in precisely this order. Divide each by $10^6$ to
obtain $r$. Each support must lie in one of the fourteen listed facets.
For each list form
\begin{equation}\label{sev:cycle-cert}
 K=\sum_r rr^T,\qquad D=K-\frac{l\nu^T+\nu l^T}{2},\qquad
 \delta=\tr D+2\sum_{i<j}|D_{ij}|.
\end{equation}
The exact test is $\delta<1/5$.
For clarity, with $l=L/140$ and $\nu=N/1000$, the integer numerator is
\[
 (7\cdot10^{12})D_{ij}
 =7\sum_v v_iv_j-25{,}000{,}000(L_iN_j+L_jN_i).
\]
Here $L_i=20$ for the uniform point and
$L_i=11+63\ind{i=j}$ for the tilt to label $j$.
Thus all six tests use only integer products, sums and absolute values.
The resulting upper bounds, rounded upwards to six decimal places, are
\begin{center}
\begin{tabular}{cccc}
\toprule
Facet & Uniform & Tilt to 0 & Tilt to 1\\
\midrule
$0123$ &0.199171&0.199116&0.199103\\
$0134$ &0.197053&0.196804&0.197177\\
\bottomrule
\end{tabular}
\end{center}
The smallest exact margin below $1/5$ is
$5807189862/(7\cdot10^{12})>0$.
Running \texttt{python3 cycle-check.py} with assertions enabled checks
all six support conditions and all six strict rational comparisons.

Local positivity now gives
\[
 0\le\tr(HK)=\nu^THl+\tr(HD),\qquad
 \tr(HD)\le\delta<1/5.
\]
Hence $\nu^THl>-1/5$ at every endpoint of
\eqref{sev:relation-simplex}. The same vector $\nu$ is used at all five
endpoints, so linearity gives $\nu^TH\lambda>-1/5$.
This contradicts \eqref{sev:negative-relation}, because $\one^T\nu=1$.
The cyclic type is therefore excluded.

\subsection{Limits and equality}

The exclusions must also hold when a sequence of nonproduct types
approaches a degenerate configuration. Strictness for each separate
realization would not suffice.

For seven unit lists, the cosine measure satisfies
\[
 |\mu(U)-\mu(U')|\le\max_i\norm{u_i-u_i'}.
\]
Generic unit lists are dense. One can avoid the finitely many proper
algebraic conditions that five labels be affinely dependent, and each
distinct unit point is an exposed vertex of its hull.
Thus an arbitrary positive spanning list with $R^2\le6$ is a limit of
generic positive spanning lists with $R_j\to R$. Pass to a subsequence
with a fixed labeled type.
The stacked inequality is closed in $R$ and rules out that type.

For a covering-pair type choose orthonormal coordinates on its section
plane and pass to a subsequence of all five projected normals. Their
lengths are bounded, and \eqref{sev:ellipse} on the unit disk gives
\[
 1/R_j\le a_j,b_j\le1-2/R_j^2.
\]
The limiting special lengths therefore lie in
$[1/\sqrt6,2/3]$. Their attaining points have norm at most $R_j$, so
both special lines remain attained in the limiting section.
If a point satisfies the five limiting constraints, its contraction by
any factor less than one satisfies them strictly. It is consequently a
limit of points in the approximating sections. Letting the contraction
factor tend to one passes \eqref{sev:ellipse} to the whole limiting
section. The planar certificate excludes this section as before.

For a cyclic sequence pass to limits of all fourteen bounded polar
witnesses. The limiting hull contains the ball of radius $1/\sqrt6$,
and the local positivity inequalities persist.
If the limiting centroid is nonzero, take a subsequence with a fixed
facet containing the opposite radial endpoint. Its probability
coefficients have a convergent subsequence, so that endpoint remains
in the limiting convex hull of the same four labels and has norm at
least $1/\sqrt6$. If the limiting centroid is zero, use the uniform
relation. The preceding cyclic argument therefore applies to the limit
without any simpliciality assumption on its listed faces.

Only the product type remains. Its finitely many cone probabilities and
polar witnesses have convergent subsequences. The limit retains both
cone identities, all designated incidences, the unit normal lengths,
and the rule that each listed facet omits one label from each of the
fixed blocks $012$, $34$, $56$. Lemma~\ref{u:product} applies to this
limiting law, even when some probabilities vanish, and gives
$R^2\ge6$. Equality forces the centered regular triangle and the two
orthogonal antipodal pairs. Conversely their polar is the orthogonal
product of a triangle of circumradius two and two intervals of radius
one, so its maximum squared norm is six. This completes the proof of
Proposition~\ref{sev:seven}, including repeated and degenerate inputs.

\section*{Computational material}
The rational certificates and Python programs for
Theorem~\ref{u:three} are available at
\begin{center}
\href{https://github.com/michaeliu4/few-caps-verification/tree/c0e15fc60faeece940cfc13a4cbedd20c75e8ac4}{\nolinkurl{github.com/michaeliu4/few-caps-verification/tree/v1}}.
\end{center}
Download the complete directory, including the compressed certificates.
From its root run \texttt{python3 verify.py} with Python~3.10 or later,
the standard \texttt{lzma} module and assertions enabled.
The \href{https://github.com/michaeliu4/few-caps-verification/blob/c0e15fc60faeece940cfc13a4cbedd20c75e8ac4/README.md}{program guide}
matches the twelve checks to the finite cases in Table~\ref{th:coverage}.
For $d\ge29$ the comparison is analytic
(Proposition~\ref{th:tail} and Appendix~\ref{u:finite}).
The separate command \texttt{python3 mean-ten.py} verifies the
ten-direction example in Section~\ref{sec:caps}.

\section*{AI statement}
AI models assisted with this work. They helped develop and check the
proofs, write and test the verification programs, and prepare and review
the text and figure.
The author takes full responsibility for all mathematical results and
the contents of this manuscript.

\end{document}